\documentclass[11pt]{article}
\newcommand{\postingdate}{December 22, 2026}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}
\newcommand{\F}{\mathbb F}
\newcommand{\Surj}{\operatorname{Surj}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\res}{\operatorname{res}}
\DeclareMathOperator{\lc}{lc}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\title{Cohen--Lenstra moments and non-universality for Taelman class modules}
\author{Dakota Charles Baker\\ \email{dcb@dakotacharlesbaker.com}}
\date{\postingdate}
\hypersetup{pdftitle={Cohen--Lenstra moments and non-universality for Taelman class modules},pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, \postingdate}}

\begin{document}
\maketitle
\begin{abstract}
We determine the limiting mean number of surjections from the Taelman
class module of a quadratic twist of the Carlitz module to each degree-one
simple module over \(\F_q[t]\), for \(q=3,5,9\). The limit is \(1/q\)
except in the odd-degree nonsquare-leading-coefficient family at \(q=3\),
where it is \(1\). At \(q=3\) we also determine the moment for every
two-dimensional target. For polynomial coefficient families we give a
fixed-target moment formula with a finite-place correction, including
the critical target dimension. In every odd characteristic, a single
binomial prescription of minimal quadratic twists has two degree
subsequences with different behavior at \(t\). Hence a law uniform
across such sampling families cannot hold.
\end{abstract}

\section{Introduction and main results}

Let \(A=\F_q[t]\), \(k=\F_q(t)\) and \(k_\infty=\F_q((t^{-1}))\).
Put \(\tau(x)=x^q\), and let \(C\) be the Carlitz module \(C_t=t+\tau\).
For a Drinfeld module \(\phi\) over \(A\), Taelman's class module is
\[
 H_\phi=k_\infty/(A+\exp_\phi(k_\infty)),
\]
with the action induced by \(\phi\) \cite[\S 1, Proposition 5]{Taelman}. For odd \(q\) and
squarefree \(D\) of positive degree, put
\(\phi^D_t=t+D^{(q-1)/2}\tau\).
Writing \(H_D=H_{\phi^D}\), the quadratic decomposition identifies
\(H_D\) with the Carlitz class module over the ring of integers of
\(k(\sqrt D)\) (Lemma~\ref{lem:twist}). Averages are uniform on the
specified polynomial family.

Cohen and Lenstra \cite{CohenLenstra} proposed heuristics for the
distribution of class groups of number fields, in which each finite
abelian group is weighted by the reciprocal of the order of its
automorphism group. Friedman and Washington \cite{FriedmanWashington}
formulated the analogous heuristics for divisor class groups of curves
over a finite field. For the quadratic extensions \(k(\sqrt f)\) with
\(f\) squarefree of odd degree, Ellenberg, Venkatesh and Westerland
\cite[Theorem~8.8]{EVW} show that, for a prime \(\ell\) not dividing
\(q(q-1)\) and a finite abelian \(\ell\)-group \(G\), the average number
of surjections from the class group onto \(G\) differs from \(1\) by at
most \(B/\sqrt q\), where \(B\) depends only on \(G\), once \(\sqrt q\)
and the degree exceed \(B\). Taelman class modules are instead finite
\(p\)-groups with an action of \(A\), where \(p\) is the characteristic
of \(\F_q\), and the statements below are at fixed \(q\).

Müller \cite[Conjecture 3.3.1]{Muller} compares the point
probabilities for class modules over hyperelliptic curves with those of
a random constant matrix plus a prescribed \(t\)-pencil. In the
Carlitz case he samples monic squarefree polynomials of degree \(2g+1\)
over a fixed constant extension \(\F_{q^r}\), keeping the \(q\)-power
Frobenius. With \(q,r\) fixed, his conjecture asserts that the
difference of the two probabilities tends to zero for each fixed
isomorphism class as \(g\to\infty\). His Proposition~3.1.22 gives the
pointwise limit of the matrix probabilities. The base-field moment
calculations below concern \(r=1\).

Write \(n=2m+c\) with \(c\in\{1,2\}\), and fix the leading coefficient
\(\epsilon\in\F_q^\times\) of \(D\). In the following statements a
fixed cylinder specifies finitely many finite-place congruences and
finitely many coefficients immediately below \(\epsilon\).
Finite unions are allowed. Conditioning on a cylinder requires
positive limiting density in the squarefree family.
Whenever we write a product of local factors we first take the
condition to be a product of local tests. For a finite union, refine
all conditions to common finite residue and leading-coefficient
precisions and partition the union into disjoint atoms. Each atom is
a product of local tests. Sum the unnormalised formulas and the
corresponding probabilities over the atoms before dividing by the
positive limiting density of the union.

\begin{theorem}\label{thm:q3}
For \(q=3\), \(P=t-\alpha\) with \(\alpha\in\F_3\), and squarefree
\(D\) of degree \(n\) and fixed leading coefficient \(\epsilon\),
\[
\mathbb E_D\#\Surj_A(H_D,A/P)
 =
 \begin{cases}
  1+O(n^4 3^{-n/30}), & n\text{ odd and }\epsilon=-1,\\
  1/3+O(n^4 3^{-n/30}), & \text{otherwise}.
 \end{cases}
\]
In the first case \(\dim_{\F_3}H_D=m-1\) for every such \(D\) of
degree at least three.
\end{theorem}

The dimension in the exceptional case is a specialization of
Anglès, Pellarin and Tavares Ribeiro \cite[Proposition~7.2(2)]{APTR}.
The surjection mean and its error term concern the \(A\)-module
structure within that family.
\begin{theorem}\label{thm:q5}
For \(q=5\), every \(\alpha\in\F_5\) and every fixed nonzero leading
coefficient, the squarefree family satisfies
\[
 \mathbb E_D\#\Surj_A(H_D,A/(t-\alpha))
 =5^{-1}+O(m^{-1/300}).
\]
The same estimate holds under each fixed positive-density cylinder
condition.
\end{theorem}

\begin{theorem}\label{thm:q9}
For \(q=9\), every \(\alpha\in\F_9\) and every fixed nonzero leading
coefficient, the squarefree family satisfies
\[
 \mathbb E_D\#\Surj_A(H_D,A/(t-\alpha))
 =9^{-1}+o(1).
\]
The same limit holds under each fixed positive-density cylinder condition.
\end{theorem}

\begin{theorem}\label{thm:dim2}
For \(q=3\) and every finite \(A\)-module \(G\) of \(\F_3\)-dimension
two, in the squarefree family with fixed parity and leading coefficient,
\[
 \lim_{m\to\infty}\mathbb E_D\#\Surj_A(H_D,G)
 =\begin{cases}
    1,&c=1,\ \epsilon=-1,\\
    1/9,&\text{otherwise}.
   \end{cases}
\]
The same limits hold under fixed compatible positive-density cylinder
conditions.
\end{theorem}

The first calculation uses a rank-two polynomial lattice and cancellation
in the minimality sieve. At \(q=5\) we average local Salié sums over
the Fourier numerator variables. The two remaining twist calculations
reduce to two coupled linear Cartier equations. The number of variables
in these equations is at the threshold where imposing further
congruences requires an average over the polynomial columns.

The dependence on the sampling family occurs already for squarefree
binomials. Theorem~\ref{thm:digital} proves unbounded \(t\)-rank along
one subsequence, and Proposition~\ref{prop:binomial} gives zero \(t\)-rank
along a second subsequence in the same infinity type. Theorem~\ref{thm:box}
gives a different type of result for polynomial coefficient families:
for a fixed target \(M\) up to the critical total dimension, the
limiting moment is \(|M|^{-u}\) times an explicitly specified product of
finite-place factors. The factors describe principal parts with bounded
orbits under the Drinfeld action.

\section{Class modules and the Cartier adjoint}\label{sec:adjoint}

For \(z\in k_\infty\), let \(v(z)\) be its valuation at infinity
with \(v(t)=-1\). Write \(\mathfrak m^j=\{z:v(z)\ge j\}\) and
\(\res z=[t^{-1}]z\). A degree bound \(<0\) allows only the zero
polynomial, whose degree is \(-\infty\).

\begin{lemma}\label{lem:finite}
Let \(\phi_t=t+\Delta\tau\), with \(\deg\Delta=d\ge0\). Suppose
\(m\ge1\) and \(m(q-1)>d-q\). Let \(V=k_\infty/(A+\mathfrak m^{m+1})\)
with basis \(e_j=[t^{-j}]\) for \(1\le j\le m\), and define \(T\) by
\[
 Te_j=e_{j-1}+\sum_{l=1}^m[t^{jq-l}]\Delta\,e_l,\qquad e_0=0.
\]
Then \(H_\phi\simeq V/\F_q[T]e_m\), with \(t\) acting by \(T\).
\end{lemma}

\begin{proof}
Write \(\exp_\phi=\sum_{i\ge0}\alpha_i\tau^i\), with \(\alpha_0=1\).
The exponential equation gives
\(\alpha_i(t^{q^i}-t)=\Delta\alpha_{i-1}^q\). Inducting on \(i\) yields
\(\deg\alpha_i=d(q^i-1)/(q-1)-iq^i\).
For \(z\in\mathfrak m^m\),
\[
 v(\alpha_i z^{q^i})-v(z)\ge(q^i-1)m-\deg\alpha_i>0
 \qquad(i\ge1).
\]
The last inequality is equivalent to
\(m>d/(q-1)-i/(1-q^{-i})\). Since \(i/(1-q^{-i})\) is increasing, the
strongest condition is \(m(q-1)>d-q\). The higher terms are strictly
contracting on \(\mathfrak m^m\), also when evaluated on the difference
of two inputs, so successive approximation gives an isometry onto that
disc. This holds for every smaller disc \(\mathfrak m^{m+j}\) as well.

The equality \(\exp_\phi(t^jz)=\phi_t^j\exp_\phi(z)\), together with
\(k_\infty=\bigcup_{j\ge0}t^j\mathfrak m^m\), shows that
\(A+\exp_\phi(k_\infty)\) is the smallest \(\phi_t\)-stable
\(\F_q\)-subspace containing \(A+\mathfrak m^m\).
Its image in \(V\) is \(T\)-stable by applying \(\phi_t\) to the
canonical Laurent polynomial lifts. This image contains \(e_m\).
Conversely the preimage of \(\F_q[T]e_m\) is stable: \(\phi_t\) preserves
\(A\), sends \(\mathfrak m^{m+1}\) onto \(\mathfrak m^m\) by the
exponential equation on these discs, and sends the canonical lifts
into the preimage by the definition of \(T\). The two subspaces are
therefore equal. The quotient action is the one induced by \(T\).
\end{proof}

\begin{lemma}\label{lem:twist}
Let \(q\) be odd and \(D\) squarefree of degree at least one. For
\(K=k(\sqrt D)\) with integer ring \(O_K\),
\(H(C/O_K)\simeq H_{\phi^D}\).
\end{lemma}

\begin{proof}
Put \(\omega=\sqrt D\). The integral basis is \(1,\omega\), since
\(D\) is squarefree and \(2\) is a unit, and the same decomposition
holds over \(k_\infty\). We have
\[
 C_t(\omega x)=\omega(tx+D^{(q-1)/2}x^q).
\]
The series \(\omega^{-1}\exp_C(\omega x)\) has linear term \(x\) and
satisfies the exponential equation for \(\phi^D\), so uniqueness
identifies the two series. The involution splits the class module
into its two eigenspaces since \(2\) is invertible. The invariant
summand is \(H_C=0\) by Lemma~\ref{lem:finite} with \(d=0,m=1\).
The other summand is \(H_{\phi^D}\) after division by \(\omega\).
\end{proof}

For \(d\ge1\), write \(d=(q-1)m+c\), \(1\le c\le q-1\).
This \(m\) is the least integer satisfying the valuation inequality in
Lemma~\ref{lem:finite}. When \(d=n(q-1)/2\) and \(n\ge3\), it is
\(\lfloor(n-1)/2\rfloor\).

\begin{lemma}\label{lem:period}
For the rank-one model \(t+\Delta\tau\) with \(d=(q-1)m+c\),
a nonzero period lies in \(k_\infty\) if and only if \(c=1\) and
\(\lc(\Delta)=-1\). In this case, for \(m\ge1\),
\(Te_m=([t^{d-1}]\Delta)e_m\) and \(\dim_{\F_q}H_\phi=m-1\).
Among odd-characteristic quadratic twists the period case is precisely
\(q=3\), \(n\) odd and \(\lc(D)\) nonsquare.
\end{lemma}

The period criterion also appears in Anglès, Pellarin and Tavares Ribeiro
\cite[Lemma~6.8]{APTR}.
\begin{proof}
Over the completed algebraic closure choose \(u^{q-1}=\Delta\).
Since \(C_t(uz)=u\phi_t(z)\), uniqueness of the normalized
exponential gives \(\exp_\phi(z)=u^{-1}\exp_C(uz)\).
By \cite[arXiv:math/0506078v2, \S~1.2.1, p.~3]{Papanikolas},
writing \(t\) for \(\theta\), we have
\[
 \ker\exp_C=\widetilde\pi A,\qquad
 \widetilde\pi=t\lambda\prod_{i\ge1}(1-t^{1-q^i})^{-1},
 \qquad \lambda^{q-1}=-t .
\]
The product converges to a principal unit of \(k_\infty\).
Thus \(u^{-1}\widetilde\pi A\) contains a nonzero element of
\(k_\infty\) exactly when \(\lambda/u\in k_\infty\), since every
nonzero element of \(A\) is invertible in \(k_\infty\).
As all \((q-1)\)-st roots of unity lie in \(\F_q\), this is
equivalent to \(-t/\Delta\in(k_\infty^\times)^{q-1}\).
Every principal unit is a \((q-1)\)-st power by Hensel's lemma,
and \((\F_q^\times)^{q-1}=\{1\}\). The valuation of \(-t/\Delta\)
is \(d-1\) and its leading coefficient is \(-1/\lc(\Delta)\),
giving exactly \(c=1\) and \(\lc(\Delta)=-1\).
In this case, for \(m\ge1\), the matrix formula gives
\(Te_m=(1+\lc(\Delta))e_{m-1}+([t^{d-1}]\Delta)e_m\).
With \(\lc(\Delta)=-1\) this is \(([t^{d-1}]\Delta)e_m\), so
\(\F_q[T]e_m=\F_q e_m\) and \(\dim_{\F_q}H_\phi=m-1\) by
Lemma~\ref{lem:finite}.
Finally \(n(q-1)/2\) is congruent either to zero or to
\((q-1)/2\) modulo \(q-1\). The residue \(1\) occurs only at \(q=3\)
with \(n\) odd, and Euler's criterion gives the leading-unit test.
\end{proof}

The \(q\)-Cartier operator also occurs in the cyclotomic calculation
of Anglès and Taelman \cite[Theorem~1 and equation~(1), p.~2]{AT}.
In their setting, if
\(\Lambda\) is the Carlitz \(\mathfrak p\)-torsion, \(R\) is the
integer ring of its splitting field, and \(\Gamma\) is its Galois
group, their theorem gives a natural \((A/\mathfrak p)[\Gamma]\)-map
\(\Hom_A(H(C/R),\Lambda)\to (A/\mathfrak p)\otimes_{\F_p}(\operatorname{Pic}R)[p]\)
with cyclic kernel and cokernel. If \(\mathfrak q\) is the unique
prime of \(R\) above \(\mathfrak p\), their equation~(1) is the sequence
\[
 0\longrightarrow \Hom_A(H(C/R),\Lambda)
 \longrightarrow (A/\mathfrak p)\otimes_{\F_q}\Omega_R^{C_q=1}
 \longrightarrow \Omega_R/\mathfrak q^{q^d}\Omega_R .
\]
Here \(d=\deg\mathfrak p\) and \(\Omega_R\) denotes the Kähler
differentials over \(\F_q\).

For a Laurent series over \(\F_q\) put
\[
 C_q\left(\sum_j w_jt^j\right)=\sum_j w_{q(j+1)-1}t^j .
\]
Then \(\res(zC_q(w))=\res(z^qw)\), since both sides are the finite
sum of \(z_lw_{ql-1}\) over the coefficients \(z_l=[t^{-l}]z\).
The operator extends to rational functions through the decomposition
into \(t^i k^q\), \(0\le i<q\), and satisfies
\(C_q(f^qw)=fC_q(w)\).

\begin{proposition}\label{prop:adjoint}
Let \(d=(q-1)m+c\ge1\), \(1\le c\le q-1\), and
\(L_\Delta f=tf+C_q(\Delta f)\). The \(A\)-module \(H_\phi^\vee\),
with the transpose action on the \(\F_q\)-dual, is the torsion of
\(A\) with \(t\) acting by \(L_\Delta\). This is the largest
\(L_\Delta\)-stable subspace of \(A_{\le m-2}\).
For each finite \(A\)-module \(G\) with \(t\)-action \(T_G\),
\begin{equation*}\tag{2.1}
 \Hom_A(H_\phi,G)
 \simeq \{F\in A_{\le m-2}\otimes_{\F_q} G:
         C_q(\Delta F)=(T_G-t)F\}.
\end{equation*}
A homomorphism is surjective exactly when the coefficients of \(F\)
span \(G\). For the smooth projective curve \(X:y^2=D\) of genus
\(m\) with \(D\) squarefree of degree at least three, the dual of its
Carlitz class module is the largest \(W\subset H^0(X,\Omega_X^1)\)
with \(tW\subset H^0(X,\Omega_X^1)\) and \((t+C_X)W\subset W\).
Here \(C_X\) is the \(q\)-Cartier operator, the appropriate iterate
of the \(p\)-Cartier operator.
\end{proposition}

\begin{proof}
The bound \(\deg C_q(w)\le\lfloor(\deg w+1)/q\rfloor-1\) shows
that \(\deg L_\Delta f=\deg f+1\) for \(\deg f\ge m-1\).
Indeed \(d+1-2q<(q-1)\deg f\) in this range because \(c<q\).
For \(\deg f\le m-2\), the same bound gives
\(\deg L_\Delta f\le m-1\). An element of maximal degree in any
finite-dimensional stable subspace must therefore have degree at
most \(m-2\). Conversely, each element in such a subspace is
killed by a characteristic polynomial. The orbit of a torsion
element spans a finite-dimensional stable subspace, proving the
torsion description.

For \(m\ge1\), the pairing \(\res(f\widehat v)\) on
\(A_{\le m-1}\times V\) is well-defined since the products with \(A\)
have zero residue and the products with \(\mathfrak m^{m+1}\) have
valuation at least two. It is perfect since
\(\res(t^ie_j)=[i=j-1]\). The transpose of \(T\) is \(L_\Delta\)
truncated to degree at most \(m-1\), by residue adjunction on
the basis \(e_j\). The annihilator of \(\F_q[T]e_m\) is the
largest transpose-stable subspace of \(e_m^\perp=A_{\le m-2}\).
On this subspace the transpose equals \(L_\Delta\). Finite
\(A\)-modules are also noncanonically self-dual, by the cyclic
decomposition and the perfect pairing on each \(A/(a)\) given by
the top coefficient of the reduced product.

A map \(\psi:V\to G\) descends and is \(A\)-linear exactly when
\(\psi(e_m)=0\) and \(\psi T=T_G\psi\). Form
\(F=\sum_{j=1}^m t^{j-1}\psi(e_j)\). The first condition is the
degree bound, and coefficient comparison in the second gives
(2.1) with no truncation by the degree estimate. The coefficient
span is the image. If \(m=0\), then \(d\le q-1\). The same degree
estimate shows that the torsion is zero, and
Lemma~\ref{lem:finite} with radius \(1\) gives \(H_\phi=0\).

On \(X\), the forms \(t^i\,dt/y\) for \(0\le i\le m-1\)
give the regular differential basis. Regularity on the affine
curve follows by using \(y\) as a parameter at a zero of \(D\).
At infinity the forms in the displayed range are regular, by
the pole orders of \(t,y,dt\) in the odd- and even-degree
models, and the genus count makes them a basis. The identity
\(y^{q-1}=D^{(q-1)/2}\) gives
\[
 C_X(f\,dt/y)
 =y^{-1} C_X(fy^{q-1}\,dt)
 =C_q(\Delta f)\,dt/y .
\]
The forms whose multiples by \(t\) are regular correspond to
\(A_{\le m-2}\). Apply the first part and Lemma~\ref{lem:twist}.
\end{proof}

\begin{lemma}\label{lem:relative}
Suppose \(\Delta=h^{q-1}\Delta'\), with \(h\) monic, and let \(G\) be a finite \(A\)-module. Multiplication
by \(h\) identifies \(h^{-1}A\) equipped with \(L_{\Delta'}\) with
\(A\) equipped with \(L_\Delta\). If \(h\) is squarefree, then
\begin{equation*}\tag{2.2}
 \#\Hom_A(H_{t+\Delta\tau},G)
 \le |G|^{\omega(h)}\#\Hom_A(H_{t+\Delta'\tau},G).
\end{equation*}
\end{lemma}

\begin{proof}
The operator identity follows from \(C_q(h^qw)=hC_q(w)\).
The quotient of the two torsion modules embeds into
\(h^{-1}A/A\). When \(h\) is squarefree, partial fractions
decompose the latter as \(\bigoplus_{P\mid h} P^{-1}A/A\).
Each summand is stable since
\(C_q(\Delta'g/P)=P^{-1}C_q(\Delta'gP^{q-1})\).
The residue pairing of \(A/P\) against \(P^{-1}A/A\) is
perfect: its value on \(x,g/P\) is the top coefficient of
\(xg\bmod P\). It identifies the principal-part summand with
the dual of \(\psi(A/P)\) by residue adjunction, where
\(\psi_t=t+\Delta'\tau\).
This latter module is cyclic. For a prime \(\ell\) of \(A\),
if \(\Delta'\not\equiv0\bmod P\) the additive polynomial
\(\psi_\ell\bmod P\) is nonzero of degree at most
\(q^{\deg\ell}\), so the \(\ell\)-torsion has dimension at most
one over \(A/\ell\). In the other case the action on \(A/P\)
is ordinary multiplication. Both give cyclicity.
The argument includes constant \(\Delta'\), whose class module
and adjoint torsion are zero by Lemma~\ref{lem:finite} and the
degree estimate. Duality and left exactness of
\(\Hom_A(G^\vee,-)\) now give (2.2), since a map from
\(G^\vee\) into each cyclic summand has at most \(|G|\) choices.
\end{proof}

\section{The power-free linear family}\label{sec:linear}

Fix \(q\ge3\), \(\epsilon\in\F_q^\times\), \(\alpha\in\F_q\)
and \(1\le c\le q-1\). Let \(\mathcal F_q(d,\epsilon)\) be the
polynomials of degree \(d=(q-1)m+c\) and leading coefficient
\(\epsilon\) with no prime divisor to exponent at least \(q-1\).
Put \(G=A/(t-\alpha)\) and \(N_\epsilon=[c=1,\ \epsilon=-1]\).

\begin{theorem}\label{thm:linear}
As \(m\to\infty\) in this family,
\[
 \mathbb E_\Delta\#\Hom_A(H_{t+\Delta\tau},G)
 =1+q^{-1}+N_\epsilon(1-q^{-1})
 +O_q\bigl(m^{\max(4,q-1)}q^{-\delta_qm}\bigr),
 \qquad \delta_q=\frac{(q-2)^2}{q(2q-1)}.
\]
\end{theorem}

\subsection{Fourier expansion of the sieve}

Use the polynomial Möbius function \(\mu\) and a nontrivial additive
character \(\psi:\F_q\to\mathbb C^\times\). For a monic \(h\) set
\(\kappa=(q-1)\deg h\), \(d'=d-\kappa\). The average \(M_h\)
of the Hom count is over \(\Delta=h^{q-1}\Delta'\) with
\(\Delta'=\epsilon t^{d'}+x\) uniform in \(x\in A_{<d'}\).
Möbius inversion gives
\[
 (1-q^{2-q})\mathbb E_{\mathcal F_q(d,\epsilon)}\#\Hom_A(H_\phi,G)
 =\sum_{\kappa\le d}\mu(h)q^{-\kappa}M_h
\]
for \(d\ge q-1\). Indeed the indicator is
\(\sum_{h^{q-1}\mid\Delta}\mu(h)\) and the polynomial count is
\(q^d(1-q^{2-q})\), using
\(\sum_{\deg h=j}\mu(h)=1,-q,0\) for \(j=0,1,j\ge2\).

For \(u\in A_{<m}\) put \(z=t^{-m}u\), and set
\[
 \begin{split}
 S_h(u)&=\{F\in A_{\le m-2}:h^{q-1}Fz^q\in A+\mathfrak m^{d'+1}\},\\
 R_F&=(\alpha-t)F-\epsilon C_q(h^{q-1}t^{d'}F),\\
 W_h(u)&=\sum_{F\in S_h(u)}\psi\bigl(\res(zR_F)\bigr).
 \end{split}
\]
The equation (2.1) is \(C_q(h^{q-1}xF)=R_F\) in
\(A_{\le m-1}\). Its dual is the span of \(t^{-1},\dots,t^{-m}\)
under the residue pairing. Fourier orthogonality counts its
solutions in \(x\) by
\[
 q^{d'-m}\sum_{z:\,\res(zC_q(h^{q-1}xF))=0\ \forall x}
                   \psi(-\res(zR_F)).
\]
In the indexing condition the adjoint pairing is
\(\res(xh^{q-1}Fz^q)\). Its vanishing for all \(x\in A_{<d'}\)
is exactly the vanishing of coefficients at \(t^{-1},\ldots,t^{-d'}\).
After division by \(q^{d'}\) and summation over \(F\), this gives
\[
 M_h=q^{-m}\sum_{u\in A_{<m}}W_h(u),\qquad
 \res(zR_F)=[t^{m-1}]u(\alpha-t)F
  -\epsilon[t^{mq-1}]u^qh^{q-1}t^{d'}F.
\]
We may use either sign for \(\psi\), since a sum over \(S_h(u)\)
is \(|S_h(u)|\) for a zero functional and zero otherwise.
Multiplication by \(t^{mq}\) gives the equivalent description
\begin{equation*}\tag{3.1}
 F\in S_h(u)\iff h^{q-1}Fu^q\equiv R\pmod{t^{mq}}
        \quad\text{for some }\deg R\le m-c-1+\kappa.
\end{equation*}
In particular \(W_h(0)=q^{m-1}\), and \(W_h(u)=1\) if \(S_h(u)=\{0\}\).

\subsection{The polynomial lattice}

For \(u\in A_{<m}\) let
\(\Lambda(u)=\{(f,g)\in A^2:uf\equiv g\bmod t^m\}\).
It has index \(q^m\), by the map \((f,g)\mapsto uf-g\bmod t^m\).
Use height \(\max(\deg f,\deg g)\), and let
\(v_1=(b,g_1)\) be a nonzero vector of minimal height \(\lambda\).
Since \((1,u)\in\Lambda(u)\), \(\lambda<m\) and \(b\ne0\).
Normalize \(b\) to be monic.

Every vector \(w\in\Lambda(u)\) of height \(<m-\lambda\)
is a multiple of \(v_1\) over \(A\). Otherwise their determinant
would have degree \(<m\) although their full-rank sublattice has
index at least \(q^m\). Once they are on the same rational line,
minimality ensures \(v_1\) generates the intersection of that line
with \(\Lambda(u)\). In particular the normalized vector is
unique when \(\lambda<m/2\). Also, if
\(a=(ub-g_1)/t^m\), then \(\gcd(a,b)=1\): a common prime divides
\(g_1\) and dividing the congruence by it gives a shorter vector.

For a given \(f\ne0\) of degree \(<m\) and given \(g\), the congruence
has at most \(q^{v_t(f)}\) solutions \(u\in A_{<m}\). Summing over
\(\deg f,\deg g\le j\) and grouping \(f\) by \(v_t(f)\) gives
\(\#\{u:\lambda\le j\}\le(j+1)q^{2j+2}\). Likewise, for fixed monic
\(b\), there are at most \(q^{\deg b+1+v_t(b)}\) possibilities for
\(u\) having such a minimal vector with \(\deg g_1\le\deg b\).

\begin{lemma}\label{lem:rank}
Let \(h\) be monic squarefree and \(u\ne0\). If \(S_h(u)\ne\{0\}\),
then \(\lambda\le\deg h+(m-2)/q\). Assume
\((2q-1)\deg h\le(q-2)m+2\), and write
\[
 l=\deg g_1-\deg b,\qquad b_h=b^q/\gcd(b^q,h^{q-1}),\qquad
 D_h=\begin{cases}m-2&l<0,\\m-c-1-ql&l\ge0.\end{cases}
\]
Use \(l=-\infty\) if \(g_1=0\). Then
\(S_h(u)=\{F:b_h\mid F,\ \deg F\le D_h\}\). The weight \(W_h(u)\)
is \(q^{\max(0,D_h-\deg b_h+1)}\) when \(l<0\) or when
\(c=1,l=0,\epsilon=-1\). In the other cases it is
\([D_h<\deg b_h]\).
\end{lemma}

\begin{proof}
Take \(F\ne0\) in (3.1), multiply by \(h\), and split
\(F(hu)^q\equiv hR\bmod t^{mq}\) by the \(q\) exponent classes.
Write \(F=\sum_{i<q}t^iF_i(t^q)\) and similarly for \(hR\).
Then \((hF_i,(hR)_i)\in\Lambda(u)\). Some \(F_i\ne0\), and
both coordinates have degree at most \(\deg h+(m-2)/q\),
using \(\deg R\le m-c-1+\kappa\).

Suppose first \(\lambda\le\deg h+(m-2)/q\). The assumed bound on
\(\deg h\) implies \(q\deg b<d'+1\) and
\(\kappa+q\deg g_1\le(q-1)m+1\), by bounding each degree by \(\lambda\).
Write \(z=(a+t^{-m}g_1)/b\). For \(F\in S_h(u)\) express
\(h^{q-1}Fz^q=P_0+E\) with \(P_0\in A\), \(v(E)\ge d'+1\).
Then
\[
 h^{q-1}Fa^q-b^qP_0=b^qE-h^{q-1}Fg_1^qt^{-mq}.
\]
Both terms on the right have positive valuation, by the two
degree inequalities and \(\deg F\le m-2\). The left is a
polynomial, so both sides vanish. Coprimality of \(a,b\)
gives \(b_h\mid F\). With \(B=h^{q-1}F/b^q\in A\),
the error is \(Bg_1^qt^{-mq}\). Its required valuation is
equivalent to \(\deg F\le m-c-1-ql\) when \(g_1\ne0\).
For \(l<0\) the bound holds automatically from \(\deg F\le m-2\).
Conversely the divisibility and degree conditions yield the
decomposition \(Ba^q+Bg_1^qt^{-mq}\) with the required valuation.

For every prime of \(b\) the divisibility forces
\(v_P(F)\ge qv_P(b)-(q-1)\ge v_P(b)\). Thus \(b\mid F\).
Substitution into the phase removes the terms containing \(t^ma\):
\[
 \res(zR_F)=[t^{m-1}](\alpha-t)g_1F/b
           -\epsilon[t^{m-c-1+\kappa}](g_1^qB).
\]
For \(l<0\), both terms are zero by degree. For \(l\ge0\)
the degree of the first polynomial is at most
\(m-c-(q-1)l\), with equality to \(m-1\) possible only for
\((c,l)=(1,0)\). The second coefficient is
\(\lc(g_1)^q[t^{D_h}]F\) since \(b,h\) are monic.
Thus for \(l\ge0\) the phase is
\(-\epsilon\lc(g_1)^q[t^{D_h}]F\), except when \(c=1,l=0\)
where it is \(-(1+\epsilon)\lc(g_1)[t^{D_h}]F\).
The functional \([t^{D_h}]\) is nonzero on the multiple space
precisely when \(D_h\ge\deg b_h\). This proves the weight formula
in the stated range.

Finally, if \(\lambda>\deg h+(m-2)/q\), the first assertion gives
\(S_h(u)=\{0\}\). When \(\lambda=\deg b\), the inequality gives
\(\deg b_h\ge q\deg b-\kappa\ge m-1>D_h\). When
\(\lambda=\deg g_1\ge\deg b\), it gives
\(D_h-\deg b_h\le m-c-1-q\deg g_1+\kappa\le-c-\deg h<0\).
The same formulas therefore give \(S_h(u)=\{0\}\) and \(W_h(u)=1\).
\end{proof}

\subsection{Evaluation of the mean}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Truncate the Möbius sum at degree \(Y\ge1\) satisfying
\((2q-1)Y\le(q-2)m+2\), and suppose \(m\ge4\).
By (2.2), \(M_h\le q^{\omega(h)}B(d')\), where \(B(d')\)
is the unrestricted mean Hom count for degree \(d'\).
This is bounded by a constant depending only on \(q\).
For \(d'=0\) the count is one, and for bounded \(m'\) in
\(d'=(q-1)m'+c'\) use \(\dim H\le m'\) for \(m'\ge1\).
For larger \(m'\), the Fourier formula with \(h=1\) bounds
\(B(d')\) by \(q^{-m'}\sum_u|S_1(u)|\).
Nontrivial terms with \(u\ne0\) have height \(\lambda\le(m'-2)/q\)
and \(|S_1(u)|\le q^{m'-1-q\lambda}\), by the two formulas
for \(D_h\). The lattice count gives
\[
 \sum_u |S_1(u)|\le q^{m'-1}+q^{m'}
       +\sum_{j\ge0}(j+1)q^{2j+2}q^{m'-1-qj}\ll_q q^{m'} .
\]
The bound for the tail now follows from
\(\sum_{\deg h=e}q^{\omega(h)}\le\binom{e+q-1}{q-1}q^e\),
by the Euler product \((1-qx)^{-q}\). Its size is
\(O_q(Y^{q-1}q^{-(q-2)Y})\).

For the truncated sum write
\(\widehat S(u)=\sum_{\deg h\le Y}\mu(h)q^{-\kappa}W_h(u)\) and
\(\lambda_Y=Y+(m-2)/q\). The sum of the sieve coefficients
is \(B_0=1-q^{2-q}\).
At \(u=0\), \(\widehat S(u)=B_0q^{m-1}\).
For \(u\ne0\) with \(\lambda>\lambda_Y\) it is \(B_0\).
In the period case, the \(q-1\) vectors with \(b=1\) and \(l=0\)
are exactly the nonzero constants \(u\), and each gives
\(\widehat S(u)=B_0q^{m-1}\).

For \(u\ne0\) of rational type \(l<0\), or of period type
\((c,l,\epsilon)=(1,0,-1)\), suppose \(b\ne1\) and
\(q\deg b\le m-1\). Its weight summed over \(h\) is
\[
 q^{m-1-q\deg b}\mathcal T(b,Y),\qquad
 \mathcal T(b,Y)=\sum_{\deg h\le Y}\mu(h)|h|^{1-q}
                                         |\gcd(b,h)|^{q-1}.
\]
Here \(|h|=q^{\deg h}\). Decompose \(h=h_1h_2\) with
\(h_1\mid\operatorname{rad}(b)\) and \((h_2,b)=1\).
The \(h_1\)-factor of the weight is precisely \(\mu(h_1)\).
The full \(h_2\)-sum is independent of \(h_1\) and cancels
because \(\sum_{h_1\mid\operatorname{rad}(b)}\mu(h_1)=0\).
The absolute tail of the \(h_2\)-sum beyond degree \(Z\)
is \(O_q(q^{-(q-2)Z})\) for \(Z\ge0\), and \(O_q(1)\) for
\(Z<0\). Therefore
\[
 |\mathcal T(b,Y)|\ll_q 2^{\omega(b)}q^{-(q-2)(Y-\deg b)^+}.
\]
The fixed-\(b\) lattice count applies because \(l\le0\).
Grouping by \(j=\deg b\) bounds the normalized sum of these
terms by
\[
 \ll_q\sum_{j\ge1}(j+1)^3q^{-(q-2)j-(q-2)(Y-j)^+}
      \ll_q Y^4q^{-(q-2)Y}.
\]
For the polynomial factor in the first bound, group monic \(b\)
by \(v_t(b)\) and use
\(\sum_{\deg f=i}2^{\omega(f)}\le(i+1)q^i\), the coefficient
bound from \((1-qx)^{-2}\).

For the remaining vectors of rational or period type with
\(q\deg b>m-1\) and \(\lambda\le\lambda_Y\),
\(W_h(u)\le q^{(q-1)Y}\) since \(\deg b_h\ge q\deg b-\kappa\).
For the other types \(0\le W_h(u)\le1\).
Their contribution, including the subtracted baseline \(B_0\)
for all vectors of height at most \(\lambda_Y\), is bounded by
\[
 O_q\left(m^2q^{-m+2\lambda_Y+2+(q-1)Y}\right)
 =O_q\left(m^2q^{-(1-2/q)m+(q+1)Y}\right).
\]
The baseline and the two exceptional contributions combine to
\(B_0(1+q^{-1}+N_\epsilon(1-q^{-1}))+O_q(q^{-m})\).

Take \(Y=\lfloor (q-2)m/(q(2q-1))\rfloor\).
For large \(m\) this is at least one and satisfies the degree
bound. The exponents \(-(q-2)Y\) and
\(-(1-2/q)m+(q+1)Y\) both equal \(-\delta_qm+O_q(1)\).
Combining the two tails and dividing by \(B_0>0\) proves the claim.
\end{proof}

For a simple \(G\) every nonzero homomorphism is surjective.
Apply Theorem~\ref{thm:linear} at \(q=3\) with \(\Delta=D\) and
\(m=\lfloor(n-1)/2\rfloor\). The exponent becomes
\(3^{-n/30}\) up to a bounded factor. Lemmas~\ref{lem:twist}
and \ref{lem:period} prove the identification and dimension
assertion in Theorem~\ref{thm:q3}.

\section{The quadratic Gauss calculation at five}

\subsection{The Fourier sum and its positivity}\label{the-fourier-sum-and-its-positivity}

In Sections~4--5 write \(n=2m+c,\ c\in\{1,2\},\ e=(q-1)/2\),
and use \(H_D=H_{t+D^e\tau}\) also for nonsquarefree nonzero \(D\).
The quadratic integer-ring identification is used for squarefree \(D\).
In Section~4 start with odd \(q\ge5\) and \(m\ge1\).
For bounded smaller degrees in the all-polynomial bounds, use
the finite quotient of Lemma~\ref{lem:finite}.
Fix \(P_0=t-\alpha\), and choose a nontrivial additive character \(\psi\) of \(\mathbb F_q\). Let
\[
                   Z_m=\bigoplus_{i=1}^m\mathbb F_q t^{-i}.
\]
For \(z\in Z_m\), put
\[
 S_z(D)=q^{-m}\sum_{0\ne F\in A_{<m-1}}
       \psi\!\left(\operatorname{res}
                F\{D^e z^q+(t-\alpha)z\}\right).
 \tag{4.1}
\]
By (2.1) and orthogonality,
\[
               \#\operatorname{Surj}(H_D,A/P_0)=\sum_{z\in Z_m}S_z(D).
 \tag{4.2}
\]

There is a useful positivity statement that is lost if one immediately takes absolute values of the \(D\)-sums. Define
\[
 E_z(D):\quad D^e z^q+(t-\alpha)z\in A+\mathfrak m^m .
\]
Then
\[
           S_z(D)=q^{-1}\mathbf 1_{E_z(D)}-q^{-m}.
 \tag{4.3}
\]
In particular, for \textbf{any} subset of the dual variables,
\[
 \left|\sum_{z\in\mathcal U}S_z(D)\right|
                \le \#\operatorname{Surj}(H_D,A/P_0)+1.
 \tag{4.4}
\]
This will allow the squarefree sieve to be truncated on the difficult sector.

Notice also that \(S_0=q^{-1}-q^{-m}\).

\subsection{The Farey partition}\label{the-farey-partition}

Put \(K=\lfloor m/2\rfloor\).

Every \(z\in Z_m\) has a unique representation, modulo \(\mathfrak m^{m+1}\), of the form
\[
           z=\frac ab+\gamma,\qquad
            b\text{ monic},\quad (a,b)=1,\quad \deg a<\deg b=j\le K,
 \tag{4.5}
\]
where either \(\gamma=0\), or
\[
             \gamma=t^{-m}v,\qquad
             \deg v=\ell\le m-K-1-j .
 \tag{4.6}
\]
The zero fraction has \(b=1,a=0\).

Indeed, impose the \(K\) conditions that the first \(K\) negative coefficients of \(bz\) vanish, on a polynomial \(b\) of degree \(\le K\). There is a nonzero solution. Taking its polynomial part, dividing by \(b\), and reducing the fraction gives (4.5). Two distinct such fractions differ by a rational function of valuation at most the sum of their denominator degrees, which is incompatible with the requisite error valuations. The remaining digits are exactly (4.6).

We use \(\ell=0\) as a bound for the separate possibility \(\gamma=0\). Multiplicities in estimates then change by at most a fixed factor. In all cases \(j+\ell\le K\).

Call \(j+\ell\) the \textbf{Farey complexity} of \(z\) in this partition.

Replacing \(z\) by the Laurent series in (4.5) does not affect (4.1). Indeed the error has valuation at least \(m+1\), and the degrees in (4.1) give the required strict inequalities after taking its \(q\)-th power.

\subsection{Exact exclusion at small complexity}\label{exact-exclusion-at-small-complexity}

\begin{lemma}\label{lem:small-arcs}

If \(D\) is squarefree, \(z\ne0\), and
\[
                        q(j+\ell)+ec+1\le m,
 \tag{4.7}
\]
then \(E_z(D)\) is false.

\end{lemma}\begin{proof}

If \(\gamma\ne0\), the valuation of \(D^e\gamma^q\) is
\[
                           m-q\ell-ec.
\]
The valuation of \((t-\alpha)\gamma\) is \(m-\ell-1\), strictly larger. Under (4.7), pair with the allowed polynomial
\[
                    F=b^q t^{m-q\ell-ec-1-qj}.
\]
It kills the finite fraction contribution to the residue, and detects exactly the nonzero leading coefficient of the infinite contribution. Thus \(E_z(D)\) is impossible.

For \(\gamma=0\), the test polynomials distinguish every residue class modulo \(b^q\), so \(E_z(D)\) implies
\[
             a^qD^e+(t-\alpha)a b^{q-1}\equiv0\pmod {b^q}.
 \tag{4.8}
\]
For any prime \(R^u\Vert b\), this requires
\[
                         v_R(D^e)\ge(q-1)u,
\]
hence \(v_R D\ge2u\). Squarefreeness forces \(b=1\), contrary to \(z\ne0\).
\end{proof}

\subsection{Finite completion and the infinite-place integral}\label{finite-completion-and-the-infinite-place-integral}

We first set up the estimates for a general \(e\), retaining the notation needed for the \(q=5\) sieve.

Let \(D=h^2 D_0\), with \(h\) monic of degree \(r\), and put
\[
            N=n-2r,\qquad H=h^{q-1}F.
\]
The free coefficients of \(D_0\) have length \(N\).

The finite part of the phase in (4.1) is
\[
       \psi\operatorname{res}\left(
            \frac{a^qH D_0^e}{b^q}+\frac{(t-\alpha)aF}{b}\right).
\]
Complete the first summand in the finite ring \(A/b^q\). Its normalized Fourier transform is
\[
 G_b(a,B)=\frac1{|b|^q}\sum_{X\bmod b^q}
       \psi\operatorname{res}\frac{a^qH X^e-BX}{b^q}.
 \tag{4.9}
\]
Fourier inversion inserts the linear phase \(BD_0/b^q\).

For a nonzero \(F\), write
\[
                      \deg F=m-2-s,\qquad s\ge0 .
\]
When \(\gamma\ne0\), the other nonlinear phase in \(D_0\) involves just the top
\[
                        L=q\ell+ec-1-s
 \tag{4.10}
\]
digits below the prescribed leading digit when \(L\ge0\), that is, \(L+1\) digits including the leading one. For \(\gamma=0\) there is no such phase. Set \(L_+=0\) in this case. Otherwise put \(L_+=\max(0,L)\).

For the moment take no extra cylinder condition. Averaging over the free low digits of \(D_0\) shows that a nonzero \(B\) must satisfy
\[
                  \deg B<U,\qquad
              U=qj-N+\min\{N,L_+\}.
 \tag{4.11}
\]
If \(U\le0\) there is no such nonzero frequency.

For later use allow a fixed cylinder restriction on \(h^2D_0\). At finite places expand its indicator in characters on a fixed modulus \(J\). Each term shifts \(B/b^q\) to \(B/b^q+C/J\). The effective frequency is then
\[
                         B^\natural=JB+Cb^q.
\]
The support bound for \(\deg B^\natural\) is (4.11) with the addition of \(\deg J+O(1)\), where the other constant allows a fixed number of top digits. The number of terms of this Fourier expansion is bounded independently of \(m,h\). At a prime outside \(J\), \(B\) is just a fixed unit times \(B^\natural\) modulo the corresponding prime power of \(b^q\).

We will separate the frequency \(B^\natural=0\) from all the others.

\subsubsection{Local integral estimates used below}\label{local-integral-estimates-used-below}

For the rest of this section \(q=5\), \(e=2\) and
\(\theta=1/2\). For a prime \(R\) of norm \(Q\), let \(\Psi\) be
primitive modulo \(R^w\). Then
\[
 \left|\mathbb E_{X\bmod R^w}\Psi(A_1X^2-B_1X)\right|
 \le Q^{-w/2+\min(w,v_RB_1)/2}. \tag{4.12}
\]\[
 \left|\mathbb E_X\Psi(A_1X^2)\right|=Q^{-(w-v_RA_1)^+/2}. \tag{4.13}
\]
Indeed for \(d=\min(w,v_RA_1)\) translation by multiples of
\(R^{w-d}\) makes the first sum zero unless \(R^d\mid B_1\).
When nonzero, remove \(R^d\) and complete the square at
conductor \(w-d\). At positive conductor \(v\) the
unnormalized Gauss sum has squared modulus \(Q^v\), by changing
variables in the double sum to \(X-Y,X+Y\) and applying
orthogonality. At zero conductor the normalized sum is one.
This proves (4.12) and (4.13).

The infinite-place version, with the leading coefficient prescribed and nonzero, is
\[
 \left|\mathbb E_{D_0}
          \psi\operatorname{res}(\gamma^q H D_0^e+\delta D_0)\right|
       \ll_q q^{-\theta L_++(L_+-N)^+},
 \tag{4.14}
\]
provided the low-digit support condition holds. A fixed number of prescribed high digits changes the constant. Indeed, reverse the polynomial in the uniformizer \(\pi=1/t\), and complete the missing high-place digits if \(L_+>N\). For the quadratic phase on free digits indexed \(1,\ldots,L_+\)
the entries with indices \(i+j>L_+\) vanish. The antidiagonal
\(i+j=L_+\) has a fixed nonzero coefficient, so the rank is
at least \(L_+-1\). Orthogonality on the radical and completion
of squares on its complement give the bound \(q^{-(L_+-1)/2}\).
Imposing the missing digits as zeros by additive characters
and normalizing costs \(q^{(L_+-N)^+}\). Prescribing a fixed
number of other digits costs only a fixed factor. If \(L_+=0\)
the trivial bound suffices.

We will use the consequence
\[
 U+(L_+-N)^+\le qj-N+L_++O(1)
 \tag{4.15}
\]
for the nonzero frequencies, with the constant allowing the fixed cylinder.

\subsection{The zero effective frequency is harmless away from the small arcs}\label{the-zero-effective-frequency-is-harmless-away-from-the-small-arcs}

It is useful to do this before the harder nonzero frequencies.

From (4.13),
\[
 |G_b(a,0)|\le C_q^{\omega(b)}
                    q^{-qj/e}\,|\gcd(H,b^q)|^{1/e}.
\]
For a shifted finite cylinder and zero effective frequency, the same bound holds away from its finitely many prime divisors. At those primes \(B/b^q=-C/J\) leaves a fixed linear term, and the proof of (4.12)--(4.13) shows that a linear term leaves the local quadratic Gauss sum either zero or of normalized modulus \(Q^{-(w-d)/2}\), \(d=\min(w,v_RA_1)\), which is the value in (4.13); so the same bound holds there as well.

For fixed degree \(m-2-s\), the probability that a nonzero \(F\) is divisible by a specified monic polynomial \(d\) is at most \(|d|^{-1}\). Hence
\[
 \mathbb E_F|\gcd(H,b^q)|^{1/e}
             \le q^{2r} C_q^{\omega(b)} .
\]
The usual polynomial factor bound
\[
               \sum_{\deg b=j} C^{\omega(b)}
                         \ll_C q^j(j+1)^{O_C(1)}
 \tag{4.16}
\]
follows by majorising the Euler product by that of an integer power of \(\zeta_A\).

Combining (4.14) with the counts of \(a,b,\gamma,F\), the absolute value of the zero-frequency contribution for fixed \(j,\ell,s\) is at most
\[
 (j+1)^{O_q(1)}
 q^{\,2r-j/e+\ell-s-\theta L_++(L_+-N)^+ +O_q(1)}.
 \tag{4.17}
\]

When \(L_+\le N\), this decays geometrically in \(j,\ell,s\), apart from the harmless \(q^{2r}\) factor, since \(q\theta>1\). For \(L_+>N\) its exponent is at most
\[
          O_q(1)+4r-j/e+\{1+(1-\theta)q\}\ell-2m-s .
 \tag{4.18}
\]
In particular, at \(q=5\), this is exponentially small for all \(j+\ell\le K\) when \(r=O(\log m)\).

It follows that for \(q=5\), on \(j+\ell>\kappa m\), where \(\kappa>0\) is any fixed sufficiently small number, the entire zero-effective-frequency term is exponentially small, uniformly for \(r=O(\log m)\). The same calculation bounds its sum over all \(j,\ell\) by a constant when \(h=1\).

\subsection{\texorpdfstring{The numerator average at \(q=5\)}{The numerator average at q=5}}\label{the-numerator-average-at-q5}

For \(q=5\), \(e=2\), define the \emph{unnormalized} numerator sum
\[
       \mathcal G_b(F,B)=
           \sum_{a\bmod b}^{*}
              \psi\operatorname{res}\frac{(t-\alpha)aF}{b}\,
                            G_b(a,B).
 \tag{4.19}
\]
At fixed \(b,F,B,\gamma\), the infinite-place integral in the preceding subsection is independent of \(a\). We can therefore perform (4.19) before taking absolute values.

By the Chinese remainder theorem, (4.19) is a product of local sums.

Let \(R^u\Vert b\), \(Q=|R|\), and put
\[
                    d=\min\{v_R H,5u\}.
\]
The local quadratic Gauss sum vanishes unless \(R^d\mid B\). When it does not vanish its magnitude is
\[
                       Q^{-(5u-d)/2}.
\]
If \(d=5u\), the local average is \(\mathbf1_{R^{5u}\mid B}\),
with \(J_R=0\) on its support. When \(d<5u\) and \(R^d\mid B\),
its dependence on the unit variable \(a\) is a constant of modulus one times
\[
             \chi_R(a)^{5u-d}\Psi_R(J_R a^{-1}),
 \tag{4.20}
\]
where \(\chi_R\) is the quadratic character of the residue field, and \(\Psi_R\) is a primitive character on \(A/R^u\).

For \(d<5u\), remove \(R^d\) from the quadratic polynomial, and complete its square. The new additive term is a unit multiple of
\[
                 -\frac{(B/R^d)^2}{4(H/R^d)}\,a^{-5}
\]
at conductor \(5u-d\). The map \(x\mapsto x^5\) from \(A/R^u\) is additive and well-defined at that conductor. Thus this is an additive character of \(a^{-1}\) on \(A/R^u\). The remaining quadratic Gauss sum contributes the quadratic character to the parity of the conductor, by the two-digit Gauss recursion, which we write out.

Put \(v=5u-d\ge1\), let \(K_R=A/R\) be the residue field, let \(\Psi\)
be primitive modulo \(R^v\), and for a unit \(c\) put
\[
 g_v(c)=\sum_{X\bmod R^v}\Psi(cX^2).
\]
If \(v\ge2\), write \(X=Y+R^{v-1}Z\) with \(Y\bmod R^{v-1}\) and
\(Z\bmod R\). Since \(2v-2\ge v\), we have
\(cX^2\equiv cY^2+2cR^{v-1}YZ\pmod{R^v}\). As \(2c\) is a unit and
\(\Psi\) is primitive, the sum over \(Z\) is \(Q\) when \(R\mid Y\) and
zero otherwise. Writing \(Y=RY'\) with \(Y'\bmod R^{v-2}\) gives
\[
 g_v(c)=Q\sum_{Y'\bmod R^{v-2}}\Psi(R^2cY'^2),
\]
a sum of the same form at conductor \(v-2\) for the primitive character
\(x\mapsto\Psi(R^2x)\) modulo \(R^{v-2}\). At conductor zero the sum is
one. At conductor one, \(X^2=x\) has \(1+\chi_R(x)\) solutions in
\(K_R\), so \(g_1(c)=\sum_{x\in K_R}\chi_R(x)\Psi(cx)=\chi_R(c)g_1(1)\).
By induction on \(v\), \(g_v(c)=\chi_R(c)^vg_v(1)\). In the local sum
the quadratic coefficient is \(c=a^5H/R^d\), up to a unit factor that
does not involve \(a\), and \(\chi_R(a^5)=\chi_R(a)\). This gives the
factor \(\chi_R(a)^{5u-d}\) in (4.20); the remaining factors, apart
from the additive character of \(a^{-1}\) found above, do not involve
\(a\).

The other factor involving \(a\) in (4.19) is a linear character with coefficient \(A_R\), a unit whenever \(R\nmid(t-\alpha)F\). If \(R\mid F\), then \(d\ge1\). Thus \(d=0\) with \(A_R\) a nonunit can occur only at \(R=t-\alpha\). We obtain the bound
\[
 |\mathcal G_b(F,B)|
     \le q^{-2j}\prod_{R^u\Vert b}W_R,
 \tag{4.21}
\]
where
\[
 W_R=Q^{d/2}\mathbf 1_{R^d\mid B}\,|T_R|,\qquad
 T_R=Q^{-u/2}\sum_{a\in(A/R^u)^\times}
           \chi_R(a)^{5u-d}\Psi_R(A_Ra+J_R/a).
 \tag{4.22}
\]

For each fixed finite shift take the summand to be zero outside
the image of \(B\mapsto JB+Cb^5\) in the allowed frequency box.
For primes dividing the fixed cylinder modulus one can weaken the
divisibility test to \(R^d\mid B^\natural\). Outside the modulus it
is equivalent to that test.

We need three estimates on \(T_R\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Always, \(|T_R|\le Q^{u/2}\).
\item
  If \(d=0,\ A_R\) is a unit, and \(u\ge2\), then
  \[
                        |T_R|\le 2\sqrt Q.
  \tag{4.23}
  \]
  In fact the even-conductor bound is \(2\). Varying \(a\) by a multiple of \(R^{\lceil u/2\rceil}\) forces
  \[
                    A_R-J_R/a^2\equiv0\pmod{R^{\lfloor u/2\rfloor}}.
  \]
  There are at most two unit square roots at the indicated level, which proves the estimate.
\item
  If \(u=1,\ d=0,\ A_R\ne0\), then \(|T_R|\le2\), and, crucially, when \(B\) is uniform modulo \(R^5\),
  \[
                       \mathbb E_B|T_R|\le 9/10
                       \quad(Q\ge25).
  \tag{4.24}
  \]
\end{enumerate}

Here is the proof of the strict saving in (4.24).

Over the residue field \(K_R\) the sum is a Salié sum. Elementary Fourier inversion in \(J\) gives the identity, up to a unit-modulus constant,
\[
 Q^{-1/2}\sum_{a\ne0}\chi_R(a)\Psi_R(Aa+J/a)
           =\text{unit}\cdot
                       \sum_{y^2=4AJ}\Psi_R(y).
 \tag{4.25}
\]
To prove (4.25), let \(A=A_R\ne0\), and for \(J\in K_R\) write
\(f(J)=\sum_{a\ne0}\chi_R(a)\Psi_R(Aa+J/a)\) and
\(g(J)=\sum_{y^2=4AJ}\Psi_R(y)\). For a function \(\varphi\) on
\(K_R\) put \(\widehat\varphi(\xi)=\sum_{J\in K_R}\varphi(J)\Psi_R(-\xi J)\),
so that \(\varphi(J)=Q^{-1}\sum_\xi\widehat\varphi(\xi)\Psi_R(\xi J)\).
Summing over \(J\) first,
\[
 \widehat f(\xi)=\sum_{a\ne0}\chi_R(a)\Psi_R(Aa)
        \sum_{J\in K_R}\Psi_R\bigl(J(a^{-1}-\xi)\bigr)
 =\begin{cases}
   Q\chi_R(\xi)\Psi_R(A/\xi),&\xi\ne0,\\
   0,&\xi=0,
  \end{cases}
\]
since only \(a=\xi^{-1}\) contributes. Each \(y\in K_R\) determines
\(J=y^2/(4A)\), so
\[
 \widehat g(\xi)=\sum_{y\in K_R}\Psi_R\bigl(y-\xi y^2/(4A)\bigr).
\]
This is zero at \(\xi=0\). For \(\xi\ne0\) put \(c=-\xi/(4A)\). Then
\(cy^2+y=c\bigl(y+1/(2c)\bigr)^2+A/\xi\), and the conductor-one case
of the Gauss recursion above gives
\(\sum_y\Psi_R(cy^2)=\chi_R(c)G_R\), where \(G_R=\sum_y\Psi_R(y^2)\) has
\(|G_R|^2=Q\) by the proof of (4.12)--(4.13). Since
\(\chi_R(c)=\chi_R(-A)\chi_R(\xi)\), we get
\(\widehat g=\chi_R(-A)G_RQ^{-1}\widehat f\). Fourier inversion gives
\[
 Q^{-1/2}f(J)=\frac{\sqrt Q}{\chi_R(-A)G_R}\,g(J)\qquad(J\in K_R),
\]
and the constant has modulus one. This is (4.25).

For uniform \(J\), the mean of the absolute value in (4.25) is bounded by
\[
          Q^{-1}+\frac1Q\sum_{y\ne0}|\operatorname{Re}\Psi_R(y)|
                         \le Q^{-1}+2^{-1/2}.
 \tag{4.26}
\]
When \(B\) is a unit, fixing its first four digits and varying the fifth makes \(J_R\) uniform: the variation of the completed-square term is a nonzero scalar times the varying digit paired with \(a^{-5}\). This induces all additive characters of the residue field in the variable \(a^{-1}\). The set \(R\mid B\) costs at most \(2/Q\).

Thus the upper bound is \(2^{-1/2}+3/Q<9/10\) for \(Q\ge25\).

\subsection{Averaging the product of local absolute values}\label{averaging-the-product-of-local-absolute-values}

For use in this proof, record the following lemma with the length restrictions stated explicitly.

\begin{lemma}\label{lem:salie}

Average \(b\) uniformly over monic polynomials of degree \(j\), \(F\) uniformly over nonzero polynomials of a prescribed degree, and use the normalized sum \(q^{-U}\sum_{0\ne B^\natural\in A_{<U}}\). With \(W_R\) as in (4.22), and with any fixed finite cylinder modulus as allowed above,
\[
 \begin{split}
 \mathbb E_{b,F}\,q^{-U}\sum_{0\ne B^\natural\in A_{<U}}\prod W_R
       &\ll q^{4r}(j+1)^{O(1)},\\
 \mathbb E_{b,F}\,q^{-U}\sum_{0\ne B^\natural\in A_{<U}}\prod W_R
       &\ll q^{4r}(j+1)^{-1/20}\qquad (U\ge j/2).
 \end{split}
 \tag{4.27}
\]
For a fixed finite shift the summand is zero outside the image
of the allowed frequencies. All constants may depend on the fixed
cylinder.

\end{lemma}\begin{proof}

We use uniformity at residue moduli whose degrees fit within the available length.
After majorizing the factors at the exceptional primes, we can
enlarge the remaining nonnegative sum to the full frequency box.

First stratify by the integers \(d_R=\min(v_R H,5u)\) and set \(D_*=\prod R^{d_R}\). The probability of the corresponding divisibility conditions on \(F\) is at most
\[
                          q^{4r}|D_*|^{-1}.
\]
For nonzero \(B^\natural\) the normalized cost of \(D_*\mid B^\natural\) is at most \(|D_*|^{-1}\). This estimate remains valid when \(\deg D_*\ge U\), since in that case the nonzero sum is empty.

Combining these costs with \(Q^{d/2}\) and the trivial numerator bound in the \(d\ne0\) cases shows that the local majorants, outside finitely many fixed primes, can be taken to satisfy
\[
 \begin{split}
                w_1(Q)&\le 2+C/Q,\\
                w_u(Q)&\le 2\sqrt Q+C Q^{u/2-3/2},\qquad u\ge2.
 \end{split}
 \tag{4.28}
\]
There is a single global factor \(q^{4r}\). The finitely many exceptional primes can have majorants \(O(Q^{u/2})\).

For example the nonzero-\(d\) cost for \(u=1\) is bounded by
\[
                     \sum_{d=1}^5 Q^{-2d+d/2+1/2}=O(Q^{-1}).
\]
For \(u\ge2\), the \(d=0\) term with \(A_R\) a unit is at most \(2\sqrt Q\) by (4.23), and the nonzero-\(d\) cost is bounded by
\[
                     \sum_{d=1}^{5u} Q^{-2d+d/2+u/2}=O(Q^{u/2-3/2}).
\]
These majorants and (4.16), or their Euler product, prove the first bound of (4.27).

For the improved bound define, for large \(j\),
\[
             T_*=\left\lfloor\frac{j\log\log j}{2000\log j}\right\rfloor.
\]
Discard two classes of terms temporarily:

\begin{itemize}
\tightlist
\item
  those with \(\deg D_*>j/4\).
\item
  those \(b\) for which the total degree, counted with multiplicities, of its prime factors of degree \(\le T_*\) exceeds \(j/100\).
\end{itemize}

For the first class insert \(|D_*|^{1/4}\) in the preceding majorants. The \(d\ne0\) exponents are still summable: the \(u=1\) error is now \(O(Q^{-3/4})\), and the higher powers remain summable. Thus this class costs \(O(q^{-j/16}(j+1)^{O(1)})\), apart from \(q^{4r}\).

For the second class use the positive Euler product of the majorants (4.28) and multiply the local weight at \(\deg R\le T_*\) by
\[
                         \exp(\lambda u\deg R/T_*),
                  \qquad \lambda=\tfrac12\log\log j.
\]
The penalty on the discarded set is at most
\(\exp(-\lambda j/(100T_*))\le j^{-10}\).
The logarithm of the remaining majorant product, for degrees at most \(j\), is at most
\[
                2\log j+O(1)+O(\lambda e^\lambda).
\]
Indeed \(\#\{R:\deg R=d\}\le5^d/d\), and the additional first-power contribution is bounded using
\[
             \sum_{d\le T_*}\frac{e^{\lambda d/T_*}-1}{d}
                      \le \lambda e^\lambda.
\]
The higher-power terms stay bounded. This class is negligible as well.

On all surviving terms write \(B^\natural=D_*B_1\). Because
\(U\ge j/2\), the variable \(B_1\) has at least \(j/4\) digits
available. For (4.24) use only simple primes with \(d_R=0\),
\(R\nmid J(t-\alpha)\), and \(Q\ge25\). The product of the fifth
powers of the eligible small primes has degree at most \(j/20\).
We may therefore average \(B_1\) uniformly modulo that whole product.
The omitted possibility \(B_1=0\) can be restored for this upper bound,
since the weights are nonnegative.

The Chinese remainder theorem now makes the savings (4.24) independent at these primes. Accordingly we may replace \(w_1\) at every eligible small prime by
\[
                         \rho+C Q^{-3/4},\qquad \rho=9/10.
 \tag{4.29}
\]
At larger primes we retain the old upper bound. There are at most \(j/T_*\) such distinct large primes. Replacing the eligible simple-factor majorants by (4.29) at a cost of \(C^{j/T_*}=j^{o(1)}\) is allowed.

Finally consider the generating function for these improved positive majorants with the \(b\)-count normalized by \(5^j\). Coefficientwise it is majorised by
\[
                          (1-x)^{-\rho} V(x),
\]
where \(V\) has nonnegative coefficients and is convergent in a disc of radius strictly greater than one.

For the last assertion use
\[
        (1-x)^{-\rho}
             =\prod_R\left(1-(x/5)^{\deg R}\right)^{-\rho}.
\]
The coefficient \(\rho\) at each first power is supplied by this product. The leftover first-power errors in (4.29) and all the higher-power errors of (4.28) form a product absolutely convergent beyond one. The finitely many exceptional primes do not change this.

The \(j\)-th coefficient of \((1-x)^{-\rho}V(x)\) is \(O((j+1)^{\rho-1})\), by convolution with the exponentially decaying coefficients of \(V\). After the \(j^{o(1)}\) loss this is \(O((j+1)^{-1/20})\). The loss \(C^{j/T_*}\) is \(j^{o(1)}\) as \(j\to\infty\).
\end{proof}

\subsection{Beating the critical exponent}\label{beating-the-critical-exponent}

For fixed \(j,\ell,s\), after (4.21), the \(b\)-count gives \(q^j\), the upper bound on the number of high parts is \(O(q^\ell)\), and the normalized \(F\)-count is \(O(q^{-s})\). The bound on the effective nonzero \(B\)-sum is (4.27). The infinite-place bound is (4.14), and (4.15) applies.

The resulting bound is
\[
 \begin{split}
 &\ll q^{4r}\mathcal W(j,U)
       q^{-j+\ell-s+5j-N+L_+/2+O(1)}\\
 &\ll q^{6r}\mathcal W(j,U)
             q^{4j+(7/2)\ell-2m-s+O(1)},
 \end{split}
 \tag{4.30}
\]
where \(\mathcal W(j,U)\) denotes the polynomial or saving factor of (4.27), without its \(q^{4r}\) factor.

Since \(j+\ell\le K\), the exponential part in the last line is at most a constant times
\[
                      q^{-4(K-j-\ell)-\ell/2-s}.
 \tag{4.31}
\]
This is summable over the three nonnegative quantities \(K-j-\ell,\ell,s\).

For \(j\le0.94K\), even using the weaker polynomial bound for \(\mathcal W\) gives an exponential saving, by (4.31). For \(j>0.94K\) and \(m\) large,
\[
                               U\ge j/2
\]
whenever the nonzero frequency sum is present. Indeed the lower bound \(5j-N\) already suffices. Use the second bound of (4.27) there.

Thus the entire nonzero-effective-frequency sector is
\[
                          O(q^{6r} m^{-1/20}).
 \tag{4.32}
\]

\subsection{Closing the squarefree sieve}\label{closing-the-squarefree-sieve}

Choose once and for all \(0<\kappa<1/10\). Denote by \(\mathcal U_{\rm high}\) the sector \(j+\ell>\kappa m\).

Equations (4.17)--(4.18) and (4.32) give, for \(h\) of degree \(r=O(\log m)\),
\[
 \left|\mathbb E_{D_0}
       \mathbf1_{\mathcal C}(h^2D_0)
                   \sum_{z\in\mathcal U_{\rm high}} S_z(h^2D_0)\right|
       \ll_{\mathcal C} q^{6r}m^{-1/20}+q^{O(r)-\delta m}.
 \tag{4.33}
\]
For \(h=1\), summing also the low part using (4.17) for zero frequency and (4.32) for nonzero frequencies over all \((j,\ell,s)\) proves the uniform all-polynomial first-moment bound
\[
                 \sup_{n,\epsilon}
             \mathbb E_{\deg D=n,\ {\rm lc}D=\epsilon}
                         \#\operatorname{Hom}(H_D,A/P_0)<\infty .
 \tag{4.34}
\]

Apply Möbius inversion for the squarefree condition to the high sector. Its outer weight for \(h\) is \(\mu(h)q^{-2r}\).

By (4.4), (2.2), and (4.34), the part of the sieve with \(\deg h>Y\) costs at most
\[
              O\left(\sum_{r>Y}\binom{r+4}{4}5^{-r}\right)
                         =O((Y+1)^4 5^{-Y}).
 \tag{4.35}
\]
The estimate on \(\sum_{\deg h=r}5^{\omega(h)}\) here follows from the positive Euler-product majorant \((1-5x)^{-5}\).

Take \(Y=\lfloor(\log_5 m)/200\rfloor\). The small-\(h\) part of (4.33), summed with the sieve weights, is
\[
                       O(5^{5Y}m^{-1/20})+O(5^{-\delta' m}).
\]
Together with (4.35) this is \(O(m^{-1/300})\).

In the low sector we work \textbf{after} imposing squarefreeness. Lemma~\ref{lem:small-arcs} says that the only successful dual variable there is \(z=0\). The total low contribution is therefore
\[
                 q^{-1}+O(q^{-m+2\kappa m+O(\log m)})
\]
for every squarefree \(D\).

Combine the two sectors and divide by the density of the conditioning set. Squarefree polynomials with a given nonzero leading coefficient have density \(1-q^{-1}\) for \(n\ge2\). For a fixed compatible cylinder the corresponding positive limiting density follows by the same elementary Möbius sieve.

This proves Theorem~\ref{thm:q5}.

\section{Two Cartier equations at critical dimension}\label{sec:critical}

\subsection{Two coupled equations}\label{two-coupled-equations}

For \(q=9\) let \(\sigma\) be coefficientwise cubing. Put
\[
        C_0\Big(\sum a_j t^j\Big)=\sum a_{3j+2}t^j,\qquad
        C_3(f)=C_0(f)^\sigma.
\]
Thus \(C_3(h^3f)=hC_3(f)\) and \(C_3^2=C_9\).

The identity giving the descent is
\[
                    C_9(D^4 f)=C_3(D C_3(D f)).
 \tag{5.1}
\]
Introduce \(g=C_3(D f)\). Equation (2.1) for \(P_0=t-\alpha\) becomes
\[
 \begin{split}
                  C_0(D f)&=g^\sigma,\\
                  C_0(D g)&=(\alpha^\sigma-t)f^\sigma,
 \end{split}
 \tag{5.2}
\]
with
\[
                         \deg f\le m-2,\qquad \deg g\le m-1.
\]
The bound on \(g\) is automatic from the first equation. A nonzero solution of (5.2) has \(f\ne0\).

At \(q=3\), for a two-dimensional target with matrix \(T_G\), equation (2.1) instead gives the two simultaneous equations
\[
                 C_0(D(f,g)^{\mathsf t})
                         =(T_G-tI)(f,g)^{\mathsf t},
 \tag{5.3}
\]
with both input degrees at most \(m-2\), and with the coefficient pairs required to span the target.

These equations have a common form.

Write
\[
 \begin{aligned}
        f&=\sum_{i=0}^{2} t^i x_i(t^3),&
        g&=\sum_{i=0}^{2} t^i y_i(t^3),\\
        W_i&=(x_i,y_i)^{\mathsf t},&
        D&=\sum_{i=0}^{2}t^{2-i}d_i(t^3).
 \end{aligned}
\]
Set
\[
        X=\sum_{i=0}^{2}t^i x_i^3,\qquad
        Y=\sum_{i=0}^{2}t^i y_i^3 .
\]
At \(q=9\), \(X=f^\sigma,\ Y=g^\sigma\). At \(q=3\) they are just \(f,g\).

The common polynomial equation is
\[
                \sum_{i=0}^{2}W_i d_i
                     = R(W):=J(t)(X,Y)^{\mathsf t},
 \tag{5.4}
\]
where
\[
 J=
 \begin{cases}
   \begin{pmatrix}0&1\\ \alpha^\sigma-t&0\end{pmatrix},&q=9,\\
   T_G-tI,&q=3.
 \end{cases}
 \tag{5.5}
\]

The left hand side is an ordinary \(2\)-by-\(3\) polynomial matrix acting on the three pieces of \(D\). The right hand side is additive in \(W\), and is made of cubes.

For the free coefficients of \(D\), put
\[
                 l_i=\lfloor(n+i)/3\rfloor,\qquad
                 s_i=m-l_i .
\]
Then
\[
  \sum_i l_i=n,\qquad \sum_i s_i=m-c,\qquad
    \max s_i-\min s_i\le1.
 \tag{5.6}
\]
The \(d_i\) are independent, with
\[
                d_i\in \xi_i t^{l_i}+A_{<l_i},
\]
where exactly one \(\xi_i\) equals \(\epsilon\) and the others are zero. The column \(W_i\) has degree at most \(s_i\). Relative to independently uniform columns of degrees at most \(s_i\), the actual column distribution merely sets a bounded number of top coefficients to zero.

Let \(a=1\) in (5.2) and \(a=2\) in (5.3). The number of choices of the columns in the actual distribution is \(q^{2m-a}\).

\subsection{The rank-one stratum}\label{the-rank-one-stratum}

Define the binary quartic, over \(k\),
\[
                  \mathcal D(v)=\det(v,Jv^{(3)}),
 \tag{5.7}
\]
where \(v^{(3)}\) means cubing the two entries.

For \(q=9\), if \(v=(x,y)\), this is
\[
                        (\alpha^\sigma-t)x^4-y^4.
\]
It has no nonzero zero in \(k^2\) up to projective equivalence, since \(\alpha^\sigma-t\) is not a fourth power.

For \(q=3\), every projective zero over \(k\) is a constant line. More generally this last assertion holds for either matrix in (5.5) whenever such a zero exists: write \(v\) primitive of height \(h\). If \(Jv^{(3)}\) is proportional to \(v\), then \(v^{(3)}\) is proportional to \(\operatorname{adj}(J)v\). As a primitive vector \(v^{(3)}\) has height \(3h\), whereas the latter has height at most \(h+1\). Thus \(3h\le h+1\), which gives \(h=0\).

Now suppose the three columns have rank one over \(k\), and write \(W_i=b_i v\) with \(v\) primitive. Then
\[
                       R(W)=\Big(\sum t^i b_i^3\Big)Jv^{(3)}.
\]
The scalar in parentheses is nonzero unless the columns are all zero. Compatibility of (5.4) therefore requires \(\mathcal D(v)=0\).

At \(q=9\) this is impossible. At \(q=3\) all coefficient pairs then lie in a constant line, which is excluded by surjectivity.

Hence in both problems the desired count is exactly the rank-two part of (5.4).

For any fixed cylinder restriction \(\mathcal C\) on \(D\), it follows that the sought, unconditioned counting average with its indicator is
\[
 q^{-a}\mathbb E_W
       \left[\mathbf1_{\operatorname{rk} W=2}\,
             q^{2m}\Pr_D\{\text{(5.4)},\mathcal C\}\right].
 \tag{5.8}
\]

\subsection{The two defects of the polynomial matrix}\label{the-two-defects-of-the-polynomial-matrix}

For a rank-two \(W\), write
\[
 \begin{split}
       M_{ij}&=\det(W_i,W_j),\\
       b_W&=\gcd_{i<j} M_{ij}\quad\text{(monic)},\\
       L&=\deg b_W,\\
       I&=\min_{i<j}(s_i+s_j-\deg M_{ij}).
 \end{split}
 \tag{5.9}
\]

The finite defect is \(L\). The infinity defect is \(I\).

The kernel of the polynomial matrix \(W\) over \(A\) is generated by the vector of signed maximal minors divided by \(b_W\). In the box \(\deg d_i<l_i\), its dimension is consequently
\[
       \min_i\{l_i-\deg(M_{\widehat i}/b_W)\}
                       =c+L+I.
 \tag{5.10}
\]
Here \(M_{\widehat i}\) is the minor of the other two columns, with the conventional interpretation if it is zero.

It follows that
\[
                q^{2m}\Pr_D\{\text{(5.4)}\}
                  \in\{0,q^{L+I}\}.
 \tag{5.11}
\]
The nonzero value occurs exactly when the prescribed right hand side, including the leading coefficient correction, is in the appropriate affine image.

The averaging estimates must account for the weight \(q^{L+I}\) on compatible defects.

\subsection{A weighted tightness lemma for both defects}\label{a-weighted-tightness-lemma-for-both-defects}

Let \(\pi=1/t\), \(\mathcal O_\infty=\mathbb F_q[[\pi]]\). Associate to \(W\) two lattices
\[
           \mathcal L_f=\sum_i A W_i,\qquad
           \mathcal L_\infty=\sum_i\mathcal O_\infty\,\pi^{s_i} W_i .
\]
Their respective colengths are \(L\) and \(I\), by the elementary divisor theorem.

\begin{lemma}\label{lem:two-defects}

Uniformly in the degree, the weighted contribution from rank-two \(W\) with \(L+I>B\) and \(R(W)\in\mathcal L_f\) tends to zero as \(B\to\infty\):
\[
 \lim_{B\to\infty}\limsup_{m\to\infty}
  \mathbb E_W q^{L+I}
      \mathbf1_{\{\operatorname{rk}W=2,\ R(W)\in\mathcal L_f,\ L+I>B\}}
                         =0.
 \tag{5.12}
\]
In fact the tail has a geometric bound up to a degree-proportional cutoff, and is exponentially small beyond that cutoff.

\end{lemma}\begin{proof}

The proof has a local part and a global divisor part.

\subsubsection{Local part}\label{local-part}

At a finite prime of norm \(Q\), let \(v\) be the valuation of the gcd of the three maximal minors of a uniform \(2\)-by-\(3\) matrix over the local ring. Then
\[
                     \Pr(v\ge d)\ll Q^{-2d}\quad(d\ge1).
 \tag{5.13}
\]
If any entry is a unit, pivot there: the two remaining transverse entries have to vanish modulo the indicated power. If all entries are nonunits, divide them all by the uniformizer. This costs \(Q^{-6}\), and lowers the required minor valuation by two. This recursion proves (5.13) with a bounded constant.

For the first power there is an additional saving from the right hand side:
\[
       \Pr(v\ge1,\ R(W)\text{ belongs to the column span mod }R)
                                  \ll_q Q^{-3}.
 \tag{5.14}
\]
Indeed the rank-one column matrices modulo the prime have columns \(\lambda_i v_0\), on a projective line \(v_0\). Compatibility requires
\[
             \mathcal D(v_0)\sum t^i\lambda_i^3=0
\]
in the residue field. There are at most four exceptional lines unless the quartic vanishes identically at that prime. For the other lines the last equation saves a factor \(Q\), since the cube map is a bijection. The exceptional primes where the quartic vanishes identically are a fixed finite set and can be absorbed into the constant. The rank-zero matrices satisfy the bound as well.

The infinity defect satisfies the same estimate as (5.13), with a fixed constant allowing the few predetermined zero coefficients.

These local calculations can be combined for any prescribed finite valuations and infinity precision of total degree \(\le m/10\): the relevant polynomial coefficients are jointly uniform by the Chinese remainder theorem together with the free top digits, up to the same bounded codimension. In particular, for \(L+I\le m/10\) the weighted first-power local terms are \(O_q(Q^{-2})\), the weighted \(d\)-th-power terms for \(d\ge2\) are \(O_q(Q^{-d})\), and the weighted infinity terms are \(O_q(q^{-I})\).

The corresponding Euler product remains convergent after multiplying the terms by \(q^{\delta(L+I)}\) for a small fixed \(\delta>0\). This proves the required bound in this range.

\subsubsection{Global divisor part}\label{global-divisor-part}

For \(v\in\mathcal L_f\setminus0\) give it the height
\[
                    h(v)=\min\{s:\pi^s v\in\mathcal L_\infty\}.
\]
There is an \(A\)-basis \(V,U\) of \(\mathcal L_f\) reduced for this height, with heights \(\mu\le\nu\), such that
\[
 \begin{split}
                  \mu+\nu&=L+I,\\
 h(aV+bU)&=\max(\deg a+\mu,\deg b+\nu).
 \end{split}
 \tag{5.15}
\]
For completeness, start with any basis. If the two normalized leading vectors have dependent reductions in \(\mathcal L_\infty/\pi\mathcal L_\infty\), subtract a polynomial multiple of the smaller-height vector from the larger, reducing the height sum. Stop at independence. The height formula follows from this independence, and the sum formula follows by evaluating the determinant.

Since the columns span, \(\nu\le S:=\max s_i\). Write
\[
                    W_i=c_i V+d_i' U
\]
with coefficient degrees at most \(s_i-\mu,\ s_i-\nu\). The total unrestricted count of these representations, for fixed \(\mu,\nu\), is at most
\[
                q^{2\mu+2\nu+4+2(m-c)+6-3(\mu+\nu)}
                          \ll_q q^{2m-\mu-\nu}.
 \tag{5.16}
\]
We used \(\deg V\le\mu,\deg U\le\nu\) and (5.6). A coefficient box of upper bound \(-1\) has one member. Dividing by the number \(q^{2m-a}\) of columns, even this crude count proves unweighted tightness. For weighted tightness we need a further saving.

Write \(V=(x,y)\), \(U=(x',y')\). Because the right hand side is in \(\mathcal L_f\),
\[
                    \det(V,U)\mid\det(V,R(W)).
 \tag{5.17}
\]
Modulo \(\det(V,U)\) one has \(x^3Y-y^3X=0\). In fact every \(x y_i-y x_i\) is a multiple of this determinant. Consequently
\[
 \begin{split}
       x^3\det(V,R(W))&\equiv \mathcal D(V)X,\\
       y^3\det(V,R(W))&\equiv \mathcal D(V)Y
            \pmod{\det(V,U)}.
 \end{split}
 \tag{5.18}
\]
Here the second identity is also obtained by replacing \(y^3X\) by \(x^3Y\) in the corresponding expression. Both are homogeneous identities in the two coordinates.

Suppose \(\mathcal D(V)\ne0\). If \(x\ne0\), fix \(V,x'\) and all the six coefficient polynomials \(c_i,d_i'\). Then \(X\) is fixed independently of \(y'\). It is nonzero since rank two precludes a zero first row. Equation (5.18) requires
\[
                      xy'-yx'\mid \mathcal D(V)X .
\]
The polynomial on the right is nonzero and has degree \(O(m)\). It has \(q^{o(m)}\) divisors, uniformly in its coefficients. This last elementary estimate follows by splitting prime divisors at a degree tending slowly to infinity: the finitely many low-degree factors contribute a subexponential number of exponents, and the factors above the cutoff have total multiplicity \(o(m)\).

Thus there are at most \(q^{o(m)}\) choices of \(y'\), instead of \(q^{\nu+1}\). If \(x=0\), use the other coordinate and the second equation of (5.18).

If \(\mathcal D(V)=0\), the primitive direction of \(V\) is constant by Subsection 5.2. This saves \(q^{\mu-O(1)}\) in the \(V\)-count. Moreover every such reduced basis can be changed to
\[
                      V,\quad U+pV,\qquad \deg p\le\nu-\mu ,
\]
without changing the represented columns or the reduced heights. Counting representations therefore overcounts by at least \(q^{\nu-\mu+1}\). In this case too the combined saving is at least \(q^{\nu-O(1)}\).

For \(L+I>m/10\) we have \(\nu>m/20\). The additional saving is exponential and absorbs both the \(q^{L+I}\) weight in (5.12) and the polynomial number of height pairs in (5.16). This proves the lemma.
\end{proof}

\subsection{Local densities}\label{local-densities}

The next step is to replace a bounded-defect global problem by its product of local densities. This step is not automatic when the number of free coefficients of \(D\) is \(2m+c\) and the constraints have length \(2m\).

At a finite prime \(P\), let \(\mathcal O_P\) denote the completed local ring, \(Q=|P|\). For fixed rank-two columns \(W\) define
\[
 w_P(W)=\lim_{b\to\infty}Q^{2b}
       \Pr_{d\in\mathcal O_P^3}
       \left[\sum W_i d_i\equiv R(W)\pmod{P^b},
                              \ \mathcal C_P(d)\right].
 \tag{5.19}
\]
Here a finite cylinder condition on \(D\) has been transferred to its three component polynomials. At \(q=9\) the original prime and the component prime are conjugate by \(\sigma\), because
\[
                        P(t^3)=(P^\sigma(t))^3.
\]
This is a bijection of the primes. At \(q=3\) nothing is changed.

At infinity reverse the columns and inputs:
\[
       W_i^*=\pi^{s_i}W_i,\qquad
       d_i^*=\pi^{l_i-1}d_i .
\]
Each reversed polynomial input \(d_i^*\) has \(l_i\) uniform free
digits. On every fixed jet these agree with the Haar law on
\(\xi_i\pi^{-1}+\mathcal O_\infty\) for sufficiently large \(m\).
The reversed right hand side is \(\pi^{m-1}R(W)\). Define
\(w_\infty(W)\) in the same way as (5.19), using this reversed
equation and the prescribed infinity cylinder.

On the rank-two locus these local densities exist by elementary linear algebra over a discrete valuation ring, including when an affine condition is impossible. They satisfy
\[
 \begin{split}
      0\le w_P(W)&\le Q^{v_P(b_W)},\\
      0\le w_\infty(W)&\le q^I.
 \end{split}
 \tag{5.20}
\]
Outside the fixed conditions, \(w_P=1\) whenever \(P\nmid b_W\). A nonzero product requires \(R(W)\in\mathcal L_f\).

\subsection{Critical cylinder decoupling}\label{critical-cylinder-decoupling}

\begin{lemma}\label{lem:quadratic-mixing}

For (5.4) with either of the two matrices (5.5), and a fixed
cylinder \(\mathcal C\) given by a product of local tests,
\[
 \begin{split}
 &\mathbb E_W\mathbf1_{\operatorname{rk}W=2}
                q^{2m}\Pr_D\{\text{(5.4)},\mathcal C\}\\
 &\hspace{12mm}-
        \mathbb E_W\mathbf1_{\operatorname{rk}W=2}
                    w_\infty(W)\prod_P w_P(W)
                                \longrightarrow0 .
 \end{split}
 \tag{5.21}
\]

\end{lemma}\begin{proof}

\subsubsection{Step 1. Bound all local defects, and select a two-column minor}\label{step-1.-bound-all-local-defects-and-select-a-two-column-minor}

By Lemma~\ref{lem:two-defects} both expressions may first be restricted to \(L+I\le B_0'\), at an error tending to zero with \(B_0'\). From now on keep this cutoff fixed.

Choose \(Z\) to be a column with \(s_i=S=\max s_i\), and write the other two columns as \(V,U\). Write
\[
                 M=\det(V,U),\qquad
                 \delta=s_V+s_U-\deg M .
\]
The probability that \(M=0\), or that \(\delta\) exceeds any large fixed bound, is small uniformly as \(m\to\infty\). This follows by examining the top digits: a square local matrix has determinant valuation tail \(O(q^{-d})\), by the same pivot argument as (5.13), and the predetermined digits have bounded codimension.

Since both integrands on the restricted set are at most \(q^{B_0'}\), these exceptional events may be removed. Keep a fixed bound on \(\delta\).

We need the following elementary typical properties of \(M\).

\begin{itemize}
\tightlist
\item
  With high probability, all prime factors of degree above a sufficiently large fixed \(B_0\) occur to exponent one.
\item
  For fixed \(B_0\), the total degree of the factors of \(M\) of degree \(\le B_0\), counted with multiplicities, is bounded in probability.
\item
  Given an arbitrarily large fixed lower degree, with probability arbitrarily near one there is a simple prime factor \(P_*\) above that degree, of degree bounded independently of \(m\), such that
  \[
                         \mathcal D(V)\not\equiv0\pmod {P_*}.
  \tag{5.22}
  \]
\end{itemize}

Here are proofs to make the required uniformity explicit.

Write \(V=gV'\) with \(V'\) primitive. The event that a prime of large degree divides \(g\) has probability at most a constant times \(\sum_{\deg P>B_0}|P|^{-2}\). Conditional on \(V'\), the map
\[
                        U\longmapsto\det(V',U)
\]
from unrestricted polynomial columns of height at most \(s_U\) is onto the polynomials of degree at most \(s_U+\deg V'\). Indeed its kernel consists of the multiples of \(V'\). Dimension counting gives surjectivity since \(s_U\ge\deg V'-1\). The actual \(U\)-distribution differs by a bounded codimension. Thus the probability of a square of another large prime is bounded by the same summable tail. This proves the first property. The second follows by taking any fixed number of residue digits at the finitely many small primes and using their elementary valuation tails.

For the third, modulo any fixed prime \(P\) of sufficiently large degree, the probability that \(M=0\bmod P\) and \(\mathcal D(V)\ne0\bmod P\) is
\[
                           Q^{-1}(1+O_q(Q^{-1})).
\]
It is enough that the first column avoid the at most four quartic lines and that the second column be collinear with it. The events for any fixed finite list of primes are independent for sufficiently large \(m\), by polynomial interpolation. The sum of \(Q^{-1}\) over primes in arbitrarily long intervals of degrees diverges, by the usual prime polynomial count. Removing the square factors just bounded proves the property.

Factor \(M\), up to its leading scalar, as \(M_bM_g\), where \(M_b\) contains the small primes, including all primes in the fixed finite cylinder and all primes of degree at most \(\max(B_0,B_0')\). We may assume
\[
                       \deg M_b\le E_0
 \tag{5.23}
\]
for a fixed \(E_0\). All factors of \(M_g\) are simple.

\subsubsection{Step 2. Eliminate the other two input polynomials}\label{step-2.-eliminate-the-other-two-input-polynomials}

Write \(d\) for the component of the twist multiplying \(Z\). For given \(Z,d\), the other two components are uniquely determined as rational polynomials by
\[
             \begin{pmatrix}d_V\\d_U\end{pmatrix}
                    =(V,U)^{-1}(R(W)-Zd).
 \tag{5.24}
\]
Their being polynomials of the required degrees and leading coefficients is exactly a finite collection of local restrictions at \(M\) and at infinity.

For \(P\mid M_g\), choose \(K_P\) to be \(V\) or \(U\) nonzero modulo \(P\). Define
\[
 \lambda_P(Z)=\det(K_P,Z)\bmod P,\qquad
 r_P(Z)=\det(K_P,R(W))\bmod P .
\]
Since \(M\) has valuation one at \(P\), polynomial integrality at \(P\) is exactly
\[
                              d\lambda_P(Z)=r_P(Z).
 \tag{5.25}
\]
On the restricted defect set, \(\lambda_P(Z)\ne0\) at every one of these primes: otherwise \(P\) divides all minors, contrary to \(L\le B_0'\).

Let
\[
    \mathcal K=\prod_{P\mid M_g} A/P,\qquad
    \lambda=(\lambda_P)_P,\qquad
    d_*(Z)_P=\frac{r_P(Z)}{\lambda_P(Z)}.
 \tag{5.26}
\]
The map from \(Z\) of height \(\le S\) to \(\mathcal K\) is a surjective linear map. For proof, the quotient of \(A^2\) by the two columns \(V,U\) maps onto the indicated simple local quotients. Every element of the former quotient has a representative of height \(<S\): express a representative over the rational basis \(V,U\), and subtract the polynomial parts of its two rational coordinates. The remaining combination has proper rational coefficients, hence height \(<S\) and is still polynomial. Here the linear
average for \(Z\) is taken over the unrestricted height box.
The boundedly many actual leading-coefficient restrictions
remain tests in \(G\) below.

All the restrictions not in (5.25) can now be encoded by a bounded function \(G(Z,d)\) of:

\begin{itemize}
\tightlist
\item
  boundedly many residue digits of \(Z,d\) at primes of \(M_b\) and the fixed cylinders.
\item
  boundedly many coefficients from the top of \(Z,d\).
\end{itemize}

The bounds here depend only on the cutoffs already made. In particular they do not depend on the number of good primes in \(M_g\).

To check this, use (5.24). At a finite bad prime one needs division by a denominator of valuation at most \(v_P M_b\), followed by the fixed cylinder precision. At infinity the denominator defect is \(\delta\), so the number of top digits required is at most \(\delta\) plus the fixed cylinder precision and a bounded degree shift. The conditions \(L+I\le B_0'\) can also be tested there once (5.25) has been restricted to units. The bounded-codimension requirements on \(Z\) can be absorbed into \(G\) as indicators times a bounded normalization.

Let \(E=\deg M_b\). Conditional on \(V,U\), the two sides of (5.21), with our restrictions, are now respectively
\[
 q^{\delta+E}
 \mathbb E_{Z,d}\mathbf1_{\lambda\in\mathcal K^\times}
               G(Z,d)\,|M_g|\mathbf1_{d\bmod M_g=d_*(Z)}
 \tag{5.27}
\]
and
\[
 q^{\delta+E}
 \mathbb E_{Z,d}\mathbf1_{\lambda\in\mathcal K^\times}G(Z,d).
 \tag{5.28}
\]
Here \(Z\) is in the unrestricted height box and \(d\) has the prescribed free length \(l_Z\).

For (5.27), the prefactor follows from \(2m-n=-c\) and
\[
                      l_Z-\deg M_g=c+\delta+E .
\]
For (5.28), at a finite bad place (5.24) contributes the local Jacobian factor \(Q^{v_P M}\). At infinity the factor is \(q^\delta\). The remaining local tests on \(d\) have disjoint uniform digits. This proves the identity with the local density product without assuming a global independence statement at the good places.

Thus the outstanding question is exactly the difference between (5.27) and (5.28).

\subsubsection{Step 3. The frequencies which can see that difference have large support}\label{step-3.-the-frequencies-which-can-see-that-difference-have-large-support}

Expand \(G\) in additive characters in its bounded number of digits. There are boundedly many terms. Each term has the form of a bounded constant times
\[
                               \chi_1(Z)\chi_2(d).
\]
The distribution of \(d\bmod M_g\) is uniform, since \(l_Z\ge\deg M_g\).

If \(\chi_2\) is constant on the free digits, the difference is zero. If its restriction to the kernel of reduction modulo \(M_g\) is nontrivial, its average in both expressions is zero. Otherwise \(\chi_2\) induces an additive character of \(\mathcal K\), evaluated at \(d_*(Z)\) in (5.27), and its unconditioned average is zero.

Every such nontrivial induced character is nontrivial on \textbf{every prime of \(M_g\) above a fixed degree bound}.

Here is the useful reason. An additive character in the bounded local and infinity digits of \(d\) is represented, in the residue pairing on the free coefficient box, by
\[
                         B/H+\gamma_0,
 \tag{5.29}
\]
where \(\deg H\) is bounded and \(\gamma_0\) is supported in the last bounded number of dual digits. Its representation as a character through \(M_g\) is \(A_0/M_g\). Equality on the \(l_Z\) free coefficients implies
\[
                         \deg(A_0H-B M_g)=O(1).
 \tag{5.30}
\]
The polynomial in (5.30) is nonzero: otherwise the coprime denominators \(H,M_g\) would give the trivial character on the free digits. Any large prime dividing both \(A_0\) and \(M_g\) would divide that bounded-degree polynomial, an impossibility. This proves the support assertion.

\subsubsection{Step 4. Off-diagonal rank created by interpolation}\label{step-4.-off-diagonal-rank-created-by-interpolation}

Choose a linear section of the map \(Z\mapsto\lambda\). We can write
\[
                              Z=Z_0+\mathscr S(\lambda),
\]
with \(Z_0\) uniform in the kernel, independently of uniform \(\lambda\in\mathcal K\). Conditional on the unit restriction, the \(\lambda_P\) are independent uniform nonzero elements of their fields.

Because \(R(W)\) is made of cubes, each numerator in (5.26) has the form
\[
                     r_P(Z)=r_{P,0}+\mathscr L_P(\lambda)
 \tag{5.31}
\]
with \(\mathscr L_P\) additive over \(\mathbb F_3\).

Fix \(Z_0\). The character sums left to estimate, up to constant factors, are therefore
\[
 \mathbb E_{\lambda\in\mathcal K^\times}
     \chi_1'(\lambda)
      \prod_{P\mid M_g}
         \Psi_P\left(\frac{a_P}{\lambda_P}
                   (r_{P,0}+\mathscr L_P(\lambda))\right),
 \tag{5.32}
\]
where \(\chi_1'\) is an additive character, and \(a_P\ne0\) on all sufficiently large good primes.

Pick the prime \(P_*\) of (5.22), write \(i=\deg P_*\), and call the other good coordinates \(J'\). We may choose \(i\) as large as desired, subject to a bound fixed before taking \(m\to\infty\). At \(P_*\) use \(K_{P_*}=V\).

For a second large fixed threshold \(B_1\), let \(J''\) be the prime coordinates in \(J'\) of degree \(>B_1\). The total degree of the excluded primes of degree \(\le B_1\) is bounded in probability by a fixed \(E_1\), by the argument in Step 1. Thus we may arrange
\[
                         \deg J''\ge\deg M-i-E_1.
\]

The off-diagonal linear map
\[
                   \mathscr L_{P_*}\big|_{J''}
\]
has image of size at least
\[
                            q^{i-O(1)-E_1-\delta}.
 \tag{5.33}
\]
Here is a direct dimension proof.

Vary only the coordinates in \(J''\), and let \(Z'\) be the resulting variation of the interpolated column. Then \(\lambda_{P_*}(Z')=0\), hence \(Z'\bmod P_*\) is a multiple of \(V\bmod P_*\). If the variation in \(\mathscr L_{P_*}\) also vanishes, the cube formula gives
\[
               t^{i_Z}\mathcal D(V)\,b^3=0\pmod {P_*}
\]
for that scalar multiple \(b\), where \(i_Z\in\{0,1,2\}\) is the index of the chosen column. The prime was chosen away from \(t\), and (5.22) says that the other coefficient is nonzero. It follows that \(Z'\equiv0\bmod P_*\).

The number of polynomial column variations of height at most \(S\) divisible by \(P_*\) is at most \(q^{2(S+1-i)}\). The section is injective on the varying coordinates, and
\[
                         \deg M\ge2S-O(1)-\delta.
\]
Dividing the number of possible variations by the upper bound on the kernel gives (5.33).

\subsubsection{Step 5. Decoupling by the graph of inversion}\label{step-5.-decoupling-by-the-graph-of-inversion}

We use a small finite-field estimate, for which an elementary bound suffices. For a field of size \(Q\), a nontrivial additive character \(\Psi\), and \(A\ne0\),
\[
 \left|\frac1{Q-1}\sum_{x\ne0}\Psi(Ax+B/x)\right|
                              \ll Q^{-1/4}.
 \tag{5.34}
\]
For proof, let \(K(A,B)\) denote the unnormalized sum. Its fourth moment over \(A,B\) counts quadruples with the same sum of the two entries and the same sum of their inverses. If the sum is nonzero, the two elementary symmetric functions are determined. If it is zero there are at most \((Q-1)^2\) quadruples. Thus
\[
                          \sum_{A,B}|K(A,B)|^4\le3Q^4.
\]
The \(Q-1\) pairs \((uA,B/u)\) give the same sum when \(A\ne0\), proving (5.34).

Apply Cauchy--Schwarz to (5.32), averaging first in the \(P_*\) coordinate in the squared expression. Write the two copies of that coordinate as \(x,x'\ne0\). All terms in the other coordinates which do not involve \(x,x'\) cancel. The remaining average over \(\lambda_{J'}\) is a product of sums of the form (5.34). Their linear coefficients, as a joint additive functional on the remaining variables, include
\[
         a_{P_*}(x^{-1}-{x'}^{-1})\,
                       \mathscr L_{P_*}\big|_{J'} .
 \tag{5.35}
\]
The inverse coefficients in the other variables may be arbitrary. The bound (5.34) does not require their control. The additive character \(\chi_1'\) gives no difficulty, since it factors coordinatewise and cancels in the other coordinates.

By (5.33) and the nondegenerate field trace pairing, the probability in \(x,x'\) that the functional (5.35) vanishes on all of \(J''\) is
\[
                         O(q^{-i+O(1)+E_1+\delta}).
\]
Indeed \(x^{-1}-{x'}^{-1}\) has maximal atom at most \(1/(|K_{P_*}|-1)\), and the annihilator of the image has the reciprocal relative size of that image.

Except on this event, at least one factor in the product is bounded by \(O(q^{-B_1/4})\) by (5.34), and all others by one. The square of (5.32) is therefore bounded by
\[
                     O(q^{-i+O(1)+E_1+\delta}+q^{-B_1/4}).
 \tag{5.36}
\]

\subsubsection{Step 6. Order of cutoffs}\label{step-6.-order-of-cutoffs}

There is no need for a quantitative prime-factor independence theorem uniform in a growing number of primes.

First choose the total defect cutoff, then the bound on \(\delta\), the low-prime bound \(B_0\), and the bound \(E_0\). These fix the number and size of the Fourier terms in Step 3. Next choose \(B_1\) sufficiently large to absorb all these fixed constants in (5.36). Bound the total small-prime degree at this new threshold by \(E_1\), and choose the interval for \(P_*\) with lower endpoint sufficiently large relative to \(E_1\) and the preceding constants. All these choices can be made with arbitrarily small exceptional probability by Step 1.

Only now take \(m\to\infty\). Equation (5.36), summed over the bounded Fourier list, makes the difference of (5.27) and (5.28) arbitrarily small. Lemma~\ref{lem:two-defects} restores the discarded total-defect tail.

This proves (5.21).
\end{proof}

\subsection{Passing to independent local columns}\label{passing-to-independent-local-columns}

Let the free columns \(W_i\) have independent Haar distributions at each finite place, and at infinity the distribution of their reversed top coefficients prescribed by the original height boxes. The local matrices have rank two almost surely.

The right hand side of (5.21) has limit the product of the expected local densities in these distributions.

Here are the tightness details of that passage. For any fixed list of finite places and any fixed precision, the residues of the three polynomial columns and their fixed number of top digits are independent and uniform subject to the specified top zeros, for all sufficiently large \(m\). This is just interpolation. The distribution of the local defects has the bounds (5.13)--(5.14), and the tail of the \emph{weighted} product is controlled by Lemma~\ref{lem:two-defects}. For a bounded total defect the appearance of any additional nontrivial local factor is detected at bounded primes and bounded precisions, except for the event of an unbounded total defect itself. The unweighted version of (5.16) shows that the probability of that last event tends to zero uniformly with the bound. In the independent local model the corresponding estimates follow directly from the convergent positive Euler product used in the local part of Lemma~\ref{lem:two-defects}.

First restrict to \(L+I\le B\) and use the finite jets at primes of
degree at most \(B'\), with \(B'\ge B\), together with the fixed
cylinder primes and the infinity jet. A defect prime of degree
greater than \(B'\) forces \(L+I>B'\). The unweighted bound (5.16), with
\(\mu+\nu=L+I\) from (5.15), gives \(\Pr(L+I=k)\ll(k+1)q^{a-k}\); the
truncated weight is at most \(q^B\) by (5.20), so the bounded
approximation has error \(O_q(q^B(B'+1)q^{-B'})\). Take \(m\to\infty\) with \(B,B'\) and the jets fixed,
then let \(B'\to\infty\) at fixed \(B\). Finally let \(B\to\infty\)
using the weighted tail estimates.

There are finitely many possibilities for the top-degree shifts as \(m\) varies modulo three. The following computation is valid on every such residue class.

\subsection{The finite local calculation and minimality}\label{the-finite-local-calculation-and-minimality}

For a simple scalar target, define the finite-place quantity
\[
 K_P(D)=\#\{z\in k_P/\mathcal O_P:
                   D^e z^q+(t-\alpha)z\in\mathcal O_P\}.
 \tag{5.37}
\]
For a two-dimensional target at \(q=3\), use the vector version
\[
 K_{P,G}(D)=
   \#\{z\in(k_P/\mathcal O_P)^2:
            D z^{(3)}+(tI-T_G^{\mathsf t})z\in\mathcal O_P^2\}.
 \tag{5.38}
\]
At a minimal prime, that is at \(v_P D\le1\), both quantities are one. In fact a pole of maximal order \(b\ge1\) among the coordinates gives a pole of order at least \(qb-e>b\) in that coordinate from the nonlinear summand. The other summand cannot cancel it.

The expectation of (5.19), with the appropriate prime conjugation at \(q=9\), is
\[
                   \mathbb E_{D,P}\mathbf1_{\mathcal C_P}K_P(D)
 \tag{5.39}
\]
or its vector counterpart.

One justification, useful also for the Euler product below, is as follows. For fixed \(D\) and Haar-distributed columns, the normalized probability of a linear/additive map taking values in \(P^b\) is the index of its image modulo that precision. In the limit it is the number of characters annihilating the image on the compact local additive group. The perfect local residue pairing identifies those characters with principal parts, and the adjoint of the Cartier coefficient extraction is the indicated Frobenius multiplication.

For the two-dimensional target at \(q=3\), for example, the map is
\(\Lambda_D(y)=C_0(Dy)+(tI-T_G)y\) on \(\mathcal O_P^2\), from (5.3).
For \(z\in k_P^2\) and \(y\in\mathcal O_P^2\), the identity
\(\operatorname{Tr}\res(zC_0(w)\,dt)=\operatorname{Tr}\res(z^3w\,dt)\)
on \(k_P\), the local form of the residue identity of Section 2 (see
Subsection 7.7), gives
\[
 \operatorname{Tr}\res\bigl(z^{\mathsf t}\Lambda_D(y)\,dt\bigr)
 =\operatorname{Tr}\res\bigl((Dz^{(3)}+(tI-T_G^{\mathsf t})z)^{\mathsf t}y\,dt\bigr),
\]
so the principal parts that annihilate the image are those counted in
(5.38).

For the two-stage equation at \(q=9\) this also follows by an explicit triangular elimination. After undoing the coefficient conjugation, the map is
\[
          (f,g)\longmapsto
                (C_3(D f)-g,\ C_3(D g)+(t-\alpha)f).
\]
Change variables in the source by replacing \(g\) with \(g-C_3(D f)\), and eliminate its occurrence in the second output by an additive triangular change in the target. These are measure-preserving continuous additive automorphisms of the compact local groups. The resulting map is the direct sum of an isomorphism and
\[
                         f\longmapsto C_9(D^4 f)+(t-\alpha)f.
\]
This proves (5.39) by local residue adjunction.

The limiting indices and their expectations can be interchanged here either by the bounded defect estimate (5.20) and (5.13), or, for fixed \(D\) on the compact source, by the increasing finite-character annihilator sizes.

In particular, if a local squarefree condition is imposed,
\[
             \mathbb E_W w_P(W)
                 =\Pr_D(\mathcal C_P,\ v_P D\le1)
 \tag{5.40}
\]
when the local cylinder in \(w_P\) includes that condition.

For an unrestricted prime, the expectation is \(1+O_q(Q^{-2})\). This follows without evaluating (5.37) or (5.38): on the full-rank reduction the weight is exactly one, rank deficiency modulo \(P\) has probability \(O(Q^{-2})\), and the weighted compatible defects have the summable estimates (5.13)--(5.14). Consequently the product over the unrestricted primes is convergent.

\subsection{The infinity calculation}\label{the-infinity-calculation}

The infinity density can be computed in the opposite order: fix the top coefficients of \(D\), including its nonzero leading coefficient, and average the two reversed input polynomials.

At \(q=9\), measure the coefficients of \(f\) down from \(m-2\) and of \(g\) down from \(m-1\). In the first output, the coefficient at \(t^{m-1-k}\) of \(C_0(D f)\) uses the \(f\)-digit of index
\[
                                3k+c-1
\]
with coefficient \(\epsilon\), plus previously lower-indexed digits. In the second output the corresponding \(g\)-digit is of index
\[
                                3k+c .
\]
The right hand sides use only indices at most \(k\) of the opposite input. Thus every pair of output digits can be prescribed successively: for the only possible initial equality of indices, \(c=1,k=0\), solve the first output using \(f_0\) after fixing \(g_0\), then the second using \(g_1\). There is no exceptional determinant.

It follows that the expected infinity weight is exactly the infinity-cylinder probability.

At \(q=3\), both inputs have top degree \(m-2\). The successive free index in both coordinates is \(3k+c-1\). For \(k\ge1\), or for \(c=2\), it is a strictly new digit. For \(k=0,c=1\), the output is \((\epsilon+1)\) times the leading input pair. It is either nonsingular or identically zero.

Consequently the expected infinity density is the cylinder probability times
\[
            \lambda_\infty=
            \begin{cases}
                    q^2,&q=3,\ c=1,\ \epsilon=-1,\\
                    1,&\text{otherwise}.
            \end{cases}
 \tag{5.41}
\]
The calculation holds at every finite precision. The bounds (5.13) at infinity, with the bounded codimension, justify the limit.

This identifies the period correction without assuming it as a model.

\subsection{Assembly of the critical theorems}\label{assembly-of-the-critical-theorems}

For a fixed product of local tests, (5.8),
Lemma~\ref{lem:quadratic-mixing} and Subsections 5.7--5.9 give the
limit of the unnormalized average with its indicator:
\[
 q^{-a}\lambda_\infty\Pr(\mathcal C_\infty)
       \prod_P \mathbb E_{D,P}\big[\mathbf1_{\mathcal C_P}K_{P,G}(D)\big],
 \tag{5.42}
\]
where \(K_{P,G}\) means (5.37) for the \(q=9\) problem and (5.38) for the \(q=3\) problem. With no finite restrictions the product is finite.

In particular the all-polynomial surjection averages are bounded, uniformly in \(m\).

For the \(q=9\) problem this gives a uniform all-polynomial bound on \(\#\operatorname{Hom}\), since the target is simple. For the \(q=3\) two-dimensional problem we also need the one-dimensional all-polynomial bound when counting all homomorphisms by their images. It follows from the unrestricted bound in the proof of Theorem~\ref{thm:linear}.

Now use (2.2) for a single prime \(P\) to bound the effect of nonminimality at all primes of degree \(>B\):
\[
 \mathbb E_D\!\left[
       \mathbf1_{\exists P:\,\deg P>B,\ P^2\mid D}
                   \#\operatorname{Hom}(H_D,G)\right]
                \ll_q\sum_{\deg P>B}|P|^{-2}.
 \tag{5.43}
\]
Indeed on the subfamily \(D=P^2D'\) the unconditioned \(D'\) is uniform in the smaller degree, and the loss in (2.2) is only \(q^a\).

Impose squarefreeness at all primes of degree \(\le B\) in (5.42).
Their \(K\)-factors disappear by (5.40). Send \(B\to\infty\) using
(5.43), the ordinary density of squarefree polynomials, and the
convergence of the unrestricted-prime product. In each product atom
the resulting unnormalized limit is the joint density of the tests
and squarefreeness times \(q^{-a}\lambda_\infty\). For a finite union,
sum these limits and the joint densities as in Section~1. Dividing
by the positive total density gives \(q^{-a}\lambda_\infty\).
This proves Theorems~\ref{thm:q9} and \ref{thm:dim2}, with their
fixed cylinder conditions.

\section{Minimal families without a common law}\label{sec:sparse}

\subsection{The bounded-orbit description}\label{the-bounded-orbit-description}

Write \(k=\mathbb F_q\), \(A=k[t]\), \(K_\infty=k((t^{-1}))\). Let
\[
\phi_t=t+\sum_{i=1}^{R}g_i\tau^i,\qquad g_i\in A,\qquad g_R\ne0.
\]
Here \(\tau x=x^q\).

For a power \(b\) of the characteristic, with the \(b\)-power map an automorphism of \(k\), use the operator
\[
\mathcal C_b\left(\sum_j a_j t^j\right)
       =\sum_j a_{bj+b-1}^{1/b}t^j.
\]
We will also use its rational-function and local versions. In particular,
\[
\mathcal C_b(f^b h)=f\,\mathcal C_b(h).
\]

Define
\[
L_\phi h=t h+\sum_{i=1}^R\mathcal C_{q^i}(g_i h)
\quad(h\in A).
\]

\begin{proposition}\label{prop:orbit}

There is an \(A\)-module identification
\[
\boxed{\quad
H_\phi^\vee=
\{h\in A:\ \sup_{j\geq0}\deg L_\phi^j h<\infty\}.
\quad}                                                    \tag{6.1}
\]
The dual is the \(k\)-linear dual with the transpose \(A\)-action.

\end{proposition}\begin{proof}

Use the residue pairing, equivalently the coefficient of \(t^{-1}\) in a product. The annihilator of \(A\subset K_\infty\) is \(A\) itself. The transpose of \(x\mapsto g_i x^{q^i}\) is \(h\mapsto\mathcal C_{q^i}(g_i h)\).

The exponential image is open, so the quotient
\[
H_\phi=K_\infty/(A+\exp_\phi K_\infty)
\]
is finite. Its dual is an \(L_\phi\)-stable finite-dimensional subspace of \(A\), hence consists of bounded-orbit polynomials.

Conversely, for such a polynomial \(h\) and any \(x\in K_\infty\),
\[
\langle h,\exp_\phi x\rangle
=\langle L_\phi^j h,\exp_\phi(t^{-j}x)\rangle.
\]
The second factor on the right goes to zero and the first ranges over a fixed finite-dimensional space. The pairing is therefore zero for large \(j\). This proves that \(h\) annihilates the exponential image.
\end{proof}

\subsection{The infinity boundary}\label{the-infinity-boundary}

First take the pure module
\[
\phi_t=t+g\tau^R,\qquad Q=q^R.
\]
Write
\[
d_g=\deg g=(Q-1)(n+1)+\rho,\qquad 1\leq\rho\leq Q-1.
\]
We concern ourselves with \(n\geq1\).

For \(h\) of degree \(l\),
\[
\deg\mathcal C_Q(gh)\leq
\left\lfloor\frac{d_g+l+1}{Q}\right\rfloor-1.              \tag{6.2}
\]
Consequently, every \(h\) of degree \(l\geq n\) has
\(\deg L_\phi h=l+1\), whereas \(L_\phi\) maps \(A_{<n}\) to \(A_{\leq n}\).

Put \(V=A_{<n}\), and write
\[
L_\phi|_V=X+\ell\,t^n,\qquad X:V\longrightarrow V,\quad
\ell:V\longrightarrow k.
\]
Then
\[
\boxed{\ H_\phi^\vee=\bigcap_{j\geq0}\ker(\ell X^j).\ }       \tag{6.3}
\]
This is the largest invariant subspace invisible to the output \(\ell\).

If \(\rho=1\) and the leading coefficient of \(g\) is \(-1\), the boundary is identically zero. Thus
\[
\dim_k H_\phi=n.                                             \tag{6.4}
\]
This is the period boundary in this normalization.

\subsection{A digital family with arbitrarily large \texorpdfstring{\(t\)}{t}-torsion in the class module}\label{a-digital-family-with-arbitrarily-large-rational-torsion}

\begin{theorem}\label{thm:digital}

Let \(Q=q^R\) be odd, and set \(e=(Q-1)/2\). There are families of monic squarefree polynomials \(D\), of degrees tending to infinity, for which
\[
\phi_t=t+D^e\tau^R
\]
is a quadratic twist of \(t+\tau^R\), is scalar-minimal, has nonperiod infinity type, and satisfies
\[
\dim_k H_\phi[t]\longrightarrow\infty.
\]

More precisely, choose \(k_0=2p_0\), where \(p_0\) runs through sufficiently large primes different from the characteristic, and put
\[
N=\frac{Q^{k_0}-1}{Q-1}.
\]
One may take all the squarefree members of
\[
D=e+t^N+t^2F(t)^Q,\qquad
\deg(t^2F^Q)<N.                                               \tag{6.5}
\]
For every such member,
\[
\dim_k H_\phi[t]\ \geq\ \frac1{k_0}\binom{k_0}{Q}.           \tag{6.6}
\]

Here and below integers occurring as polynomial coefficients are read in \(k\).

\end{theorem}

Cyclic digit orbits also appear in Niedbala Giraudin's constructions for
the analytic rank of twists of the Carlitz module and its tensor powers
\cite[Theorem~1(ii),(iv), Sections~4--5 and Theorem~13]{NiedbalaGiraudin}.
Here the cycles of binary words give a lower bound for the dimension of
the \(t\)-torsion \(H_\phi[t]\) of the class module for every squarefree member of
the family in \textup{(6.5)}.

\begin{proof}

The exponents of \(D^e\) congruent to \(0\) or \(1\) modulo \(Q\) come solely from
\[
e^e,\qquad e^e t^N,
\]
respectively. Indeed \(N\equiv1\bmod Q\). An occurrence of \(t^2F^Q\) gives residue at least \(2\), and the total residue before reduction is at most \(2e=Q-1\).

Use binary strings \((d_0,\ldots,d_{k_0-1})\) of weight \(Q\), and set
\[
S=\sum_{i=0}^{k_0-1}d_iQ^i,\qquad
a=\frac{S-Q}{Q-1}.
\]
All rotations have \(a\geq1\) integral. The congruence is integral because \(S\equiv1\bmod(Q-1)\). Moreover
\[
a\equiv-d_0\bmod Q.
\]

On the monomial \(t^{a-1}\) the operator \(t^{-1}\mathcal C_Q(D^e\,\cdot)\) has just one contributing term. It sends it to \(e^e t^{a'-1}\), where
\[
a'=\frac{a+d_0N}{Q}-1.
\]
The integer \(a'\) is the integer attached to the cyclic rotation of the string by one position.

The strings all have full period \(k_0\), since \(\gcd(k_0,Q)=1\) and a string of smaller period would have weight divisible by a nontrivial divisor of \(k_0\). Because \(e^{2e}=1\) in \(k\) and \(k_0\) is even, \((-e^e)^{k_0}=1\). On every one of the disjoint cycles there is therefore a nonzero vector satisfying
\[
h=-t^{-1}\mathcal C_Q(D^e h).
\]
These are independent kernel vectors of \(L_\phi\). Equation (6.1) puts them in \(H_\phi^\vee\), proving (6.6).

To count squarefree members of (6.5), differentiate:
\[
D'=t^{N-1}+2tF^Q.
\]
A repeated root \(\alpha\) would satisfy
\(\alpha^N=-2e=1\). Thus the only possible repeated prime factors
divide \(t^N-1\), and their degrees divide \(Rk_0\). Apart from
primes whose degrees divide \(2R\), all such degrees are at least
\(p_0\). At each prime there is one forbidden residue class of \(F\).
For fixed \(q,R\), the joint modulus at the exceptional small
primes fits within the coefficient box for large \(p_0\). Excluding
the one class at each of these primes leaves a proportion at least
\[
 \prod_{j\mid 2R}(1-q^{-j})^{q^j/j}
 \ \ge\ \exp\!\left(-2\sum_{j\mid 2R}1/j\right)>0 .
\]
The total fraction excluded by the remaining primes is
\(O_R(1/p_0)\), by the prime-polynomial bound and the bounded
number of divisors of \(2Rp_0\).

Hence the family has cardinality \(q^{N/Q+O_R(1)}\).

Squarefreeness implies scalar minimality since all nonzero valuations of \(D^e\) are \(e<Q-1\). Finally \(N\) is even, so \(eN\equiv0\bmod(Q-1)\), giving the nonperiod infinity type.
\end{proof}

\subsection{An oscillating binomial family}\label{an-oscillating-binomial-family}

\begin{proposition}\label{prop:binomial}

For \(Q=q^R\) odd and
\[
D=t^{Q^j-1}+c,\qquad c\in k^\times,\qquad e=(Q-1)/2,\qquad j\in\mathbb Z_{\ge1},
\]
one has \(H_\phi[t]=0\) for \(\phi_t=t+D^e\tau^R\).

\end{proposition}\begin{proof}

Write \(N=Q^j-1\). On a monomial \(t^{a-1}\) there is at most one nonzero term in \(t^{-1}\mathcal C_Q(D^e t^{a-1})\), with new index
\[
a'=\frac{a+iN}{Q}-1,\qquad 0\leq i\leq e.
\]
A nonzero fixed vector of the signed operator requires a cycle of its partial monomial map. Put \(x=a+Q/(Q-1)\). The map becomes
\[
x'=\frac{x+iN}{Q}.
\]
On a cycle one has \(0<x/N\leq1/2\). Going backwards \(j\) steps in the cycle gives, modulo \(1\),
\[
\frac{x_{\rm previous}}N
 \equiv \frac{Q^j x}N
 \equiv \frac xN+\frac1{Q-1}.
\]
The orbit under addition of \(1/(Q-1)\) cannot be contained in \((0,1/2]\). This also excludes \(Q=3\), since the endpoint \(0\) is not allowed. Thus there is no cycle. A finite-support fixed vector for a partial monomial map without a cycle must vanish.
\end{proof}

Take now the single binomial prescription
\[
D_m=t^m+e,\qquad p\nmid m,
\]
even restricting to \(e m\equiv0\bmod(Q-1)\). All its members are monic squarefree. Along the degrees in Theorem~\ref{thm:digital} its \(t\)-ranks tend to infinity. Along the degrees in Proposition~\ref{prop:binomial} the \(t\)-rank is zero.

The probability of nonzero \(t\)-torsion therefore fails to converge. Randomizing the nonzero constant coefficient does not repair the discrepancy: the positive subsequence has at least one favorable choice of constant out of \(q-1\), and the negative subsequence has none.

The binomials and the slice in (6.5) have exponentially small
density among all monic squarefree polynomials of the same degrees.

\section{Polynomial coefficient families}\label{sec:box}

\subsection{Ensembles and the moment formula}\label{ensembles-and-the-moment-formula}

As in Section 6, use \(A=k[t]\), \(k=\mathbb F_q\). The following two settings are covered by a single calculation.

\begin{itemize}
\tightlist
\item
  \textbf{Full leading-coefficient setting:} \(R\geq1\), \(b=q^R\geq3\), \(s=1\). The module is
  \[
  \phi_t=t+\sum_{1\le i<R}g_i\tau^i+cD\tau^R .
  \]
\item
  \textbf{Norm-power setting:} \(R=1\), \(q=b^s\), \(b\geq3\) a power of the characteristic. The module is
  \[
  \phi_t=t+cD^{(q-1)/(b-1)}\tau .
  \]
\end{itemize}

In both cases put \(Q=q^R=b^s\), \(E=(Q-1)/(b-1)\), fix \(c\in k^\times\), and write \(s_M(H)=\#\operatorname{Surj}_A(H,M)\) and draw \(D\) monic uniformly of degree
\[
d=(b-1)(n+1)+\rho,\qquad 1\leq\rho\leq b-1.
\]
In the full leading-coefficient setting each lower coefficient can be zero or independently uniform in the box
\[
\deg g_i\leq(q^i-1)(n+1)+\min(\rho-1,q^i-1).               \tag{7.1}
\]
The use of the smaller box without the last summand is equally valid.

Define, at a finite place \(P\), the module
\[
Z_P(\phi)=
\{z\in K_P/O_P:\text{ the orbit under }\phi_t
                         \text{ has bounded pole order}\}.   \tag{7.2}
\]
This is finite on the full-measure local set where the leading
coefficient is nonzero. Here \(P\) specifies a place of the
coefficients. The primary support of \(Z_P(\phi)\) refers to its
\(A\)-module structure.

Ingram \cite{Ingram} studies the filled Julia set \(\phi^{\mathrm{FJ}}\),
the points with bounded \(A\)-orbit, and its subset \(\phi^{0}\), the
points of the connected component of \(0\) in its closure for the
Berkovich topology; \(\phi^{\mathrm{FJ}}(K_P)\) and \(\phi^{0}(K_P)\)
denote their \(K_P\)-rational points \cite[\S1]{Ingram}. By
\cite[Lemma~3.1]{Ingram}, a point lies in \(\phi^{\mathrm{FJ}}\) as soon
as its \(\phi_t\)-orbit is bounded. When the coefficients of \(\phi_t\)
lie in \(O_P\), the ring \(O_P\) is \(\phi_t\)-stable, so a class in
\(K_P/O_P\) has an orbit of bounded pole order exactly when a lift has a
bounded orbit; hence \(Z_P(\phi)=\phi^{\mathrm{FJ}}(K_P)/O_P\).
For \(\phi_t=t+\sum_i a_i\tau^i\), \cite[Lemma~3.9]{Ingram} identifies
\(\phi^{0}\) with a closed disk about \(0\); in the normalized valuation
of \(K_P\), \(\phi^{0}(K_P)\) is the set
\[
 v_P(x)\ge -\min_{a_i\ne0}\frac{v_P(a_i)}{q^i-1}.
\]
On the nonzero-leading-coefficient locus, scalar minimality in (7.3)
puts the minimum in \([0,1)\), so \(\phi^{0}(K_P)=O_P\).
For a pure module, scaling the sole nonlinear coefficient to one over
a finite extension gives potentially good reduction, and then
\(\phi^{\mathrm{FJ}}(K_P)=\phi^{0}(K_P)\) by the last sentence of
\cite[Theorem~1.5]{Ingram}. This gives the vanishing of \(Z_P\) in the
pure scalar-minimal case. Without scalar minimality the disk can be
larger than \(O_P\).

For the limiting local coefficients, use independent additive Haar measures on the coefficient rings \(O_P\), taking the lower coefficients prescribed zero to be zero. In the norm-power setting draw \(D\) Haar and form its indicated power.

There are two sampling conventions in the result:

\begin{itemize}
\tightlist
\item
  the unrestricted box.
\item
  the scalar-minimal box, in which there is no \(P\) with
  \[
  P^{b-1}\mid D,\qquad P^{q^i-1}\mid g_i\quad(i<R).         \tag{7.3}
  \]
\end{itemize}

In the second convention condition at each finite place on the exclusion of the simultaneous divisibilities in (7.3). Define
\[
Z=\bigoplus_P Z_P.
\]

\begin{theorem}\label{thm:box}

For these ensembles \(Z\) is almost surely finite. For every fixed finite \(A\)-module \(M\) of \(k\)-dimension \(m\) satisfying
\[
\boxed{\quad sm\leq b-1,\quad}                              \tag{7.4}
\]
one has
\[
\boxed{\quad
\lim_{n\to\infty}\mathbb E\,s_M(H_\phi)
  =|M|^{-u}\,\mathbb E|\operatorname{Hom}_A(M,Z)|,
\qquad
u=\begin{cases}
0,&s=1,\ \rho=1,\ c=-1,\\
1,&\text{otherwise}.
\end{cases}
\quad}                                                       \tag{7.5}
\]
The assertion holds jointly with indicators of fixed finite congruence conditions on the coefficient variables, with their corresponding local expectations on the right.

For pure scalar-minimal modules \(Z=0\) and the right side is \(|M|^{-u}\).

\end{theorem}

The moment formula includes the joint averages under finite congruence
tests and the boundary \(sm=b-1\).
In the scalar-minimal rank-one linear family every target of
dimension at most \(q-1\) is allowed. At \(q=3\) with squarefree
\(D\), write \(r_\lambda=\dim_{\mathbb F_3}H_\phi[t-\lambda]\).
Then
\[
 \lim\mathbb E(3^{r_\lambda}-1)=3^{-u},\qquad
 \lim\mathbb E(3^{r_\lambda}-1)(3^{r_\lambda}-3)=3^{-2u}.
 \tag{7.6}
\]
The dimension-two range also includes the cyclic target
\(A/(t-\lambda)^2\), the simple targets at irreducible quadratics
and the direct sums of distinct degree-one simples. The norm-power
case \(b=3,s=2\) gives the \(q=9\) degree-one moments.

\subsection{Linearization and the correct number of random columns}\label{linearization-and-the-correct-number-of-random-columns}

For \(M=0\) both sides of (7.5) are one. Assume \(m>0\). Write \(T\) for the matrix of \(t\) on \(M\) in a fixed \(k\)-basis. A surjection \(H_\phi\to M\) is dual to an injection \(M^\vee\to H_\phi^\vee\). Its coordinate polynomials form a column \(h_0\) of \(m\) linearly independent polynomials, of degrees \(<n\).

In the full leading-coefficient setting the equations are
\[
\mathcal C_b(Dh_0)
 =c^{-1}\left((T-tI)h_0-\sum_{1\le i<R}\mathcal C_{q^i}(g_i h_0)\right).
                                                                    \tag{7.7}
\]
The degree bound on \(h_0\) follows as in (6.2), using (7.1).

In the norm-power setting use the identity
\[
\bigl(\mathcal C_b(D\,\cdot)\bigr)^s
 =\mathcal C_{b^s}\bigl(D^{1+b+\cdots+b^{s-1}}\,\cdot\bigr).
\]
Introduce
\[
h_j=\mathcal C_b(Dh_{j-1}),\quad 1\leq j<s.
\]
The degrees of these auxiliary polynomials are at most \(n\). The stack \(h=(h_0,\ldots,h_{s-1})\) satisfies
\[
\mathcal C_b(Dh)=\mathcal T h,\qquad
\mathcal T(h_0,\ldots,h_{s-1})
  =(h_1,\ldots,h_{s-1},c^{-1}(T-tI)h_0).                  \tag{7.8}
\]
There is exactly one auxiliary stack for each original solution.

Set \(l=sm\). Each row of the stack has length \(n\) or \(n+1\), and the total number of free coefficients of the stack is
\[
l(n+1)-m.                                                    \tag{7.9}
\]

Decompose the polynomial entries into \(b\) digits:
\[
h=\sum_{a=0}^{b-1} t^a H_a^{[b]},
\]
where \(H=[H_0|\cdots|H_{b-1}]\) is an \(l\)-by-\(b\) polynomial matrix and \([b]\) means entrywise \(b\)-th power, including the variable. Similarly write
\[
D=\sum_{a=0}^{b-1}t^{b-1-a}\widetilde G_a^b.
\]
The leading monomial in \(D\) prescribes one leading monomial among the \(\widetilde G_a\). The remaining \(G_a\) are independent uniform polynomials of degree at most
\[
v_a=\left\lfloor\frac{d+a}{b}\right\rfloor-1,\qquad
\sum_a(v_a+1)=d.                                             \tag{7.10}
\]

The equation on the stack is now
\[
\boxed{\qquad H\widetilde G=\mathcal B(H).\qquad}           \tag{7.11}
\]
Its right side has the form
\[
\mathcal B(H)=\mathcal T H^{[b]}e+
           \sum_{\nu<b} \mathcal T_\nu H^{[\nu]}e_\nu,
\qquad e=(1,t,\ldots,t^{b-1})^t .                           \tag{7.12}
\]
The leading matrix \(\mathcal T\) is invertible over \(k(t)\), with entries of degree at most one. In (7.7) it is \(c^{-1}(T-tI)\). The other exponents in (7.12) are \(b/q^i>1\). They occur only in the full leading-coefficient setting, and follow from
\[
\mathcal C_{q^i}(g_i h)
 =\sum_a H_a^{[b/q^i]}\mathcal C_{q^i}(g_i t^a).
\]
The other vector coefficients in (7.12) are fixed when the lower \(g_i\) are fixed, and have degree \(O_b(n)\). Their coefficient sizes will never enter an estimate. In the norm-power setting the sum of lower terms is absent.

\subsection{The image bundle, including singular matrices}\label{the-image-bundle-including-singular-matrices}

The variable part of (7.11) is the map on global sections of
\[
H:\ \bigoplus_{a=0}^{b-1}\mathcal O(v_a)
                    \longrightarrow \mathcal O(n)^l         \tag{7.13}
\]
on \(\mathbf P^1_k\). The degree bounds on the digit columns give exactly such a map. Some entries have a bounded additional vanishing condition at infinity.

Let \(j\) be the generic rank of \(H\). Its image sheaf \(I\) is a
vector bundle of rank \(j\). By \cite[Theorem~4.1, p.~211]{HM},
\(I\simeq\bigoplus_{i=1}^j\mathcal O(d_i)\) over \(k\) for integers
\(d_i\). Since \(I\hookrightarrow\mathcal O(n)^l\), each summand
maps nontrivially to some copy of \(\mathcal O(n)\), so \(d_i\le n\).
Put \(a_i=n-d_i\). Thus
\[
I=\bigoplus_{i=1}^j\mathcal O(n-a_i),\qquad
a_i\geq0,\qquad A_0=\sum_i a_i .
\]
The \(a_i\) are no larger than \(\max_a(n-v_a)\), since the image is generated by the source in (7.13).

The kernel bundle has rank \(b-j\) and degree
\[
d-b-jn+A_0.
\]
Every summand has degree at most \(\max v_a\). Hence its least summand degree is at least
\[
d-b-jn+A_0-(b-j-1)\max v_a.
\]
This tends to \(+\infty\) if \(j<b-1\). When \(j=b-1\) the kernel is a line bundle of degree
\[
\rho-1+A_0\geq0.                                             \tag{7.14}
\]
In particular the first cohomology of the kernel vanishes in all cases under consideration, for large \(n\).

It follows that the probability over \(D\) of solving (7.11) for a fixed stack is either zero, or
\[
q^{-j(n+1)+A_0}.                                             \tag{7.15}
\]
The zero case is exactly failure of the affine right side to be a global section of the image. It is important not to bound all contributions by the nonzero value in (7.15).

Here is the counting estimate for possible images. Twist by \(\mathcal O(-n)\), represent its inclusion by a polynomial \(l\)-by-\(j\) matrix \(U\) whose column \(i\) has degree bound \(a_i\), and factor \(H=UV\) with the corresponding column bounds on \(V\). Put
\[
\Delta=\sum_{i,h}(a_i-a_h)_+ .
\]
Counting \(U\), and dividing by the bundle automorphisms of \(\bigoplus_i\mathcal O(-a_i)\), gives at most
\[
O_{b,q}\bigl(q^{l A_0-\Delta}\bigr)
\]
choices, with a bounded factor for summand permutations. The automorphism bound follows from the matrix of Hom spaces of the line summands: the diagonal blocks of equal degree supply general linear groups and the off-diagonal allowed blocks supply their full additive dimensions.

For a given \(U\) the number of choices for \(V\) is at most
\[
O_{b,q}\bigl(q^{jn-b A_0}\bigr).
\]
Indeed the bound for \(V_{ia}\) is \(n-v_a-a_i\), and the \(v_a\)'s differ by at most one. These estimates deliberately allow extra choices at infinity.

Combining with (7.15), the total possible contribution for a fixed splitting type is at most
\[
O_{b,q}\bigl(q^{-(b-l-1)A_0-\Delta}\bigr).                 \tag{7.16}
\]
The number of splitting types at fixed \(A_0\) is polynomial in \(A_0+1\).

\subsubsection{Elimination of deficient rank}\label{elimination-of-deficient-rank}

Suppose \(j<l\), and first keep \(A_0\) bounded. Let \(W\subset k(t)^l\) be the column span of \(U\). Write
\[
h=U^{[b]}v,\qquad v_i=\sum_a t^a V_{ia}^b.
\]
Finite compatibility implies that \(\mathcal B(UV)\) belongs to \(W\). Unless
\[
\mathcal T W^{[b]}\subset W,                                \tag{7.17}
\]
a row annihilating \(W\) gives a nontrivial polynomial equation of degree at most \(b\) in some free entry \(V_{ia}\). Its top power has nonzero coefficient. The lower terms in (7.12) cannot cancel it. The number of free coefficients in that entry tends to infinity, so the fraction of solutions tends to zero.

If (7.17) holds, it is equality. Measure the height of \(W\) by the maximum degree of primitive Plücker coordinates. Taking exterior powers of
\(W^{[b]}=\mathcal T^{-1}W\), and using the complementary minors of \(\mathcal T\), gives
\[
b\,\operatorname{ht}(W)\leq
   \operatorname{ht}(W)+l-j.
\]
Since \(l\leq b-1\) and \(j\geq1\), the height must be zero. Thus \(W\) is constant. In (7.7), a proper constant \(W\) contradicts the independence of the rows of \(h_0\). In (7.8), independence forces projection onto the first \(m\) coordinates to be surjective. The coefficient of \(t\) in (7.17) then puts the entire last block in \(W\). The shift part puts all the preceding blocks in \(W\). This is again a contradiction. Rank zero is excluded by \(h_0\)'s independence.

For \(l<b-1\) the summable estimate (7.16) now eliminates the deficiencies. Extra work is needed when \(l=b-1\).

\subsection{The critical image-tail lemma}\label{the-critical-image-tail-lemma}

The next estimate is where the compatibility condition missing from a bare square-root or dimension estimate is used.

\begin{lemma}\label{lem:critical-tail}

Suppose \(l=b-1\), \(b\geq3\). In the sum of (7.15) over the admissible stacks, the contribution with \(A_0>A\) and compatible right side tends uniformly to zero as \(A\to\infty\). The contribution from ranks \(j<l\) tends to zero.

The estimate is uniform in the fixed lower polynomials in (7.12) of the indicated degree bounds.

\end{lemma}\begin{proof}

In (7.16) one now has just \(O(q^{-\Delta})\). The case when some \(a_i<A_0/(2j)\) is summable because then the spread of the \(a_i\)'s, and hence \(\Delta\), is at least \(A_0/(2j)\).

Consider the remaining balanced types, where every \(a_i\gg_b A_0\). We can perform the upper-bound count using matrices \(U\) with independent uniform entries in their column degree boxes and independent \(V\) in their boxes, dividing by the same automorphism factor afterwards.

For \(j<l\), fix \(V\) of rank \(j\). The vector \(v\) above is nonzero. The minors expressing the condition
\[
\mathcal B(UV)\in\operatorname{span}U
\]
include a nonzero polynomial in the entries of \(U\), of bounded degree. To see this, its highest homogeneous part is given by a minor of
\[
[\,U\mid \mathcal T U^{[b]}v\,].
\]
Over an algebraic closure of \(k(t)\) one can choose the columns so that the last vector lies outside their span: after a constant-in-the-variables change of columns this amounts to choosing \(u\) with \(\mathcal T u^{[b]}\) not proportional to \(u\), then completing the other columns. An invertible matrix followed by a nontrivial power map cannot fix all lines. The elementary polynomial zero bound on independent finite subsets of a field now gives \(O_b(q^{-c_b A_0})\).

It remains to treat \(j=l\). We give details of the large-prime argument, since a loss of a factor \(q^{A_0}\) at this step would invalidate the endpoint.

Write \(a=A_0\) and \(F=\det U\). For matrices with the balanced column degrees the following properties hold outside a set of probability decreasing faster than every negative power of \(a\):

\begin{itemize}
\tightlist
\item
  \(F\ne0\) and \(\deg F\geq a/2\).
\item
  \(F\) has a prime divisor of degree \(>\sqrt a\).
\end{itemize}

For the first property use the reversed matrix at infinity. A square Haar matrix over a discrete valuation ring with residue size \(Q_0\) satisfies
\[
\mathbb P(v(\det U)\geq h)\leq C_l Q_0^{-h}.                \tag{7.18}
\]
Indeed, pivoting on a minimum-valuation entry of the first column shows that the determinant valuation is a sum of independent geometric variables with tails \(Q_0^{-ih}\), \(1\leq i\leq l\). The same bound applies to polynomial matrices for precision not exceeding the shortest entry length. This suffices at infinity.

For the second property, if all the prime factors have degree at most \(B=\lfloor\sqrt a\rfloor\), a determinant of degree at least \(a/2\) has a divisor with degree between \(L-B\) and \(L\), where \(L\) is a sufficiently small fixed positive multiple of \(a\), less than the shortest entry length. For any such divisor \(J\), (7.18) and the Chinese remainder theorem give
\[
\mathbb P(J\mid F)\leq C_l^{\omega(J)}|J|^{-1}.
\]
The sum of these bounds over \(B\)-smooth \(J\) in the indicated interval is at most
\[
q^{-(L-B)/B}
 \prod_{\deg P\leq B}
 \left(1+
 C_l\,\frac{|P|^{-1}q^{\deg P/B}}
              {1-|P|^{-1}q^{\deg P/B}}\right)
 \leq B^{O_l(1)}q^{-(L-B)/B}.
\]
The last inequality follows by grouping the logarithm by degree. This proves the two properties.

We now show that, except with probability \(O_b(a^{O_b(1)}q^{-c_b\sqrt a})\), the compatibility condition fails at some such large prime. Use \(U=[U_1|\cdots|U_{l-1}|w]\), and write \(\nu\) for the cofactor row annihilating the first \(l-1\) columns. These columns are independent modulo all primes of degree \(>\sqrt a\), outside an exceptional set of the same order of probability. Here is an elementary justification of this frequently useful assertion. Add the columns successively. For a given choice of pivot rows for the preceding independent columns, two residual nonpivot coordinates of the new column must vanish modulo a prime for dependence to occur. Expose the first determinant. It is identically zero only with exponentially small probability in the shortest column length. Otherwise it supplies a list of \(O(a)\) primes. At each listed prime the second independent entry has probability at most
\(q^{-\min(\deg P,\min a_i+1)}\) of satisfying the required equation. Sum over the bounded number of pivot choices. The induction begins with two entries of the first column.

For a large divisor \(P\mid F\), the two required equations are then
\[
\nu w=0,\qquad \nu\mathcal B(UV)=0\pmod P.                 \tag{7.19}
\]

First exclude the case \(\nu\mathcal T\) is proportional to \(\nu^{[b]}\) modulo \(P\). Every such prime divides the polynomial
\(\nu\mathcal T U_1^{[b]}\). This polynomial is nonzero outside an exponentially small exceptional set, by the same nonconstant-line argument used above. It supplies \(O_b(a)\) primes. At any one of these, the last column must still satisfy \(\nu w=0\). This costs \(q^{-\min(\deg P,\min a_i+1)}\).

If \(n\) is much larger than \(a\), there is a particularly simple finish. Condition on \(U\), choose a large determinant prime, and use an entry \(V_{i0}\) with \(\nu\mathcal T U_i^{[b]}\ne0\bmod P\). There is such an entry in the nonproportional case. Its polynomial box covers the residue field modulo \(P\) when \(n\) exceeds a sufficiently large constant times \(a\). The second condition in (7.19) is a nonzero polynomial of degree at most \(b\) in that entry and therefore costs at most \(b/|P|\).

Otherwise \(n=O_b(a)\). Fix \(V\), and permute the columns so that the coefficient \(v_l\) of the last column in \(U^{[b]}v\) is nonzero. The primes dividing \(v_l\) are another list of \(O_b(a)\) exceptional primes, handled by \(\nu w=0\). For all other primes in the nonproportional case choose indices \(k,r\) with
\[
\nu_k\ne0,\qquad
\nu_k^b(\nu\mathcal T)_r-\nu_r^b(\nu\mathcal T)_k\ne0
                   \pmod P.
\]
Eliminate \(w_k\) in the second equation of (7.19) using the first one, clearing the denominator by \(\nu_k^b\). The resulting polynomial is independent of \(w_k\). As a polynomial in \(w_r\) its coefficient of degree \(b\) is
\[
v_l\big(\nu_k^b(\nu\mathcal T)_r-
                         \nu_r^b(\nu\mathcal T)_k\big).
\]
The lower powers in (7.12) make no contribution to this coefficient.

For each possible pair \(k,r\), expose everything except \(w_k\), using \(w_r\) last. If the displayed coefficient is not identically zero, the resultant polynomial is identically zero with probability \(O_b(q^{-\min a_i})\). Otherwise the pair is irrelevant. A nonzero resultant has degree \(O_b(a)\), and gives a list of primes independent of \(w_k\). The first equation of (7.19) now costs \(q^{-\min(\deg P,\min a_i+1)}\) for each prime on this list. This proves the asserted bound.

Together with (7.16), the resulting estimates are summable over splitting types and \(a\). The bounded-\(a\) deficient rank case was treated in Subsection 7.3.
\end{proof}

\textbf{A useful by-product of the proof.}
Let \(l=b-1\ge2\), and write the lower exponents \(\nu\) of (7.12) as
\(\mu<b\), since \(\nu\) denotes the cofactor row of (7.19). Let \(U\)
be an \(l\)-by-\(l\) polynomial matrix with independent entries,
\(U_{ij}\) uniform among the polynomials of degree at most
\(\beta_{ij}=n/b+O(1)\). Put \(\beta_-=\min\beta_{ij}\) and
\(\delta=\max\beta_{ij}-\beta_-=O(1)\); for the digit block of
Lemma~\ref{lem:jet-mixing}, \(\beta_{i\alpha}=\lfloor(n_i-1-\alpha)/b\rfloor\) for the digit
index \(\alpha=1,\dots,b-1\), and \(\delta\le1\). Fix \(N\), \(C_0\) and \(C_1\). Before \(U\) is drawn,
prescribe a list \(\Lambda_n\) of at most \(N\) tuples
\((z,(z_\mu)_\mu)\) of vectors in \(A^l\), with \(z\ne0\),
\(\deg z\le C_0\) and \(\deg z_\mu\le C_1n\). Let \(f\) be the monic
part of \(\det U\) away from a fixed finite set of small primes. Then,
with probability tending to one as \(n\to\infty\), uniformly in such
lists, \(\det U\ne0\) and no tuple satisfies the relation
\[
\mathcal T U^{[b]}z+\sum_{\mu<b}\mathcal T_\mu U^{[\mu]}z_\mu
                   \in U A^l                                      \tag{7.20}
\]
modulo \(f\). Writing \(X\) for the left side, this means
\(X\notin UA^l+fA^l\): \(X\) has nonzero image in the \(f\)-primary
part \(\operatorname{coker}(U)/f\operatorname{coker}(U)\) of the
cokernel. More precisely, outside a set of probability
\(O\bigl((1+N)n^{O(1)}q^{-c_b\sqrt n}\bigr)\), with \(c_b>0\) depending only
on \(b\), every tuple has a prime \(P\mid\det U\) of degree
\(>\sqrt{l\beta_-}\) with \(X\notin UA^l+PA^l\). The implied constants
depend on \(q\), \(b\), \(C_0\), \(C_1\), the \(O(1)\) in
\(\beta_{ij}\), and the degrees of the entries of \(\mathcal T\) and
\(\mathcal T_\mu\). The uniformity in the list is
what the proof of Lemma~\ref{lem:jet-mixing} needs: there, at fixed
\(L\), the list of vectors (7.28) is finite and independent of \(U\),
but its lower vectors carry the coefficients \(g_i\) and so change
with \(n\).

\begin{proof}[Proof of the by-product]
We run the balanced case \(j=l\) of the proof of
Lemma~\ref{lem:critical-tail} in its branch \(n=O_b(a)\), with
\(a:=l\beta_-\asymp n\). The substitutions are \(\beta_-\) for
\(\min a_i\), \(z\) for \(v=V^{[b]}e\), and \(z_\mu\) for the lower
vectors \(V^{[\mu]}e_\mu\). There is no \(V\), so the branch \(n\gg a\)
does not arise. That proof uses two things about the matrix: each entry
is uniform on its full box of polynomials of degree at most
\(\beta_{ij}\), so that it takes at least \(q^{\beta_-+1}\) values
conditionally on the others and is uniform modulo every \(J\) of degree
at most \(\beta_-+1\); and every polynomial in sight has degree
\(O(a)\). Both hold here.

Let \(\Pi\) be the set of monic primes of degree \(>\sqrt a\), and put
\(F=\det U\). For each of the \(l\) choices of a last column, write
\(U=[U_1|\cdots|U_{l-1}|w]\), and let \(\nu\) be the cofactor row,
\(\nu y=\det[U_1|\cdots|U_{l-1}|y]\). Then \(\nu U_i=0\) for \(i<l\),
\(\nu w=\pm F\), and \(\nu\) depends only on \(U_1,\dots,U_{l-1}\).
Events (E3)--(E5) are taken over all \(l\) choices. Each event below has
probability \(O(n^{O(1)}q^{-c_b\sqrt n})\), and the bound for (E5) is per
tuple.

\emph{(E1): \(F=0\) or \(\deg F<a/2\).} Put \(\beta_+=\beta_-+\delta\)
and \(M(s)=s^{\beta_+}U(1/s)\in M_l(k[s])\), so that
\(\deg F=l\beta_+-v_s(\det M)\) when \(F\ne0\). Condition on the
coefficients of degree \(>\beta_-\), and put \(h=\beta_-+1\ge\delta\).
Then \(M\bmod s^h\) is uniform on a coset of
\(s^\delta M_l(k[s]/s^h)\), which has index \(q^{l^2\delta}\) in
\(M_l(k[s]/s^h)\). The event \(v_s(\det M)\ge h\) depends only on
\(M\bmod s^h\), so (7.18) for a Haar matrix over \(k[[s]]\) gives
\(\mathbb P(v_s(\det M)\ge h)\le C_lq^{l^2\delta-h}\).
Off this event, \(F\ne0\) and
\(\deg F\ge l\beta_+-\beta_-\ge(l-1)\beta_-\ge a/2\).

\emph{(E2): \(F\ne0\), \(\deg F\ge a/2\), and no prime factor of \(F\)
lies in \(\Pi\).} We follow the smooth-divisor argument of
Lemma~\ref{lem:critical-tail} with \(B=\lfloor\sqrt a\rfloor\) and
\(L'=\lfloor\beta_-/2\rfloor\le a/2\) in the role of its \(L\). For \(\deg J\le\beta_-+1\),
\(U\bmod J\) is uniform, so (7.18) and the Chinese remainder theorem
give \(\mathbb P(J\mid F)\le C_l^{\omega(J)}|J|^{-1}\). The displayed
Euler-product bound then gives \(B^{O_l(1)}q^{-(L'-B)/B}\), and
\((L'-B)/B\asymp\sqrt a\).

\emph{(E3): \(U_1,\dots,U_{l-1}\) are dependent modulo some
\(P\in\Pi\).} This is the elementary justification in the same proof,
and it gives \(O(a^{O(1)}q^{-\sqrt a})\). Off (E3),
\(\nu\not\equiv0\bmod P\) for all \(P\in\Pi\).

\emph{(E4): some \(P\in\Pi\) divides \(F\), with \(\nu\not\equiv0\) and
\(\nu\mathcal T\equiv\lambda\nu^{[b]}\pmod P\) for some \(\lambda\).}
This event does not involve \(z\). Since
\(\nu^{[b]}U_1^{[b]}=(\nu U_1)^b=0\), such a \(P\) divides
\(g=\nu\mathcal TU_1^{[b]}=\det[U_1|\cdots|U_{l-1}|\mathcal TU_1^{[b]}]\).
This \(g\) is a polynomial of total degree at most \(l-1+b\) in the
entries of \(U_1,\dots,U_{l-1}\), and it is not identically zero, for the
following reason. Over an algebraic closure of \(k(t)\) take \(U_1=u\)
with \(\mathcal Tu^{[b]}\) not proportional to \(u\), and complete
\(u,\mathcal Tu^{[b]}\) to a basis using the other columns. Such a \(u\)
exists: otherwise each \(\mathcal Te_i\) is proportional to \(e_i\), so
\(\mathcal T=\operatorname{diag}(\tau_i)\) with \(\tau_i\ne0\), and then
\(u=e_1+\gamma e_2\) would force \(\gamma^{b-1}=\tau_1/\tau_2\) for
every \(\gamma\ne0\), which is absurd. The polynomial zero bound used in
Lemma~\ref{lem:critical-tail} therefore gives
\(\mathbb P(g=0)\le(l-1+b)q^{-\beta_--1}\). If \(g\ne0\), then \(g\)
has degree \(O(a)\), so it has \(O(\sqrt a)\) prime factors in \(\Pi\),
and these depend only on \(U_1,\dots,U_{l-1}\). At each of them, choose
\(\nu_k\not\equiv0\) and expose \(w_k\) last: the condition
\(\nu w\equiv0\) costs at most \(q^{-\min(\deg P,\beta_-+1)}\).

\emph{(E5): for a given tuple, some \(P\in\Pi\) has \(\nu\not\equiv0\),
\(\nu\mathcal T\) not proportional to \(\nu^{[b]}\), and
\(\nu w\equiv\nu X\equiv0\pmod P\).} Take as last column one whose index
\(j\) has \(z_j\ne0\), and move the \(j\)-th coordinates of \(z\) and
of every \(z_\mu\) with it. This changes neither \(UA^l\) nor \(X\), and
it keeps \(\beta_-\) and \(\delta\). Write \(z_l\ne0\) for the moved
coordinate. Once \(\sqrt a>C_0\), no \(P\in\Pi\) divides \(z_l\), so
the list ``primes dividing \(v_l\)'' of Lemma~\ref{lem:critical-tail}
is empty. Now
\[
\nu X=z_l\sum_i(\nu\mathcal T)_iw_i^b
     +\sum_{\mu<b}z_{\mu,l}\sum_i(\nu\mathcal T_\mu)_iw_i^{\mu}+C ,
\]
with \(C\) independent of \(w\). Let \(E_k\in A\) be \(\nu_k^b\,\nu X\)
after the substitution \(w_k=-\nu_k^{-1}\sum_{i\ne k}\nu_iw_i\). It is
a polynomial because every \(\mu<b\). It does not involve \(w_k\), and
for \(r\ne k\) it has degree at most \(b\) in \(w_r\), with
\(w_r^b\)-coefficient
\(\alpha_{kr}=z_l\bigl(\nu_k^b(\nu\mathcal T)_r-\nu_r^b(\nu\mathcal T)_k\bigr)\);
the lower powers contribute nothing to this coefficient. If
\(\nu_k\not\equiv0\) and \(\nu w\equiv0\pmod P\), then
\(E_k\equiv\nu_k^b\nu X\pmod P\). So at a prime of (E5), choose \(k\)
with \(\nu_k\not\equiv0\). By nonproportionality and \(P\nmid z_l\),
some \(r\) has \(\alpha_{kr}\not\equiv0\), and \(P\mid E_k\). Hence one
of two things happens for some \(k\ne r\).
\begin{itemize}
\tightlist
\item \(\alpha_{kr}\ne0\) and \(E_k=0\). Expose all but \(w_r\). Then
  \(E_k\) is a polynomial of degree \(b\) in \(w_r\) over \(k(t)\), so
  it has at most \(b\) roots. Summed over the pairs \((k,r)\), the
  probability is at most \(l^2bq^{-\beta_--1}\).
\item \(E_k\ne0\), and \(\nu w\equiv0\) at one of its \(O(\sqrt n)\)
  prime factors in \(\Pi\) with \(\nu_k\not\equiv0\). Expose all but
  \(w_k\): each such prime costs \(q^{-\min(\deg P,\beta_-+1)}\).
\end{itemize}

\emph{Conclusion.} Off (E1)--(E4) and the union of (E5) over the tuples,
\(F\ne0\) has a prime factor \(P\in\Pi\). Fix a tuple, with its last
column as in (E5). At \(P\) we have \(\nu\not\equiv0\),
\(\nu w=\pm F\equiv0\), and nonproportionality, so
\(\nu X\not\equiv0\pmod P\). Since \(\nu\) kills every column of \(U\)
modulo \(P\), this gives \(X\notin UA^l+PA^l\). Finally
\(\deg P>\sqrt a\to\infty\), so \(P\) is not one of the small primes.
Hence \(P\mid f\), and \(X\notin UA^l+fA^l\).
\end{proof}

This form of the lemma will be needed to handle the scalar-minimal sieve at the boundary.

\subsection{Local averaging and the obstruction to naive interpolation}\label{local-averaging-and-the-obstruction-to-naive-interpolation}

Suppose \(H\) has full rank \(l\). Denote by \(a_v\) the length at the place \(v\) of the cokernel of (7.13). Thus \(\sum_v a_v\deg v=A_0\), including infinity of degree one.

If there are no extra congruence tests on \(D\), the normalized probability
\[
q^{l(n+1)}\mathbb P_D(H\widetilde G=\mathcal B(H))
\]
is exactly the product of the local factors
\[
|\kappa(v)|^{a_v}
\ \mathbf1_{\text{the affine equation is locally soluble}}.   \tag{7.21}
\]
This is (7.15) and the local criterion for being a section of the image sheaf.

For a product of finite congruence tests on \(D\), the local product
is defined by multiplying each factor by the probability of the test
in the local affine solution space, using Haar measure there.
For a finite union use the disjoint product atoms of Section~1 and
sum the unnormalized expressions. If \(l<b-1\), the least kernel
summand in Subsection 7.3 tends to infinity. The global solution space
thus surjects onto any fixed set of kernel jets, by the same vanishing
of first cohomology after twisting by the fixed jet divisor. The local
product formula is exact for sufficiently large \(n\).

At \(l=b-1\), the kernel degree is only \(\rho-1+A_0\). \textbf{This is the precise place where the interpolation argument breaks.} Claiming that the global free variable is uniform at an arbitrarily large finite collection of primes is false. In the ordinary part of the distribution \(A_0\) is bounded.

The next lemma replaces that false independence statement by an average over the stacks.

\subsection{Critical congruence mixing}\label{critical-congruence-mixing}

\begin{lemma}\label{lem:jet-mixing}

At \(l=b-1\), take a fixed product of coefficient-jet tests on \(D\).
Multiply both the actual normalized probability and the local product
by the full-rank indicator \(\mathbf1_{\operatorname{rk}H=l}\), taking the
local term to be zero off that locus. The difference tends to zero after
averaging over the unrestricted stack measure. This holds also with lower
coefficients as in (7.12), uniformly in their prescribed values, held fixed
before averaging.

\end{lemma}\begin{proof}

On the full-rank locus both weights are bounded by the untested
compatible weight \(q^{A_0}\). Lemma~\ref{lem:critical-tail} permits discarding
the large-\(A_0\) part with arbitrarily small total error.

Separate the first digit column and write
\[
H=[w\mid U],
\]
where \(U\) is square of size \(l\). Each coordinate \(w_i\) has degree bound \(s_i=\lfloor(n_i-1)/b\rfloor\), where \(n_i\) is the length of the corresponding row of \(h\). The ordinary polynomial box of \(w\) contains all the remainders
\[
y-U\operatorname{pol}(U^{-1}y),
\]
where \(\operatorname{pol}\) means polynomial part at infinity.

Choose a fixed large small-prime cutoff containing the test primes. After the preceding tail truncation, we may require that \(H\) be surjective at every prime beyond this cutoff. We may also discard singular \(U\), an unbounded deficiency in its determinant degree from \(\sum s_i\), and an unbounded total determinant valuation at the finitely many small primes. Their ordinary probabilities tend uniformly to zero as their truncation bounds increase, by (7.18), with the harmless bounded shifts in entry lengths. The weight on the previous truncation is bounded. Conversely these truncations can be removed at the end by Lemma~\ref{lem:critical-tail}. In what follows their bounds are fixed.

Let \(f\) be the large-prime part of \(\det U\), made monic. At these primes the cokernel of \(U\) is cyclic: adding the single column \(w\) gives a surjection. We may discard \(U\)'s for which it is not cyclic, since no \(w\) can be admissible there. Choose a surjective row
\[
\nu:A^l\longrightarrow A/f
\]
with kernel the image of \(U\) on this part. Put \(x=\nu w\). The required condition on \(w\) is \(x\in(A/f)^\times\). The variable \(w\) maps uniformly onto the entire cokernel of \(U\), by the polynomial-part remainder above, so \(x\) before this restriction is uniform in \(A/f\).

Write \(G_0^*\) for the first total digit, including its prescribed leading term if there is one. At the large primes it must satisfy just
\[
G_0^*\equiv y(w):=\frac{\nu\mathcal B([w\mid U])}{x}
                                                     \pmod f.    \tag{7.22}
\]
The other digits are then the components of
\[
U^{-1}\bigl(\mathcal B([w\mid U])-wG_0^*\bigr).
\]
They must be integral at the small primes and have their prescribed degree bounds and leading terms at infinity.

There are only a bounded number of free coefficients in passing from the degree-\(<\deg f\) representative of \(y\) to \(G_0^*\), since \(\deg f=v_0+O(1)\). All the remaining conditions, including the original congruence tests, are functions of bounded jets of \(w\) and the representative of \(y\) at the small primes and infinity. The bound here is allowed to depend on all the fixed truncations. This follows directly by the adjugate formula for \(U^{-1}\).

Expand this bounded function in additive characters of the \(y\)-jets. Apart from its constant term, the required averages are of the form
\[
\mathbb E_w\ \mathbf1_{x\ {\rm unit}}\,
       \gamma(w)\,\psi_f(c_0 y(w)),                           \tag{7.23}
\]
where \(\gamma\) is a bounded function of bounded jets of \(w\), and
\[
\psi_f(z)=\psi\big([t^{-1}](z/f)\big)
\]
for a fixed nontrivial additive character of \(k\). The nonzero frequency \(c_0\bmod f\) has the property
\[
B_0 c_0\equiv c_1\pmod f,\qquad
\deg B_0,\deg c_1=O(1),\quad c_1\ne0.                        \tag{7.24}
\]
Indeed, top-coefficient characters have bounded polynomial numerators, and a character at a fixed finite modulus is written in this form by the ordinary division algorithm. The residue pairing on \(A/f\) is perfect, whether or not \(f\) is squarefree.

It remains to show that (7.23) tends to zero. This is the free-variable average.

Choose a large integer \(L\), fixed for the moment, and average over monic primes \(a\) of degree \(L\) not dividing \(\det U\). The proportion excluded has mean \(O(q^{-L})\), by the distribution of \(U\bmod a\) as \(n\to\infty\). For each admissible \(a\) the map
\[
w\longmapsto w_a=aw-U p_a,\qquad
p_a=\operatorname{pol}(aU^{-1}w)-\operatorname{pol}(U^{-1}w)
                                                                  \tag{7.25}
\]
is a permutation of the \(w\)-box. To see this, decompose the box into the polynomial part \(\operatorname{pol}(U^{-1}w)\) and the remainder. The latter is a representative of the cokernel of \(U\), and the former is preserved. The cokernel coordinate is multiplied by its unit \(a\). The remainder has row degrees strictly below \(s_i\), so this decomposition has the same free polynomial-part choices for each remainder.

Under (7.25), \(x\) is replaced by \(ax\). In the leading part of (7.12) the new numerator, divided by \(ax\), becomes
\[
a^{b-1}\frac{\nu\mathcal T w^{[b]}}{x}
  +\frac{\nu\mathcal T U^{[b]}(e'-p_a^{[b]})}{ax},           \tag{7.26}
\]
where \(e'=(t,t^2,\ldots,t^{b-1})^t\). Each lower power in (7.12) gives the corresponding expression, with power \(\nu<b\), with its prescribed column coefficients. In particular its contribution to the second numerator is a fixed lower-power matrix \(U^{[\nu]}\) times a vector specified by \(p_a\) and the lower coefficients.

For fixed \(U\), the data specifying all the \(p_a\)'s involve only \(O_b(L+1)\) coefficients of \(U^{-1}w\) at infinity: their degrees are at most \(L+O(1)\). The data specifying \(\gamma(w_a)\) require only a further \(O_b(L+1)\) coefficients, including the bounded finite jets. Finally the additive characters of the first terms of (7.26), for all \(a\) at once, are determined by \(O_b(L+1)\) field elements. This is because the multipliers \(a^{b-1}\) lie in the space of polynomials of degree at most \((b-1)L\). Use the same observation for each lower power. Thus all these data have at most \(q^{O_b(L+1)}\) possible states, with constants depending on the fixed jet bounds.

For any fixed such state, consider the coefficients \(d_a\in A/f\) of \(x^{-1}\) in the second terms of the transformed character, including \(c_0\) from (7.24). Discard the \(a\)'s for which
\[
e'-p_a^{[b]}\equiv0\pmod a.                                 \tag{7.27}
\]
Their mean fraction is \(O(q^{-lL})\): conditional on the polynomial part, the first \(L\) negative digits of \(U^{-1}w\) are uniform when \(n\) is sufficiently large. In detail, for an arbitrary vector of those digits take its Laurent representative \(z\) of negative degree and perturb \(w\) by \(\operatorname{pol}(Uz)\). Its degree is in the required box, and \(U^{-1}\operatorname{pol}(Uz)\) has those negative digits and zero polynomial part, since \(U^{-1}\) has degree tending to minus infinity in the retained determinant range. Polynomial division by \(a\) identifies these digits bijectively with \(p_a\bmod a\). The Frobenius power in (7.27) is a bijection of the residue field.

For all remaining \(a\), the \(d_a\)'s are linearly independent over \(k\), except for \(U\)'s of probability tending to zero for fixed \(L\). Here is the reason. Multiply a supposed linear relation by \(B_0\prod_a a\). It becomes a relation (7.20) modulo \(f\) with leading vector
\[
c_1\sum_a \lambda_a(e'-p_a^{[b]})\prod_{a'\ne a}a'.         \tag{7.28}
\]
For \(L\) larger than the bound in (7.24), this vector is nonzero if any \(\lambda_a\ne0\), by reduction modulo the corresponding \(a\). Its degree is bounded in terms of \(L\) alone. All the lower vectors have degree \(O_b(n)\) for fixed \(L\). There are only finitely many possibilities for these vectors with the lower coefficient polynomials held fixed: the \(p_a\)'s have bounded degrees. The by-product (7.20) of Lemma~\ref{lem:critical-tail} therefore excludes all these relations as \(n\to\infty\). This is also why it is essential to use the top power of \(\mathcal B\) in the elimination argument.

For uniform additive \(z\in A/f\), the random variables \(\psi_f(d_a z)\) for the retained \(a\)'s are independent, of mean zero, by that linear independence and the perfect pairing. The probability that a bounded weighted average of \(N\) such characters has modulus \(>\epsilon\) is bounded by \(4\exp(-c_\epsilon N)\), by applying the elementary bounded-sum exponential inequality to real and imaginary parts. Apply the union bound over the \(q^{O_b(L+1)}\) states. For states retaining at least half the primes of degree \(L\), this is
\[
q^{O_b(L+1)}\exp(-c_\epsilon q^L/L)=o_L(1).
\]
States retaining fewer are negligible in the original average by the two mean discarded-fraction bounds. The substitution \(z=x^{-1}\) on units causes no loss: the measure of \(z\), including \(\mathbf1_{x\ {\rm unit}}\) in the average, is bounded above by the uniform additive measure. We have not conditioned that measure to have mass one. The union bound applies even with dependence between the state and \(x^{-1}\).

Averaging the measure-preserving substitutions (7.25) shows that the limsup of (7.23) is arbitrarily small, first letting \(n\to\infty\) for fixed \(L\), then \(L\to\infty\). This proves vanishing of every nonconstant Fourier term.

For completeness, the constant term is precisely the local product, not a new normalization. Replacing \(y\) in (7.22) by an independent uniform residue amounts to summing over the entire allowed first-digit box with factor \(q^{-\deg f}\). At the small places and infinity the probability of solving in the other columns is obtained using \(U^{-1}\) with the independent first-digit jets. The total cokernel degree of the square submap \(U\) in (7.13) is
\[
D_U=ln-\sum_{a\ne0}v_a .
\]
The allowed Haar measure of the first digit at those small places and infinity is \(q^{-D_U+\deg f+A_0}\) when the full affine condition is locally soluble. Its conditional distribution is the normalized uniform local solution distribution, since the remaining digits are uniquely determined there. Including the original jet tests simply integrates them in this distribution. The total normalizing power is
\[
q^{l(n+1)-d}\,q^{-\deg f}\,q^{v_0+1}
     q^{-D_U+\deg f+A_0}=q^{A_0},
\]
as in (7.21). This also works for the affine leading term of the monic digit.

Removing the truncations by the compatible-weight bound proves the lemma.
\end{proof}

The essential gain in this proof is that exponentially many primes of one auxiliary degree supply independent additive characters, while the nuisance data from the change of polynomial representative require only linearly many coefficients of that degree. The order of limits is important. This is not a claim of an exponential error estimate in \(n\).

\subsection{Evaluation of the local factors}\label{evaluation-of-the-local-factors}

We next evaluate the averages of the products obtained above.

For a finite place \(P\) with residue size \(Q_P\), truncate the local equations modulo \(P^h\). For a fixed local coefficient configuration define their normalized density by
\[
Q_P^{lh}\,
\mathbb P_{\text{local stack}}
 \bigl(\mathcal C_b(Dh_{\rm stack})-
                   \mathcal B(h_{\rm stack})=0\bmod P^h\bigr),
                                                                  \tag{7.29}
\]
where the required input jets, not just \(h\) digits, are uniform. The notation \(\mathcal B(h_{\rm stack})\) here means the linear right sides of (7.7) or (7.8).

There is a convenient exact calculation by local additive duality. For the absolute trace to the prime field in the local residue pairing one has
\[
\operatorname{Tr}\operatorname{res}\big(z\,\mathcal C_b(f)\,dt\big)
 =
\operatorname{Tr}\operatorname{res}(z^b f\,dt).
\]
For example, expand in \(t-\theta\) over the residue field at a root \(\theta\) of \(P\). The summand with exponent \(b-1\) in the digit decomposition is exactly the summand contributing to the Cartier operation. This proves the formula also for the semilinear \(\mathcal C_b\).

The density in (7.29) is the number of solutions of its adjoint equation on the corresponding principal parts. In (7.7) it is the equation
\[
\phi_t z=T^t z\quad\bmod O_P^m.                              \tag{7.30}
\]
Explicitly, multiply (7.7) by \(c\): the local map is
\(\Lambda(h)=c\,\mathcal C_b(Dh)+\sum_{1\le i<R}\mathcal C_{q^i}(g_ih)+(tI-T)h\)
on \(O_P^m\). Since \(c^b=c\), the identity above and the same identity
for \(\mathcal C_{q^i}\) give, for \(z\in K_P^m\) and \(h\in O_P^m\),
\[
\operatorname{Tr}\operatorname{res}\bigl(z\cdot\Lambda(h)\,dt\bigr)
 =\operatorname{Tr}\operatorname{res}\bigl((\phi_tz-T^tz)\cdot h\,dt\bigr),
\]
where \(x\cdot y=\sum_ix_iy_i\) and \(\phi_t\) acts entrywise,
\(\phi_tz=tz+\sum_ig_iz^{q^i}+cDz^b\).
In (7.8) the intermediate adjoint equations successively substitute \(Dz_i^b\) for the preceding block. Eliminating them gives (7.30) with the coefficient \(cD^E\).

For fixed local coefficients with nonzero leading coefficient, the bounded principal-part solutions of (7.30) are exactly the \(A\)-linear maps from \(M\) into \(Z_P\). The truncations exhaust them. In the iterated case the intermediate blocks also have bounded pole order, so they introduce neither a multiplicity nor a missing solution in the limit. Thus the finite-place factor is
\[
|\operatorname{Hom}_A(M,Z_P)|.                              \tag{7.31}
\]

Here are bounds justifying the local and global passages to the limit.

\begin{itemize}
\tightlist
\item
  If a principal part has pole order \(j\geq1\), then the leading term of \(\phi_t\) has pole order \(Qj-v_P(g_R)\). All lower terms have pole order at most \(q^{R-1}j\), with \(q^{R-1}=1\) for \(R=1\). Thus bounded orbits have pole order at most \(v_P(g_R)/(Q-q^{R-1})\), and \(Z_P\) is finite.
\item
  For a fixed nonzero \(a\in A\), the number of classes \(z\bmod O_P\) satisfying \(\phi_a(z)\in O_P\) is bounded by \(Q^{\deg a}|a|_P^{-1}\). To see this, factor the separable additive polynomial \(\phi_a\) in a splitting field, and choose a root nearest \(z\). Its distance from \(z\) is at most \(|a|_P^{-1}\), because the product of the distances to the other roots is at least the absolute value of the derivative at that root, namely \(|a|_P\). Each of the resulting balls contains at most \(|a|_P^{-1}\) principal-part classes over \(K_P\). In particular (7.31) is bounded independently of \(P\) and of the coefficients, for fixed \(M,R\).
\item
  \(Z_P=0\) unless \(v_P(g_R)\geq Q-q^{R-1}\). For the full leading-coefficient family this has probability at most \(Q_P^{-(Q-q^{R-1})}\). For the norm-power family the necessary condition is \(v_P(D)\geq b-1\). Both exponents are at least two. Thus \(Z\) is almost surely finite and the products of the expected factors converge.
\end{itemize}

There is a further integrability issue: local densities are initially computed by averaging the order of the \emph{image} cokernel in (7.13), not the final adjoint count. The following argument supplies the needed justification.

For a fixed finite place, a Haar \(l\)-by-\(b\) matrix has cokernel-length tail \(O_{l,b}(Q_P^{-(b-l+1)h})\) at length \(h\), with a bounded constant. The successive-column or row pivot calculation proving (7.18) gives the geometric exponents \(b-l+1,\ldots,b\). Hence the cokernel-order weight is integrable even at \(l=b-1\). The bounded extra conditions at infinity do not alter this integrability. At different fixed places the digit entries of a uniform polynomial stack tend jointly to independent Haar entries, with the stated reversed boxes at infinity along a fixed class of \(n\bmod b\). The infinity calculation below is identical on each such class. The ordinary unweighted global image-tail estimate is summable already from the matrix count preceding (7.16), without (7.15).

One can therefore first restrict the total cokernel degree \(A_0\) to a fixed bound. On this restriction every factor is bounded, membership is a finite-jet test, and primes beyond any growing fixed cutoff can be removed using the unweighted matrix bound. For the actual compatible weights the complementary error tends to zero by (7.16) and Lemma~\ref{lem:critical-tail}. For the limiting independent local matrices, the infinite product is integrable: the local factor is one when the image is surjective, the probabilities of nonsurjectivity are \(O(Q_P^{-2})\), and (7.31) has expectation \(1+O_M(Q_P^{-2})\). In fact the expected absolute deviations from one are summable, using nonnegativity. These observations justify the passage to the full product. They avoid an invalid domination by the unconditioned weight \(q^{A_0}\) at the critical dimension.

At infinity the top equations give a simpler factor. Number the reversed output coordinates from \(j=0\). With a monic leading polynomial of degree \(d\), the leading coefficient from the row of length \(n\) uses the input coordinate of reversed index
\[
\rho-1+bj.
\]
For an auxiliary row of length \(n+1\) the index is \(\rho+bj\). The lower coefficients in (7.1) use strictly earlier indices than the leading pivot. In the single-stack case the right-hand term from \(t h_0\) uses index \(j\). The pivot gives a uniform equation except when \(j=0,\rho=1,c=-1,s=1\), in which case that equation vanishes identically. In the multiple-stack case solve first the leading row and then the shifted rows. The top of the next row is initially free and the last row has a strictly later pivot. There is no lost equation. This is a triangular computation at every fixed jet depth.

The normalized infinity factor is consequently \(q^m\) in the exceptional case and \(1\) otherwise.

The number of stack coefficients in (7.9) produces the overall factor \(q^{-m}\). Multiplying all these factors proves (7.5) for the unrestricted box, including fixed finite congruence tests.

\subsection{Removing all nonminimal primes}\label{removing-all-nonminimal-primes}

It remains to justify a sieve over primes of unbounded degree. Finite congruence mixing alone does not perform that task.

For any integral Drinfeld module and any monic \(B\), write
\[
\phi^{(B)}_a=B^{-1}\phi_a B.
\]
The exponential intertwining gives a surjection
\[
H_{\phi^{(B)}}\longrightarrow H_\phi
\]
whose kernel is a quotient of \(\phi(A/B)\). Indeed
multiplication by \(B\) intertwines the exponentials and
identifies \(H_{\phi^{(B)}}\) with
\(\phi(k_\infty)/(BA+\exp_\phi k_\infty)\). Replacing \(BA\)
by \(A\) gives the surjection with kernel
\(\phi(A)/(BA+(\phi(A)\cap\exp_\phi k_\infty))\).

For \(B=P\) prime, \(\phi(A/P)\) needs at most \(R\) generators as an \(A\)-module. Over an algebraic closure of \(k\), split \(A/P\) by its embeddings. Then \(t\) acts by a diagonal matrix plus a sum of cyclic shifts of orders at most \(R\), with conjugate diagonal coefficients. The eigenvector recurrence has order at most \(R\) if some positive-order shift is nonzero. The pure diagonal case has distinct eigenvalues. Thus each eigenspace has dimension at most \(R\), which is the required generator bound.

In particular
\[
|\operatorname{Hom}(H_{\phi^{(P)}},M)|
 \leq |M|^R\,|\operatorname{Hom}(H_\phi,M)|.                 \tag{7.32}
\]
If \(P\) satisfies the simultaneous divisibilities in (7.3), divide \(D\) by \(P^{b-1}\) and the lower coefficients by \(P^{q^i-1}\). The resulting box is of the same kind, with \(n\) decreased by \(\deg P\). Negative degree bounds mean zero coefficients. The unrestricted Hom moments in our range are bounded uniformly in the size of the box, since a Hom count is the sum of the surjection counts over submodules of \(M\). Finitely many small boxes cause no problem.

The expected contribution with a nonminimal prime of degree \(>L\) is bounded, by (7.32) and a union bound, by a constant times
\[
\sum_{\deg P>L}|P|^{-(b-1)}=o_L(1).                          \tag{7.33}
\]
Apply the finite congruence assertion, then let \(L\to\infty\). The limiting scalar-minimal density is the positive product of the local minimal densities. This proves the conditioned assertion.

For a pure scalar-minimal module, \(v_P(g_R)<Q-1\). A nonzero pole has its order strictly increased by the leading term, so \(Z_P=0\) at every finite place. This proves Theorem~\ref{thm:box}.

\subsection{Two consequences}\label{two-consequences}

\textbf{Oscillation with a fixed leading coefficient.}

Take \(R=1\), \(q\geq3\), \(c=-1\), \(D\) uniform monic \((q-1)\)-power-free of degree \(d\). On degrees \(d\equiv1\bmod(q-1)\) the one-dimensional surjection moment is \(1\) in the limit. On the other degree classes it is \(1/q\).

Put \(r_\lambda=\dim_k H_\phi[t-\lambda]\) and \(X=q^{r_\lambda}-1\). The identity \(X^2=(q^{r_\lambda}-1)(q^{r_\lambda}-q)+(q-1)X\) makes the first count uniformly integrable by the dimension-two bound. Hence the local laws themselves cannot have one common limit if degree classes are not separated. This is a failure in a full minimal box, not in a sparse coefficient prescription.

\textbf{A nonconstant finite-place factor in higher rank.}

Suppose \(R\geq2\) in the full leading-coefficient box, with all lower coefficients uniform, and condition on there being no prime satisfying (7.3). Let \(M=A/(t)\), and let
\[
Y=|\operatorname{Hom}(M,Z)|.
\]
The random variable \(Y\) has finite second moment and is not constant. To see nonconstancy, a leading coefficient unit locally gives \(Z_P=0\). On the other hand prescribe \(g_1\) to be a unit and impose
\[
g_R\equiv
 -tP^{Q-1}-\sum_{1\le i<R}g_iP^{Q-q^i}\pmod{P^Q}.              \tag{7.34}
\]
This is a positive-measure minimal local condition. It makes the class of \(P^{-1}\) a nonzero solution of \(\phi_t z=0\bmod O_P\). Both types of local outcomes have positive probability. There is positive probability of no other nonzero local defect, by the summability just proved.

Theorem~\ref{thm:box} applies to \(M\) and \(M\oplus M\), since \(Q-1\geq3\). It gives
\[
\begin{split}
\lim\mathbb E s_M(H_\phi)&=q^{-u}\mathbb EY,\\
\lim\mathbb E s_{M\oplus M}(H_\phi)&=q^{-2u}\mathbb EY^2
       >\bigl(\lim\mathbb E s_M(H_\phi)\bigr)^2.
\end{split}                                                   \tag{7.35}
\]

\textbf{No real choice of one Cohen--Lenstra parameter \(u'\) explains these two moments.} This is a counterexample to the pure one-parameter prediction in a standard, fixed-rank, scalar-minimal coefficient family.

\section{The constant-extension pencil}\label{sec:muller}

Fix odd \(q\) and a positive integer \(n\), put \(k=\mathbb F_{q^n}\) and
\(Q=q^n\), and let \(A=\mathbb F_q[t]\). Sample monic squarefree
\(D\in k[x]\) of degree \(2g+1\) with \(g\ge1\). The Carlitz action on the
quadratic ring for \(Y^2=D(x)\) is \(t\mapsto x+\tau\), where
\(\tau(z)=z^q\). The invariant summand is the untwisted
class module on \(k[x]\), which vanishes by the same radius
argument as Lemma~\ref{lem:finite} for the constant coefficient.
The anti-invariant summand has action \(x+D^{(q-1)/2}\tau\)
by the exponential identity in Lemma~\ref{lem:twist}.

For \(u\ge1\) put \(c_u=\prod_{i\ge u}(1-q^{-i})\) and
\(\mu_u(M)=c_u/(|M|^u|\operatorname{Aut}_A M|)\).
For the sampling above, the limiting matrix probabilities
in Müller's Proposition~3.1.22 are \(\mu_n\) \cite{Muller}.

\begin{proposition}\label{prop:muller}
At \(q=3\), for every \(n\ge1\) and every \(a\in\mathbb F_3\),
\[
 \lim_{g\to\infty}\mathbb E\,\#\Surj_A(H_D,A/(t-a))
   =3^{-n+[2\mid n]} .
\]
These surjection counts have uniformly bounded second moments.
For every even \(n\), the point-probability prediction of
Müller's Conjecture 3.3.1 fails at the zero module, with
\[
 \limsup_{g\to\infty}\Pr(H_D=0)
 \le 1-\frac{3}{Q}+\frac{81}{8Q^2}
 < 1-\frac{3}{2Q}\le\mu_n(0).
\]
\end{proposition}

Subsections 8.1--8.3 prove Proposition~\ref{prop:muller}: the first
moment is (8.9), the second-moment bound is the consequence at the end of
Subsection 8.2.4, and the zero-module bound is (8.10).

\subsection{The pencil and the exceptional relation}\label{the-pencil-and-the-exceptional-relation}

Write \(h=(q-1)/2\). For all monic \(D\) of degree \(2g+1\) with \(g\ge1\), including nonsquarefree \(D\), define \(J_D\) by the following pencil. On \(k^g\) in order \(x^{-1}Y,\ldots,x^{-g}Y\), map to \(k^{g-1}\) by taking coordinates \(1\le i<g\) of
\[
 t z_i-z_{i+1}-\sum_{j=1}^g [x^{qj-i}]D^h\,z_j^q .            \tag{8.1}
\]
Extend this \(\mathbf F_q\)-linear pencil \(A\)-linearly, so Frobenius fixes \(t\). Here and below a coefficient outside the polynomial is zero. Take its cokernel. For squarefree \(D\), \(J_D=H_D\) by Müller's presentation \cite[(2.5), Proposition 2.3.1, Lemma 2.3.2 and Corollary 2.3.7]{Muller}, reversing both bases and restricting scalars. The first \(g-1\) blocks give a monic square pencil, so the cokernel is finite of dimension at most \(n(g-1)\). For \(g=1\) it is zero.

For \(M=(\mathbf F_q^d,T)\) use column vectors. A homomorphism \(J_D\to M\) is exactly a column \(f\) of \(d\) polynomials of degree \(\le e=g-2\) with
\[
  \mathcal C_q(D^h f)=(T-xI)f,\qquad
  \mathcal C_q\Big(\sum b_i x^i\Big)=\sum_{j\ge0} b_{qj+q-1}^{1/q}x^j.        \tag{8.2}
\]
Indeed map the target generators of (8.1) by \(z\mapsto\sum_i\operatorname{Tr}_{k/\mathbf F_q}(z_i f_{i-1})\), where \(f_j\) is the vector of coefficients of \(x^j\). The trace pairing is perfect and \(\operatorname{Tr}(a z^q)=\operatorname{Tr}(a^{1/q}z)\). Reading column \(j\) gives coefficient \(j-1\) of (8.2). The degree bound excludes higher terms. The image of the generator space is \(T\)-stable, since solving the relations for \(t z_i\) expresses its \(T\)-image in the same space. Surjectivity therefore means that the component polynomials are \(\mathbf F_q\)-independent. The zero polynomial space is used for \(g=1\).

For odd \(q\), put \(B(u)=u^{2g+1}D(1/u)\). In row \(i=g-r\),
\(1\le r\le g-1\), the last column block of (8.1) is
\[
 z\longmapsto -\mathbf 1_{r=1}z-[u^{h-r}]B(u)^h\,z^q ,
 \qquad h=(q-1)/2,
\]
where a negative coefficient index gives zero. Indeed,
\(qg-i=(q-1)g+r\) and \(\deg D^h=(q-1)g+h\).
Thus the Frobenius part is supported in the last
\(\min(h,g-1)\) rows. If \(g\ge h+1\), its coefficient
in row \(g-h\) is \(-1\) by monicity. In particular, for
\(q>3\) and \(g\ge h+1\) this column block is injective.

For \(q=3,\ g\ge2\), the last column block of (8.1) has just
\(-(z+z^3)\) in the last row block. The kernel has dimension \([2\mid n]\)
over \(\mathbf F_3\), since a nonzero element squares to \(-1\).

For the remaining calculation take \(q=3\). We use local series at a finite place \(\pi\) with parameter \(z=x-\alpha\) over the residue field, where \(\alpha\) is a root of the separable irreducible \(\pi\). Vanishing orders here equal \(\pi\)-orders. Coefficient extraction \(\mathcal C_3\) commutes with this translation when cube roots of coefficients are taken. Indeed decompose a polynomial as \(a^3+xb^3+x^2c^3\). The coefficient of the \(z^2\) section is still \(c^3\) after substitution. In particular \(\mathcal C_3(A^3 L)=A\mathcal C_3(L)\), and input precision \(3s\) gives output precision \(s\). At infinity set \(u_0=1/x,\ B=u_0^{2g+1}D(1/u_0),\ f^*=u_0^e f(1/u_0)\). Equation (8.2) becomes
\[
  \mathcal L_0(B f^*)=(-I+u_0 T) f^*,\qquad
  \mathcal L_0\left(\sum b_j u_0^j\right)=\sum b_{3j}^{1/3}u_0^j.           \tag{8.3}
\]
This follows from \(2g+1+e=3g-1\), including the final coefficient. In particular the leading vector is constrained before any averaging.

\subsection{Ordered pairs and uniform integrability}\label{ordered-pairs-and-uniform-integrability}

Let \(d=2\), fix \(T\) over \(\mathbf F_3\), and let \(D\) be uniform \textbf{monic}, without the squarefree condition. Then
\[
 \lim_{g\to\infty}\mathbb E\,\#\operatorname{Sur}_A(J_D,M)
  = Q^{-2} 3^{2[2\mid n]}\prod_{\pi\ {\rm finite}} L_\pi(T)<\infty.       \tag{8.4}
\]
Here \(s_\pi=Q^{\deg\pi}\), and each factor has the following explicit finite-jet definition. Use independent Haar series \(D,f_1,f_2\) at \(\pi\) (independent uniform Taylor coefficients over the residue field). Put
\[
 L_\pi(T)=\lim_{r\to\infty}s_\pi^{2r}
  \Pr\big(\mathcal C_3(D f)=(T-xI)f\bmod z^r\big).
\]
The convergence and absolute convergence of the product are part of the claim. In particular the squarefree expectation has limsup at most (8.4) divided by \(1-Q^{-1}\). Its boundedness will give uniform integrability of the simple-target count.

\subsubsection{Exact rank and local obstructions}\label{exact-rank-and-local-obstructions}

Write \(f=(P,R)^t\) and \(W=P'R-PR'\). A surjective solution has \(W\ne0\). To see this, if \(P\ne0\) and \(W=0\), then \(R/P=y^3\) for a rational function \(y\in k(x)\), by the basis \(1,x,x^2\) over cubes. Applying (8.2) in the rational function field gives the projective equality
\[
 [1:y]=[(T-xI)(1,y^3)^t].
\]
The right side is nonzero. With \(m\) the maximum degree of a reduced numerator and denominator of \(y\), applying the adjugate of the matrix to the left gives \(3m\le m+1\). Thus \(m=0\), and comparing the \(x\)-terms gives \(y^3=y\), contrary to independence. If \(P=0\) the pair is already dependent. Conversely \(W\ne0\) implies independence.

Regard \(P,R\) as binary forms of degree \(e\), and \(W\) as a section of degree \(2e-2\). Its degree is at most \(2e-2\) because the top derivative terms cancel. Under reversal the local Wronskian equals \(-u_0^{2e-2}W(1/u_0)\). Denote by \(J\) the effective divisor with multiplicities \(\lfloor v_\pi W/3\rfloor\), including infinity. In this section \(|E|=Q^{\deg E}\) for an effective divisor \(E\). For fixed \(f\) with \(W\ne0\), the probability of (8.2) is either zero or
\[
                         Q^{-2g+2}|J|.                           \tag{8.5}
\]
In fact variations \(D_0\) have degree \(\le2g\). For \(W\ne 0\) we have \(e\ge1\). The two homogeneous conditions \(\mathcal C_3(D_0 P)=\mathcal C_3(D_0 R)=0\) over \(k(x)^3\) are independent because the pairing extracting the \(x^2\) section of a product is nondegenerate (multiply a nonzero argument by its inverse times \(x^2\)). Their common kernel is the cube line through \(W\) since \(PW=-(P^2 R)'\) and \(RW=(PR^2)'\). Remove the largest finite cube divisor from \(W\) to get \(\bar W\). The polynomial kernel is exactly \(\bar W\, k[x]^3\), by valuations. Its dimension in the box is \(1+\lfloor(2g-\deg\bar W)/3\rfloor=3+\deg J\). Subtracting from \(2g+1\) proves (8.5). The cube roots are semilinear bijections on coefficients and do not change these counts.

For precision about the zero alternative, complete at each finite place. The three cube sections of \(D_0\) are arbitrary series in the root convention \(D_0=a^3+zb^3+z^2c^3\). In this convention the map to the two outputs is a two-by-three matrix with rows the reversed three sections of \(P,R\). Its image has colength \(v_\pi J\) over the local ring. Indeed, if \(P=p_0^3+zp_1^3+z^2p_2^3\) and likewise for \(R\), the three coefficients in the cube decomposition of \(W\) are the three two-row minors up to signs, by direct differentiation. Thus the least valuation of a minor is \(\lfloor v_\pi W/3\rfloor\), and diagonal elimination over a discrete valuation ring gives the assertion. At infinity variations of \(B\) are \(u_0\) times arbitrary series. Since \(\mathcal L_0(u_0 a)=u_0\mathcal C_3(a)\) in that parameter, the colength is \(2+v_\infty J\), with the affine translate specified by \(B(0)=1\).

These local conditions suffice globally. The finite image contains \(z^{v_\pi J}\) times both output coordinates and the infinite image of variations contains \(u_0^{1+v_\infty J}\) times both. The sum of these jet lengths with residue degrees is \(1+\deg J\le g\), since \(\deg W\) as a divisor is \(2g-6\). Jets of a degree-\((g-1)\) polynomial at these places are jointly onto by the polynomial remainder theorem after fixing its leading coefficients at infinity. Thus local conditions on the two global outputs have total codimension \(2+\deg J\), exactly the global codimension just counted. Inclusion of the global affine image in the local one is equality. Let \(\rho_\pi\) be \(s_\pi^{v_\pi J}\) times the indicator of local solvability, with \(s_\infty=Q\) and the monic condition at infinity. Then
\[
 \mathbb E_D\#\operatorname{Sur}(J_D,M)
   =\mathbb E_{P,R}\left[{\bf1}_{W\ne0}\prod_\pi\rho_\pi\right],          \tag{8.6}
\]
where the two polynomials on the right are independent uniform in degrees \(\le e\). The factor \(Q^{2e+2}\) cancels (8.5)'s prefactor. We put the integrand zero when \(W=0\).

\subsubsection{A necessary restriction on slopes}\label{a-necessary-restriction-on-slopes}

Let \(G\) be the common zero divisor of \(P,R\), including infinity, of degree \(b\). Factor off its normalized binary form to leave a pair \(P_0,R_0\) of degree \(m=e-b\) having no common zero. Its Wronskian \(W_0\) is nonzero and \(W=G^2 W_0\) in local trivializations, up to units. Write \(v_\pi W_0=3c_\pi+r_\pi\), with \(r_\pi\in\{0,1\}\). Indeed where one entry is a unit the Wronskian is a unit times the derivative of the ratio. A derivative cannot have initial exponent \(2\bmod 3\). Set \(C=\sum c_\pi\pi,\ c=\deg C,\ b_\pi=v_\pi G\). We have
\[
 v_\pi J=c_\pi+\lfloor(2b_\pi+r_\pi)/3\rfloor\le c_\pi+b_\pi.            \tag{8.7}
\]

If \(c_\pi=l>0\), work first in the chart \(P_0\) a unit. The derivative criterion means
\[
 R_0/P_0\equiv y^3\pmod{z^{3l}},\qquad y\bmod z^l .
\]
At a finite place with \(\det(T-xI)\) a unit, local solvability implies that the projective vectors \((1,y)^t\) and \((T-xI)(1,y^3)^t\) agree modulo \(z^{(l-b_\pi)_+}\). Indeed \(\mathcal C_3(D(R-y^3P))\equiv0\bmod z^l\), and division by the common factor loses \(b_\pi\) digits. In this chart the polynomial for \(y\) is
\[
 T_{21}+(T_{22}-x)y^3-y(T_{11}-x+T_{12}y^3).
\]
Its derivative is the negative of the first coordinate of the transformed vector, a unit at any residue solution by invertibility. There are at most four roots modulo \(z\) and each lifts uniquely one digit at a time. Interchanging coordinates covers the other chart. Consequently at a good place there are at most \(8s_\pi^{\min(l,b_\pi)}\) choices including charts, and at the finitely many bad places (infinity and divisors of the determinant) at most \(2s_\pi^l\). This saves an entire residue-field factor at a good primitive simple degeneracy.

\subsubsection{Summability, including large divisors}\label{summability-including-large-divisors}

Here are the details ensuring that fixed-place densities can be averaged. We bound the contribution of \(b+c>L\) in (8.6) by a quantity tending to zero as \(L\to\infty\), uniformly in the limsup as \(e\to\infty\).

\textbf{Small total degree.} When \(3(b+c)\le e+1\), the following local upper bounds multiply by joint uniformity of jets. At a place put \(i=b_\pi,\ l=c_\pi,\ s=s_\pi\). Removing a common order \(i\) costs at most \(s^{-2i}\). If \(l>0\), the ratio congruence then costs at most \(8s^{-3l+\min(l,i)}\) at good places and \(2s^{-2l}\) at bad ones. The weight is at most \(s^{i+l}\). If \(i=1,l=0\), the weight is only 1 unless \(W_0\) vanishes there. The latter costs an additional factor at most \(2/s\) by the linear coefficient of the ratio in a unit chart. If \(i\ge2,l=0\), the weight is at most \(s^{i-1}\). These tests need at most \(3(i+l)\) digits for nonzero indices. No test is charged at \((0,0)\).

In particular at a good place the majorants for \(l>0\) are \(8s^{-i-2l+\min(l,i)}\), and for \(l=0,i\ge1\) they are \(3s^{-2}\) at \(i=1\) and \(s^{-i-1}\) otherwise. Their sum is \(O(s^{-2})\). At each bad place the corresponding series is still finite, using \(2s^{-i-l}\) for \(l>0\). Since there are at most \(Q^d\) finite places of degree \(d\), the Euler product of these majorants with constant term one converges. Its degree tail tends to zero. This argument requires no independence of the remaining, untested places.

\textbf{Long congruences.} Fix \(G,C\) and the choices of charts and slopes above. In the degree-\(m\) pair box the linear congruences of length \(3c_\pi\) have joint codimension \(3c\) whenever the box contains a pair with nonzero Wronskian satisfying them. Here is an elementary interpolation proof. At finite places differentiate a witnessing pair with respect to \(x\). The derivative pair satisfies the same congruences, since differentiating a multiple of a cube modulus preserves the modulus and the prescribed slopes are cubes. At infinity the reversed derivative is \(m u_0 P_0^*-u_0^2(P_0^*)'\) and likewise for \(R_0\), which preserves the same congruence there. The two pairs are independent over \(k(x)\) by the Wronskian.

For clarity, let \(L\) be the subsheaf of \(\mathcal O(m)^2\) on the projective line cut out by these linear congruences. The two independent sections inject \(\mathcal O^2\) into \(L\) with finite-support cokernel. Hence \(H^1(L)=0\), as \(H^1(\mathcal O)=0\) on the projective line and finite-support sheaves have no first cohomology. Equivalently, for the latter assertions one can use the two affine charts, on whose intersection a Laurent polynomial is the sum of its two regular parts, and a finite-support section on the intersection extends by zero on the remaining support. The exact sequence from \(L\) to \(\mathcal O(m)^2\) now gives surjectivity onto the length-\(3c\) quotient. Each congruence has a unit coefficient, so this is exactly its stated length. This proves the count even when ordinary one-polynomial interpolation is too short.

After division by \(Q^{2e+2}\), the box count is at most \(Q^{-2b-3c}\) per choice of slopes. Multiply by (8.7) and the slope counts. Let \(C_0\) be the good part of \(C\) and \(d_0=\deg\gcd(C_0,G)\). The bound per \(G,C\) is
\[
                 8^{\omega(C)} Q^{-b-2c+d_0+\deg(C-C_0)} .              \tag{8.8}
\]
Here \(\omega\) counts distinct places. Uniformly for degree \(O(e)\), the number of divisors and \(8^{\omega}\) are \(Q^{o(e)}\) because for any fixed degree cutoff the small primes give polynomially many choices, and beyond the cutoff use \(j+1\le2^j\) and let the cutoff tend to infinity. The bad part has polynomially many choices. For fixed \(C_0\) sum \(Q^{d_0}\) over \(G\) of degree \(b\) by summing over divisors \(E\mid C_0\) contained in \(G\). There are \(O_Q(Q^{b-\deg E})\) such \(G\) for \(\deg E\le b\), by counting homogeneous forms up to scalars. This gives \(Q^{b+o(e)}\). Counting \(C_0\) in the same way, (8.8) sums to \(Q^{-c+o(e)}\) for fixed \(b,c\). Thus it suffices to treat \(c<e/100\) in the region \(3(b+c)>e+1\).

\textbf{Large common factor.} Now \(b>e/3-e/100\). Hold the primitive pair fixed and sum over \(G\) first. In (8.7) majorize the floor by \(w_\pi(i)=\lfloor(2i+[\,\pi\mid W_0\,])/3\rfloor\). Then
\[
 \sum_{\deg G=b}\prod_\pi s_\pi^{w_\pi(b_\pi)}
 \le Q^{7b/4}\prod_\pi\left(\sum_{i\ge0}s_\pi^{w_\pi(i)-7i/4}\right)
 \le Q^{7b/4+o(e)} .
\]
Off \(W_0\) the linear term is \(s^{-7/4}\) and the higher terms are summable even over all places, since \(w_\pi(i)\le i\) for \(i\ge2\). On \(W_0\) each factor is bounded and there are \(o(e)\) such places by the preceding cutoff argument. There are at most \(Q^{2(e-b)+2}\) primitive pairs. Thus the normalized weighted contribution is at most \(Q^{-b/4+c+o(e)}\), exponentially small in this last region. Summation over \(O((e+1)^2)\) possible degrees is harmless. This completes the uniform tail estimate.

\subsubsection{Passing to the product}\label{passing-to-the-product}

To justify passage to the infinite product, sort by the \textbf{exact} divisors \(G,C\) of the restriction on slopes. For each fixed pair of divisors the integrand there is bounded, and the condition of no additional support is approximable by finite jets. Indeed a new common prime of degree \(d\) costs at most \(s^{-2}\) for \(d\le e\), and no larger prime can divide both nonzero entries. A new primitive Wronskian cube prime away from \(G\) costs at most \(2s^{-2}\) for \(3d\le e+1\) by the two ratio charts. For \(3d>e+1\) the long-congruence proof with just that prime, no slopes restricted and \(G\) removed, gives the same \(2s^{-2}\) bound for \(W\ne0\) (or apply it to the original pair at that prime). To bound the probability of \(W=0\), observe that conditional on \(P\ne0\), the cube line \(R/P\in k(x)^3\) gives at most \(Q^{1+\lfloor e/3\rfloor}\) choices after removing the cube part of \(P\). The case \(P=0\) has probability \(Q^{-e-1}\). Consequently the fixed-divisor contributions converge to those of independent local series by finite-jet interpolation and the union bound. The weighted tail just proved permits summation over \(G,C\). In the independent series model nonzero indices occur only finitely often almost surely by the same \(O(s^{-2})\) unweighted bounds. The local weighted majorants justify multiplication of expectations, with \(\sum_{\pi\ {\rm good}}\mathbb E|\rho_\pi-1|<\infty\).

For almost every local pair \(f\) we have \(W\ne0\).
For each such pair and precision \(r\), the normalized conditional
probability defining \(L_\pi\) is at most \(s_\pi^{v_\pi J}\)
and eventually equals \(\rho_\pi\) by the local diagonal form. At one fixed prime the bound is integrable even without compatibility, by the unrestricted \(2s^{-2l}\) ratio bound and (8.7). Thus \(L_\pi=\mathbb E\rho_\pi\). At infinity the same almost-sure qualification applies. The analogous normalized probability has the extra factor \(Q^2\) from the two missing constant digits. For every fixed \(B(0)=1\), averaging over \(f^*\) first gives \(3^{2[2\mid n]}\) after normalization because the constant vector must satisfy \(v^{1/3}=-v\) and each higher equation \(j\ge1\) uses a fresh coefficient at \(3j>j\). Therefore \(\mathbb E\rho_\infty=3^{2[2\mid n]}/Q^2\). At every finite place \(v_\pi D\le1\) gives normalized probability one by the fresh index \(3j+2-v_\pi D>j\), so the factors are positive. This proves (8.4).

\textbf{Consequence used below.} For \(a\in\mathbf F_3\), set \(X=\#\operatorname{Sur}(J_D,A/(t-a))\). Ordered nonzero pairs of such maps are either independent or related by one of two nonzero scalars. Thus \(X^2=\#\operatorname{Sur}(J_D,(A/(t-a))^2)+2X\). Equation (8.4) and \(2X\le X^2/2+2\) give \(\sup_g\mathbb E X^2<\infty\). Finitely many initial genera cause no difficulty. Restriction to squarefree \(D\) costs at most \((1-Q^{-1})^{-1}\), since the polynomial Euler product for squarefree monics is \((1-Qz^2)/(1-Qz)\).

\subsection{The squarefree first moment and the counterexample}\label{the-squarefree-first-moment-and-the-counterexample}

Fix \(a\in\mathbf F_3\). The calculation gives
\[
 \lim_{g\to\infty}\mathbb E_{\rm sf}\#\operatorname{Sur}(H_D,A/(t-a))
       = Q^{-1}3^{[2\mid n]}.                                      \tag{8.9}
\]

\subsubsection{Sieve a fixed set of primes}\label{sieve-a-fixed-set-of-primes}

Fix a monic squarefree polynomial \(B_0\) of degree \(b_0\), independent of genus. First sample \(D=B_0^2 E\) with \(E\) uniform monic of degree \(N=2g+1-2b_0\). Fix a nonzero scalar polynomial \(P\) of degree \(\le e\). The finite local colength for the equation \(\mathcal C_3(E B_0^2P)=(a-x)P\) at \(\pi\) is
\(j_\pi=\lfloor(v_\pi P+2v_\pi B_0)/3\rfloor\). This is immediate by writing the input multiplier as a local power times a unit and extracting every third coefficient. The infinity colength is \(1+j_\infty\), where \(j_\infty=\lfloor(e-\deg P)/3\rfloor\), by (8.3) and the restriction to monic \(E\). In these local conditions the affine translates use the specified leading coefficient at infinity.

Here is a verification of the global image, since local tests by themselves need not suffice for a polynomial box. Write \(B_0^2P=H^3 L\), with \(H\) monic maximal and \(L\) cube-free. Put \(\deg L=3v+t_0,\ N-1=3w+r_0\), \(0\le t_0,r_0\le2\). For large \(g\) at fixed \(B_0\), \(w\ge v\) uniformly in \(P\). Writing \(L=\sum_{i=0}^2 x^i L_i^3\), the \(L_i\) have gcd one and \(L_{t_0}\) has degree \(v\). As \(\deg E_0\le N-1\) varies, \(\mathcal C_3(E_0 L)\) ranges over \textbf{all} polynomials of degree at most
\[
 K=\lfloor(N-3+\deg L)/3\rfloor=v+w-[t_0+r_0<2].
\]
Indeed the map is \(\sum_i L_i(E_0)_{2-i}\) in section coordinates. Modulo \(L_{t_0}\) the other two \(L_i\) span the quotient, with multipliers of degree \(<v\) available. Subtract these products and divide by \(L_{t_0}\). The multiplier needed has degree at most \(K-v=w-[2-t_0>r_0]\), exactly the allowed bound. If \(v=0\) the distinguished constant suffices. Thus variations of the original output are multiples of \(H\) through degree \(K+\deg H=g-2-j_\infty\). This realizes precisely the local conditions just stated.

Consequently the mean number of nonzero scalar solutions conditional on \(B_0^2\mid D\) is the expectation over uniform \(P\) of degree \(\le e\), excluding zero by a zero integrand, of the product of the following local factors:
\[
 \rho^{(1)}_\pi=s_\pi^{j_\pi}{\bf1}_{\rm locally\ soluble}
\]
with the same formula at infinity. Indeed there are \(Q^{g-1}\) candidate \(P\)'s, \(g\) equations and a mandatory loss of one digit at infinity. The factors agree with normalized local solution probabilities in the large-precision limit, with an additional divisor \(Q\) at infinity, as in the product calculation.

For fixed \(B_0\) these expectations converge to the corresponding products over independent local series. Here are details of uniform domination. For nonzero \(P\) let \(H_1\) be the largest divisor with \(3H_1\le\operatorname{div}(P)\) in the degree-\(e\) binary-form convention. The weight is at most \(Q^{b_0}|H_1|\). The probability a prescribed \(H_1\) of degree \(d\) is contained in this cube part is at most \(Q^{-3d}\) by divisibility, with probability zero if \(3d>e\) and \(P\ne0\). There are \(O_Q(Q^d)\) choices. The weighted tail therefore tends uniformly to zero. For any fixed cube part, exactness can be tested to arbitrary accuracy by finitely many jets, since the probability of another cube prime above degree \(L\) is at most \(\sum_{d>L}Q^d Q^{-3d}\). At the primes of \(B_0\) and infinity the remaining tests for bounded cube part have bounded precision. Joint residue uniformity proves the limit.

Now take a finite set \(S\) of places, excluding infinity, and condition on \(v_\pi D\le1\) for every \(\pi\in S\). Inclusion-exclusion over products \(B_0\) of these primes is a finite sum of the calculations above with coefficients \(\mu(B_0)|B_0|^{-2}\) before division by the conditioning probability. In the local model, multiplying a uniform series by \(B_0^2\) is precisely conditioning it to have valuation at least two at the selected primes. At other primes it preserves Haar measure, and the reversed monic multiplier is a unit of constant term one at infinity. Thus the resulting product simply conditions the places in \(S\) to have valuation at most one.

At a finite conditioned place the normalized expectation is one. For each fixed \(D\) of order zero or one, the equation at index \(j\) reads a new coefficient of \(P\) at \(3j+2-v_\pi D>j\), with a nonzero coefficient before the cube root. At infinity the normalized expectation before dividing by \(Q\) is \(3^{[2\mid n]}\) by the same leading equation as in the product calculation with one component. At an unconditioned finite prime, the normalized expectation differs from one by \(O(s_\pi^{-2})\) because for \(v_\pi P<3\) the factor is identically one, and \(\sum_{i\ge3}s_\pi^{-i+\lfloor i/3\rfloor}=O(s_\pi^{-2})\). For each fixed place the finite-precision conditional weights are dominated by their colength bounds, justifying these changes in the order of averaging. Hence the finite-sieve limits tend to the right side of (8.9) as \(S\) exhausts the finite primes.

\subsubsection{The full sieve and the distribution}\label{the-full-sieve-and-the-distribution}

For \(S\) containing all primes of degree at most \(L\), the probability of passing the finite sieve and failing squarefreeness is at most \(\sum_{d>L}Q^{-d}\) by counting divisibility by a prime square. By the last paragraph of the ordered-pair calculation and Cauchy--Schwarz, its contribution to the \emph{unconditional} first moment is \(O_{Q}(Q^{-L/2})\). Both conditioning probabilities are bounded below by \(1-Q^{-1}\). This proves (8.9).

If the thesis's point probabilities held, their limit would have total mass one, by the mass calculation below. On a countable set this gives convergence in total variation by truncating to a finite set carrying all but an arbitrary small mass. The bounded second moment makes the first moment converge too, by \(\mathbb E[X{\bf1}_{X>K}]\le\mathbb E X^2/K\). But \(\mu_n\) gives \(Q^{-1}\) by the mass calculation below, whereas (8.9) gives \(3Q^{-1}\) for even \(n\). This contradiction tests the distribution itself. It does not infer a discrepancy in point probabilities solely from different unbounded moments. The smallest parameter example is \(q=3,n=2\), limiting mean \(1/3\) versus \(1/9\). This gives the discrepancy for every even \(n\).

\subsubsection{An explicit failed isomorphism class}\label{an-explicit-failed-isomorphism-class}

For every even \(n\) at \(q=3\), the contradiction can be located at \(H=0\). More precisely,
\[
 \limsup_{g\to\infty}\Pr_{\rm sf}(H_D=0)
 \le 1-\frac3Q+\frac{81}{8Q^2}
 < 1-\frac{3}{2Q}\le \mu_n(0).                                   \tag{8.10}
\]
The local calculation gives the constants as follows.

At a finite place of norm \(s\), condition on the series \(D\) and let \(\lambda_{a,r}(D)\) be \(s^r\) times the probability over scalar \(P\) that (8.2) for \(T=a\) holds to precision \(r\). For the diagonal matrix with entries \(a,b\), the integrand before averaging over \(D\) is \(\lambda_{a,r}\lambda_{b,r}\). Thus mixed factors are bounded by the geometric mean of the two repeated-target factors by Cauchy--Schwarz and passage to the limit. Write \(d=v_\pi D\), so \(\Pr(d=j)=(1-s^{-1})s^{-j}\), and let \(d_0\ne0\) be the initial coefficient of \(D\), uniform among residue units.

Away from \(x-a\), the highest input indices at equation \(j\) are \(3j+2-d\) on the left and \(j\) on the right. Before equality the nonzero constant term of \(a-x\) forces successive \(P_j=0\). After equality, or after crossing if equality is skipped, each left index is fresh and all later equations cost exactly \(1/s\) each. At equality, which occurs just when \(d\ge2\) is even, the equation is \((d_0 P_j)^{1/3}=(a-\alpha)P_j\). It has either one or three solutions with equal probabilities over \(d_0\). Thus the limiting mean square of \(\lambda_{a,r}\) is
\[
                  L_\pi(aI)=1+\frac{4}{s(s+1)} .
\]
The notation \(aI\) in this paragraph means the two-dimensional scalar matrix. At \(x-a\), the right side is \(-zP\). If \(d\le2\) every left index is fresh, including the constant equation. If \(d\ge3\), equation zero is automatic, giving a normalized factor \(Q\). From \(j=1\) on compare \(3j+2-d\) with \(j-1\). The same triangular argument gives the extra factor of one or three precisely for odd \(d\ge5\). In both calculations the normalized probabilities at every precision are bounded by \(3Q\), so averaging the limits is justified. Summing the geometric series gives
\[
               L_{x-a}(aI)=1+Q^{-1}-Q^{-3}+\frac{4Q^{-3}}{1+Q^{-1}} .
\]
For \(Q\ge9\), the repeated-target product divided by \(1-Q^{-1}\) is therefore at most
\[
 \frac{1+Q^{-1}+3Q^{-3}}{1-Q^{-1}}\exp(4/(Q-1))<3.
\]
Indeed the sum of \(s^{-2}\) over finite places is at most \(1/(Q-1)\), and \(\exp(1/2)<2\) by its series. This bound holds for mixed diagonal targets as well. From (8.4), nonnegativity and the squarefree density, the limsup of each such squarefree two-dimensional surjection mean is at most \(U=27/Q^2\) for even \(n\).

Use just \(a=0,1\), and write \(X_a=\#\operatorname{Sur}(H_D,A/(t-a))\). For a single \(a\), \(X_a\) is \(0,2,8,26,\ldots\), so
\[
 {\bf1}_{X_a>0}\ge X_a/2-X_a(X_a-2)/16 .
\]
Here \(X_a(X_a-2)\) counts the independent ordered pairs. For distinct \(a,b\), \(X_a X_b\) counts surjections onto the direct sum, since the two distinct simple images cannot have a common nonzero quotient. The intersection of the events has indicator at most \(X_aX_b/4\). By (8.9) and the union bound with the intersection subtracted, the limiting lower probability of a nonzero module is at least \(3/Q-2U/16-U/4\). Finally \(\prod_{i\ge n}(1-3^{-i})\ge1-\sum_{i\ge n}3^{-i}=1-3/(2Q)\), and \(Q\ge9>81/12\). This proves (8.10) for the exact sample and a single fixed class. In particular at \(n=2\) the upper bound is \(19/24\), below the predicted lower bound \(5/6\).

\subsection{Mass and surjection moments of the pencil limit}\label{mass-and-surjection-moments-of-the-pencil-limit}

A module of dimension \(d\) is a matrix up to conjugation, with stabilizer its module automorphism group. Thus
\[
 \sum_{\dim M=d}\frac1{|\operatorname{Aut}M|}
   =\frac{q^{d^2}}{|\operatorname{GL}_d(\mathbf F_q)|}
   =\frac1{\prod_{j=1}^d(1-q^{-j})}.
\]
The series \(F(z)\) of these coefficients satisfies \((1-z)F(z)=F(z/q)\) by subtraction of consecutive coefficients. Iteration at \(z=q^{-u}\) proves normalization.

For finite \(S,H\),
\[
 \sum_{[J]}\frac{\#\{\beta:J\twoheadrightarrow H\ :\ \ker\beta\simeq S\}}
                    {|\operatorname{Aut}J|}
           =\frac1{|\operatorname{Aut}S|}.                       \tag{8.11}
\]
To check this directly, fix the underlying spaces of \(S,H\). In a vector-space splitting the middle \(t\)-action has diagonal blocks \(T_S,T_H\) and any off-diagonal block in \(\operatorname{Hom}_{\mathbf F_q}(H,S)\). Isomorphisms fixing the two ends are changes of splitting by that same additive space. Counting orbits with inverse stabilizer weights therefore gives one. Counting instead by the middle isomorphism type gives the left side times \(|\operatorname{Aut}S|\), for the choices of kernel identification. Weighting (8.11) by \(c_u|H|^{-u}|S|^{-u}\) and summing proves the stated surjection moments for \(\mu_u\).

\section*{Version note}

Version~2 writes out three arguments that Version~1 condensed, states one
auxiliary estimate in a uniform form, and gives exact references; no
theorem, proposition or lemma changes.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing. The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.


\begin{thebibliography}{99}

\bibitem{APTR}
B. Anglès, F. Pellarin and F. Tavares Ribeiro,
with an appendix by F. Demeslay,
\newblock Arithmetic of positive characteristic \(L\)-series values
in Tate algebras,
\newblock \emph{Compos. Math.} \textbf{152} (2016), 1--61.
\bibitem{AT}
B. Anglès and L. Taelman,
\newblock The Spiegelungssatz for the Carlitz module,
\newblock arXiv:1212.3115, 2012.

\bibitem{CohenLenstra}
H. Cohen and H. W. Lenstra, Jr.,
\newblock Heuristics on class groups of number fields,
\newblock in \emph{Number Theory, Noordwijkerhout 1983}, H. Jager (ed.),
Lecture Notes in Math. \textbf{1068}, Springer, Berlin, 1984, 33--62.
\newblock DOI: \href{https://doi.org/10.1007/BFb0099440}{10.1007/BFb0099440}.

\bibitem{EVW}
J. S. Ellenberg, A. Venkatesh and C. Westerland,
\newblock Homological stability for Hurwitz spaces and the Cohen--Lenstra
conjecture over function fields,
\newblock \emph{Ann. of Math.} \textbf{183} (2016), 729--786.
\newblock DOI: \href{https://doi.org/10.4007/annals.2016.183.3.1}{10.4007/annals.2016.183.3.1}.

\bibitem{FriedmanWashington}
E. Friedman and L. C. Washington,
\newblock On the distribution of divisor class groups of curves over a
finite field,
\newblock in \emph{Théorie des nombres} (Québec, 1987), J.-M. De Koninck
and C. Levesque (eds.), de Gruyter, Berlin, 1989, 227--239.
\newblock DOI: \href{https://doi.org/10.1515/9783110852790.227}{10.1515/9783110852790.227}.

\bibitem{HM}
M. Hazewinkel and C. F. Martin,
A short elementary proof of Grothendieck's theorem on algebraic
vectorbundles over the projective line,
\newblock \emph{J. Pure Appl. Algebra} \textbf{25} (1982), 207--211.

\bibitem{Ingram}
P. Ingram,
The filled Julia set of a Drinfeld module and uniform bounds
for torsion,
\newblock \href{https://arxiv.org/abs/1210.3059v2}{arXiv:1210.3059v2},
2013.
\bibitem{Muller}
N. D. Müller,
\newblock \emph{Cohen--Lenstra Heuristics for Class Modules of Certain
Drinfeld Modules},
\newblock doctoral thesis, ETH Zürich, Diss. ETH No.~28303, 2022.
\newblock DOI: \href{https://doi.org/10.3929/ethz-b-000556377}{10.3929/ethz-b-000556377}.

\bibitem{NiedbalaGiraudin}
D. Niedbala Giraudin,
Explicit twists of the Carlitz module and of its tensor powers
with unbounded analytic rank,
\newblock \href{https://arxiv.org/abs/2610.00379v2}{arXiv:2610.00379v2}, 2026.

\bibitem{Papanikolas}
M. A. Papanikolas,
\newblock Tannakian duality for Anderson--Drinfeld motives and
algebraic independence of Carlitz logarithms,
\newblock \href{https://arxiv.org/abs/math/0506078v2}{arXiv:math/0506078v2},
29 June 2007.

\bibitem{Taelman}
L. Taelman,
\newblock Special \(L\)-values of Drinfeld modules,
\newblock \emph{Ann. of Math.} \textbf{175} (2012), 369--391.

\end{thebibliography}
\end{document}